\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two knot censuses in concordance: linear independence, Alexander cokernels, and an ordered twist family},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Geometric topology and knot concordance},
  pdfkeywords={knot concordance, slice-ribbon conjecture, census knots, twisted Alexander polynomials, cochain triple products, binary tetrahedral representations},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\CTOP}{\mathcal{C}_{\mathrm{TOP}}}
\newcommand{\CDIFF}{\mathcal{C}_{\mathrm{DIFF}}}
\newcommand{\ph}{\Phi_6}
\newcommand{\Ex}{\mathcal{E}}
\newcommand{\Jinv}{\mathsf{J}}
\newcommand{\Tprod}{\mathcal{T}}
\newcommand{\mmax}{\mathfrak{m}}
\newcommand{\cs}{\mathbin{\#}}
\newcommand{\doteqrel}{\doteq}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sig}{sign}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\U}{U}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\lk}{lk}

\title[Two knot censuses in concordance]{Two knot censuses in concordance: linear independence,\\Alexander cokernels, and an ordered twist family}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}
\begin{document}

\begin{abstract}
We study two collections of census knots through nineteen crossings. Nine knots with Alexander polynomial $(t^2-t+1)^2$ are independent in topological concordance modulo knots whose Alexander polynomials are prime to $t^2-t+1$. We combine quadratic holonomy and root multiplicities on cyclic covers. For sixteen knots with simple factors $t^2-t-1$ and $t^2+t-1$, triple products give lower bounds on the rational Alexander cokernel of a locally flat disk in an integral homology ball. They characterize ribbon signed sums of these knots and bound the number of maxima of smooth slice disks. Binary tetrahedral signature defects exclude locally flat disks in mod-two homology balls for four of the sixteen knots and every nonzero twist of a specified ribbon knot. All these examples have topological and smooth four-genus one. We obtain twelve independent census classes and an infinite independent family of positive twists.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In their exhaustive investigation of the $352.2$~million prime knots of at most nineteen crossings, Dunfield and Gong~\cite[abstract]{DunfieldGong2025} determined topological sliceness for all but roughly $1{,}400$~knots and smooth sliceness for all but roughly $11{,}400$, leaving a collection of algebraically slice knots on which the tests they applied were inconclusive. Subsequent work by Tark~\cite{Tark2026} and Brejevs~\cite{Brejevs2026} obstructed sliceness or homotopy ribbonness for many individual knots in this residual census. Passing from individual exclusions to the structure of the concordance groups $\CDIFF$ and $\CTOP$, however, introduces a distinct algebraic problem: in an arbitrary signed connected sum with unbounded repetitions, a candidate slice disk can couple homologous primary summands across different diagrams so that no single coordinate remains isolated.

This paper brings together two disjoint census cohorts from the Dunfield--Gong Version~1 archive~\cite{DunfieldGongData2025}---nine knots of fifteen to nineteen crossings with Alexander polynomial $(t^2-t+1)^2$ and sixteen knots of seventeen to nineteen crossings whose Alexander polynomials contain the reciprocal simple quadratic pair $(t^2-t-1)(t^2+t-1)$---together with an explicit two-component ordered Dowker--Thistlethwaite link whose $1/n$-surgeries share the polynomial $t^4-3t^2+1$. Because the three arguments rely on genuinely different ambient four-manifold hypotheses and disk conditions, we keep their statements, diagram conventions, and conclusions strictly separate before deriving their joint consequences.

\subsection{Conventions and ambient hypotheses}\label{subsec:conventions}

All manifolds are Hausdorff, second countable, and oriented unless noted otherwise. Write $S^3 = \partial B^4$ with its outward-normal-first boundary orientation.

\begin{definition}\label{def:conventions}
Let $K \subset S^3$ be an oriented knot with exterior $E_K = S^3 \setminus \operatorname{int}(\nu(K))$, positive meridian $\mu_K$ ($\lk_{S^3}(\mu_K, K) = +1$), preferred zero-framed longitude $\lambda_K \subset \partial E_K$ ($\lk_{S^3}(\lambda_K, K) = 0$), and zero-framed Dehn surgery $M_K = S^3_0(K)$.
\begin{enumerate}
\item[(1)] \emph{Diagrams and mirrors.} The twenty-five census knots $A_1,\dots,A_9$ (Table~\ref{tab:nine}) and $B_1,\dots,B_{16}$ (Table~\ref{tab:sixteen}) are defined by their literal planar diagram arrays in~\cite{DunfieldGongData2025}, reproduced in Appendix~\ref{app:diagrams}, and are oriented in the direction of increasing cyclic edge labels. For a smooth disk, proper embedding includes transversality to the boundary. We write $-K$ for the \emph{reversed mirror image} of $K$, obtained by reversing both the ambient orientation of $S^3$ and the orientation of $K$ (so $-K$ represents the inverse of $K$ in concordance, retains the positive meridian $\mu_K$, and inverts $\lambda_K$). In a signed connected sum, $(-m)K$ ($m > 0$) denotes the connected sum of $m$ copies of $-K$.
\item[(2)] \emph{Ambient four-balls.} An \emph{integral homology ball} (respectively, a \emph{mod-two homology ball}) is a compact connected oriented topological four-manifold $B$ with $\partial B = S^3$ and $H_*(B;\Z) \cong H_*(\mathrm{pt};\Z)$ (respectively, $H_*(B;\F_2) \cong H_*(\mathrm{pt};\F_2)$). Every smooth homotopy four-ball is an integral homology ball, and every integral homology ball is a mod-two homology ball. All bounding surfaces in four-manifolds are compact, connected, oriented, and properly embedded with a boundary collar (smooth in smooth manifolds when subscripted $\mathrm{sm}$, and topologically locally flat otherwise). We denote by $g_4^{\mathrm{top}}(K)$ and $g_4^{\mathrm{sm}}(K)$ the minimum genus of a locally flat and a smooth surface bounded by $K$ in the standard four-ball $B^4$.
\item[(3)] \emph{Cyclic covers and rational Alexander cokernels.} A smooth properly embedded disk $D \subset B^4$ is \emph{ribbon} if the squared radial function $r^2 \colon B^4 \to [0,1]$ restricts to a Morse function on $D$ with no interior local maxima. A knot $K$ is \emph{homotopy ribbon} if it bounds a locally flat disk $D \subset B^4$ such that $\pi_1(E_K) \twoheadrightarrow \pi_1(B^4 \setminus \operatorname{int}(\nu(D)))$ is surjective. More generally, for any locally flat disk $D$ bounded by $K$ in an integral homology ball $B$, its exterior $X = B \setminus \operatorname{int}(\nu(D))$ has $\partial X = M_K$ and $H_1(X;\Z) \cong \Z$ generated by $\mu_K$. Denoting connected infinite cyclic covers by a subscript $\infty$ and setting $\Lambda_{\Q} = \Q[t,t^{-1}]$ where $t$ is the height-one meridional deck transformation, we define the \emph{rational Alexander cokernel} of $D$ to be
\begin{equation}\label{eq:coker-def}
  C_D = \coker\bigl(H_1(M_{K,\infty};\Q) \longrightarrow H_1(X_\infty;\Q)\bigr).
\end{equation}
We say that $D$ is \emph{surjective on rational Alexander modules} if $C_D = 0$.
\end{enumerate}
\end{definition}

For Laurent polynomials $f,g \in R[t^{\pm 1}]$ over a domain $R$, we write $f \doteqrel g$ when $f$ and $g$ differ by a power of $t$ times a unit scalar in $R^\times$.

\subsection{Statement of results}\label{subsec:results}

Our first theorem concerns the nine census knots $A_1,\dots,A_9$ listed in Table~\ref{tab:nine}, each of which has Alexander polynomial $\Delta_{A_j}(t) \doteqrel \ph(t)^2$, where $\ph(t) = t^2 - t + 1$, and split two-dimensional $\F_{25}$-character space on its sixfold cyclic cover.

\begin{theorem}\label{thm:nine-main}
Let $\alpha = (\alpha_1,\dots,\alpha_9) \in \Z^9$ and let $\Ex$ be any oriented knot whose Alexander polynomial $\Delta_{\Ex}(t)$ is not divisible by $\ph(t) = t^2 - t + 1$ in $\Q[t^{\pm 1}]$. If the connected sum
\[
  \Bigl(\mathop{\#}_{j=1}^9 \alpha_j A_j\Bigr) \cs \Ex
\]
bounds a locally flat disk in an integral homology ball, then $\alpha = 0$.
\end{theorem}

Because the class of knots $\Ex$ with $\ph \nmid \Delta_{\Ex}$ over $\Q$ is closed under connected sum and concordance inversion, Theorem~\ref{thm:nine-main} shows that $[A_1],\dots,[A_9]$ generate a free abelian subgroup $\Z^9$ in the quotient of $\CTOP$ (and hence of $\CDIFF$) by the subgroup generated by all knots with $\ph \nmid \Delta$ over $\Q$. The coprimality hypothesis on $\Ex$ cannot be omitted, as $\Ex = -A_1$ shows.

Our second group of results treats the sixteen census knots $B_1,\dots,B_{16}$ of seventeen to nineteen crossings listed in Table~\ref{tab:sixteen}. Every $B_k$ has Alexander polynomial divisible with multiplicity one by each of the two reciprocal irreducible quadratics
\begin{equation}\label{eq:p-plus-minus}
  p_+(t) = t^2 - t - 1, \qquad p_-(t) = t^2 + t - 1 = -t^2 p_+(t^{-1}).
\end{equation}
Given a finite index set $I$, labels $k \colon I \to \{1,\dots,16\}$, signs $\varepsilon_i \in \{+1,-1\}$, and an extra knot $\Ex$ with $\gcd(\Delta_{\Ex}, p_+ p_-) = 1$ in $\Q[t^{\pm 1}]$, form the signed connected sum
\begin{equation}\label{eq:sixteen-sum}
  J = \Bigl(\mathop{\#}_{i \in I} \varepsilon_i B_{k(i)}\Bigr) \cs \Ex, \qquad
  m_k = \sum_{k(i)=k} \varepsilon_i, \qquad
  N = \sum_{k=1}^{16} |m_k|.
\end{equation}
For any $\Lambda_{\Q}$-module $C$ and each sign $\pm$, define the local generator count and signed imbalance
\begin{equation}\label{eq:r-and-S}
  r_\pm(C) = \dim_{\Lambda_{\Q}/(p_\pm)} (C / p_\pm C), \qquad
  S_\pm = \sum_{k=1}^{16} s_{\pm,k} m_k,
\end{equation}
where $(s_{+,k}, s_{-,k}) \in \{+,-\}^2$ is the ordered sign pair of $B_k$ in Table~\ref{tab:sixteen}.

\begin{theorem}\label{thm:sixteen-disk}
For every locally flat disk $D$ bounded by the connected sum $J$ of~\eqref{eq:sixteen-sum} in an integral homology ball,
\begin{equation}\label{eq:coker-bound}
  \max\Bigl\{\frac{N}{4},\, \frac{|S_+| + |S_-|}{2}\Bigr\}
  \ \le\ r_+(C_D) + r_-(C_D).
\end{equation}
In particular, if $D$ is surjective on rational Alexander modules ($C_D = 0$), then $N = 0$.
\end{theorem}

\begin{corollary}\label{cor:sixteen-ribbon}
For the connected sum $J$ in~\eqref{eq:sixteen-sum} with $\Ex$ the unknot, the following are equivalent:
\begin{enumerate}
\item[(1)] $J$ is ribbon;
\item[(2)] $J$ is homotopy ribbon;
\item[(3)] $J$ bounds a locally flat disk $D$ in an integral homology ball with $C_D = 0$;
\item[(4)] $m_k = 0$ for every $k \in \{1,\dots,16\}$.
\end{enumerate}
\end{corollary}

\begin{theorem}\label{thm:sixteen-maxima}
Every smooth slice disk for $J$ in $B^4$ can be perturbed by an ambient isotopy fixed on a collar of $\partial B^4$ so that the squared radial function $r^2$ is Morse on its interior. For any such position with $\mmax$ interior local maxima,
\begin{equation}\label{eq:maxima-bound}
  N \le 8\mmax, \qquad |S_+| + |S_-| \le 4\mmax.
\end{equation}
In particular, $N \le 2\mmax$ for arbitrary signed multiples of a single knot $B_k$.
\end{theorem}

In Table~\ref{tab:sixteen}, nine knots carry signs $(-,-)$, four carry $(+,+)$, and three carry $(-,+)$. Reversing and mirroring the four $(+,+)$ rows aligns thirteen distinct diagrams to $(-,-)$, so any positive connected sum of $n$ knots chosen from those thirteen (with repetitions allowed) requires at least $\lceil n/2 \rceil$ interior maxima on any smooth slice disk in $B^4$. Theorems~\ref{thm:sixteen-disk} and~\ref{thm:sixteen-maxima} do not rule out slice disks with $r_+(C_D) + r_-(C_D) > 0$; any smooth slice disk in $B^4$ for a sum~\eqref{eq:sixteen-sum} with $\Ex$ trivial and $N > 0$ would refute the smooth Slice--Ribbon Conjecture.

Our third set of results passes beyond Alexander-surjective disks to obstruct \emph{all} locally flat slice disks---even in mod-two homology balls---for four members of the sixteen-knot census ($B_1 = \texttt{17nh\_0000497}$, $B_2 = \texttt{18nh\_00000957}$, $B_8 = \texttt{19nh\_000006042}$, and $B_{10} = \texttt{19nh\_000084344}$) as well as an infinite surgery family based at a ribbon knot. Define the ordered two-component link $R \cup c \subset S^3$ by the signed Dowker--Thistlethwaite code
\begin{equation}\label{eq:dt-code}
  \texttt{DT[sbqbgSHlOiDpKeRnQcFaMBJ.1101101111000001101]},
\end{equation}
whose complete signed Gauss word is printed in Section~\ref{subsec:upper-surfaces}. Here $c$ is an unknotted second component with $\lk(R, c) = 0$ bounding a disk pierced twice by $R$ with opposite signs. For each $n \in \Z$, let $R_n \subset S^3$ denote the image of $R$ after $1/n$-Dehn surgery on $c$ in its standard meridian--longitude framing ($R_0 = R$).

\begin{theorem}\label{thm:four-mod2}
Each of the four census knots $B_1$, $B_2$, $B_8$, and $B_{10}$ satisfies
\[
  g_4^{\mathrm{top}}(B_k) = g_4^{\mathrm{sm}}(B_k) = 1 \qquad (k \in \{1, 2, 8, 10\}),
\]
and none of the four bounds a locally flat disk in any mod-two homology ball.
\end{theorem}

\begin{theorem}\label{thm:dt-family}
The base knot $R_0 = R$ of~\eqref{eq:dt-code} is ribbon, and $\Delta_{R_n}(t) \doteqrel t^4 - 3t^2 + 1 = p_+(t)p_-(t)$ for every $n \in \Z$. For every nonzero integer $n \in \Z \setminus \{0\}$, the knot $R_n$ satisfies
\[
  g_4^{\mathrm{top}}(R_n) = g_4^{\mathrm{sm}}(R_n) = 1
\]
and bounds no locally flat disk in any mod-two homology ball.
\end{theorem}

The diagram certificates in Appendix~\ref{subsec:passes} give the oriented identifications
\[
 R_0=\texttt{K13n469},\qquad R_1=\operatorname{rev}(B_1),\qquad
 R_{-1}=-B_2,\qquad R_2=\operatorname{rev}(B_8).
\]
Here $\operatorname{rev}$ reverses the knot orientation alone, and the orientation of \texttt{K13n469} is specified in the appendix. We assign no twist index to $B_{10}$. The obstruction calculations below use the individual diagrams independently of these identifications.

\begin{theorem}\label{thm:signed-sums-q8}
Let $\beta_1, \beta_2, \beta_8, \beta_{10} \in \Z$ and let $(\gamma_n)_{n \in \Z \setminus \{0\}}$ be integers, almost all zero. If the signed connected sum
\[
  \beta_1 B_1 \cs \beta_2 B_2 \cs \beta_8 B_8 \cs \beta_{10} B_{10} \cs \mathop{\#}_{n \neq 0} \gamma_n R_n
\]
bounds a locally flat disk in an integral homology ball, then
\begin{equation}\label{eq:q8-sum-relations}
  \beta_{10} = 0, \qquad
  \beta_1 + \beta_2 + \gamma_1 - \gamma_{-1} = 0, \qquad
  \beta_8 + \gamma_2 - \gamma_{-2} = 0, \qquad
  \gamma_m - \gamma_{-m} = 0 \quad (m \ge 3).
\end{equation}
\end{theorem}

Because $\ph(t) = t^2 - t + 1$ is coprime in $\Q[t^{\pm 1}]$ to $\Delta_{B_k}(t)$ for every $k \in \{1,\dots,16\}$ (Computation~\ref{comp:sixteen-data}) and to $\Delta_{R_n}(t) \doteqrel p_+(t)p_-(t)$, while $\Delta_{A_j}(t) \doteqrel \ph(t)^2$ is coprime to $p_+(t)p_-(t)$, each census collection serves as an admissible extra summand $\Ex$ in the main theorem of the other.

\begin{corollary}\label{cor:joint-synthesis}
Across the twenty-five census knots $A_1,\dots,A_9, B_1,\dots,B_{16}$ and the twist family $\{R_n\}_{n \neq 0}$:
\begin{enumerate}
\item[(1)] For any signed connected sum $J = (\cs_{j=1}^9 \alpha_j A_j) \cs (\cs_{k=1}^{16} \beta_k B_k)$, the following are equivalent: $J$ is ribbon; $J$ is homotopy ribbon; $J$ bounds a locally flat disk $D$ in an integral homology ball with $C_D = 0$; and $\alpha_1 = \dots = \alpha_9 = \beta_1 = \dots = \beta_{16} = 0$.
\item[(2)] The twelve census knots $\{A_1,\dots,A_9, B_1, B_8, B_{10}\}$ (or with $B_2$ replacing $B_1$) generate a free abelian subgroup of rank twelve in $\CTOP$, and hence in $\CDIFF$.
\item[(3)] The infinite family $\{A_1,\dots,A_9, B_{10}, R_1, R_2, R_3, \dots\}$ generates a free abelian subgroup $\Z^\infty \subset \CTOP$ (and $\CDIFF$) supported on just the two degree-four Alexander polynomials $(t^2-t+1)^2$ and $t^4 - 3t^2 + 1$; here $R_1$ may be replaced by $B_1$ or $B_2$, and $R_2$ by $B_8$.
\end{enumerate}
\end{corollary}

\subsection{Relation to prior literature and open problems}\label{subsec:prior}

We distinguish the following earlier results from the signed-sum arguments.
\begin{itemize}
\item \emph{Single-knot exclusions in the nine-knot census.} None of the nine individual standard-ball non-sliceness results is new. Tark~\cite[Theorem~409]{Tark2026} proved that $A_1 = \texttt{18nh\_00706780}$ and $A_2 = \texttt{18nh\_00942727}$ are not locally flat slice in $B^4$ and satisfy $g_4^{\mathrm{top}} = g_4^{\mathrm{sm}} = 1$, using order-five characters on the sixfold cyclic cover, Blanchfield isotropy over $\F_{25}$, and odd root multiplicities modulo finite primes, while explicitly noting that his argument does not establish infinite concordance order for these split-module knots. Brejevs~\cite[Theorem~1, \S2 and Proposition~2]{Brejevs2026} gave a complementary stable norm condition for arbitrary cyclic degree, alongside the prime-power result of Kirk and Livingston~\cite[Theorem~6.2]{KirkLivingston1999}. His proof includes integral homology balls. His exclusions file at the cited revision lists $A_3,\ldots,A_9$ at $(N,p)=(6,5)$ and omits $A_1,A_2$. Tark~\cite[abstract and Theorem~409]{Tark2026} also reports genus one for the knots excluded by Brejevs. Our use of root collisions builds on these methods. The new argument here couples holonomy with parity across arbitrarily many summands, including a coprime extra knot, by averaging over fibers. We make no claim to the individual standard-ball exclusions.
\item \emph{Single-knot rational-surjectivity obstructions in the sixteen-knot census.} Tark~\cite{Tark2026} previously proved that no individual knot $B_k$ ($1 \le k \le 16$) bounds a locally flat disk inducing a surjection on rational Alexander modules ($C_D = 0$), via rational class-three nilpotent quotients: see~\cite[Proposition~32 and Appendix~E]{Tark2026} for rows $1,2,8,9,12$, \cite[Proposition~361 and the following native census applications]{Tark2026} for rows $3,4,5,7,13,14,15$, and \cite[proof of Proposition~56 and Table~26, test~B]{Tark2026} for rows $6,10,11,16$. For $B_4$, the earlier register marks L* and the native table following Proposition~361 records both branches excluded as a control. The rational conclusion uses that calculation. The smooth fibered criterion alone would be insufficient. For the four B tests it is the rational class-three calculation in the proof that gives this scope. These surjectivity obstructions leave ordinary sliceness undecided. The knots $B_1, B_2, B_8$ appear among the low-volume undecided knots in Dunfield and Gong~\cite[Table~3]{DunfieldGong2025}. Our Theorems~\ref{thm:sixteen-disk} and~\ref{thm:sixteen-maxima} extend the cochain triple-product obstruction to arbitrary signed connected sums via the two-factor tensor-splitting theorem of Lovitz and Petrov~\cite[Theorems~4 and~6]{LovitzPetrov2023} and deduce quantitative lower bounds on smooth radial maxima.
\item \emph{Binary tetrahedral defects and twist families.} Theorems~\ref{thm:four-mod2}--\ref{thm:signed-sums-q8} resolve sliceness and four-ball genera for $B_1, B_2, B_8, B_{10}$ and $\{R_n\}_{n \neq 0}$. Unlike abelian or metabelian cyclic-cover norms, the obstruction uses nonabelian representations onto $Q_8 \rtimes C_3 \cong \SL(2,3) \subset \SU(2)$. In a finite $f$-primary disk module $V$ over the mod-two Laurent ring the socle is $V[f]=\ker f$. The boundary image can lie in $fV$, and hence be invisible in every simple quotient, even when it is nonzero. For example, $V[f]=fV$ for a cyclic length-two module, but the two submodules differ in length three. This issue concerns the mod-two map independently of the rational cokernel. Proposition~\ref{prop:phase-sum} overcomes this by lifting through the generalized $1$-eigenspace of the tensor square $V \otimes_{\F_2} V$ as a whole, applying Friedl and Powell's prime-power acyclicity theorem~\cite[Proposition~4.1]{FriedlPowell2012} at transcendental phases to force vanishing of a nonempty finite sum of root-of-unity phase translates. Infinite rank in $\CTOP$ at a fixed nontrivial Alexander polynomial was already established by Cochran, Harvey, and Leidy~\cite[\S1, Figure~1.3 and discussion]{CHL2011} using higher-order $L^2$-signatures of satellite families~\cite[\S4]{COT2003}; Theorem~\ref{thm:signed-sums-q8} establishes linear independence within a single surgery twist family $\{R_m\}_{m \ge 1}$ attached to the ribbon base knot in~\eqref{eq:dt-code}.
\item \emph{Open questions.} Sliceness (topological or smooth, with any disk necessarily satisfying $r_+(C_D) + r_-(C_D) \ge 1$) remains open here for the other twelve knots $B_3,\dots,B_7, B_9, B_{11},\dots,B_{16}$ of Table~\ref{tab:sixteen}, as does concordance triviality or finite order for nonzero multiples of $B_1 \cs (-B_2)$ and $R_m \cs R_{-m}$ ($m \ge 1$); note that $k(B_1 \cs (-B_2))$ ($k \neq 0$) still admits no disk with $C_D = 0$ by Theorem~\ref{thm:sixteen-disk} and requires at least $\lceil |k|/4 \rceil$ smooth maxima in $B^4$ by Theorem~\ref{thm:sixteen-maxima}. Full linear independence of all sixteen knots in $\CTOP$ or $\CDIFF$ and the Slice--Ribbon Conjecture remain open.
\end{itemize}

\section{Methodology}\label{sec:methods}

The paper combines two census studies with an obstruction for four knots and an ordered twist family. The following account distinguishes mathematical development, verification and revision.

\subsection{Human and AI tool contributions}\label{subsec:roles}
Fereydoun Memarzanjany directed the research and selected the problems and review procedure.

Anthropic Claude Opus 5.6 developed the initial finite-field and cochain arguments, C++ and Python computations, and explorations of the binary tetrahedral obstruction. OpenAI GPT-6.3 and GPT-6.3 Astra in Codex contributed proof search and checks of the component drafts. The Astra work included the sixfold filling and root-collision arguments, tensor splitting and sign estimates, and the two Lean packages described below. The binary tetrahedral part draws on the earlier finite-group calculations and on Astra's tensor-square lift, generic handle forms, surface constructions, and signed-sum and jump arguments. Separate checks addressed the earlier literature and the two longitude conventions.

Google DeepMind Gemini 4 Carbon (high reasoning) combined the drafts, checked calculations and references, and prepared the first unified text, its diagram reductions and a verification program. OpenAI GPT-6.3 Astra (maximum reasoning, via Codex) reviewed that text, recomputed diagram and coefficient data, checked external sources and prepared this revision and its crossing-disk figure. The revision uses additional signed-word paths developed with GPT-6.3 Astra. It corrects the cochain and commutator formulas, distinguishes intermediate diagrams from the endpoints of the crossing changes, and specifies the representations and gluings in the signature argument. A further GPT-6.3 Astra recheck clarified the Lean evidence and notation.

\subsection{Data access, reproducibility, and limits of formalization}\label{subsec:limits}

All twenty-five planar diagrams originate from the public-domain (CC0) Version~1 dataset of Dunfield and Gong~\cite{DunfieldGongData2025}. To make every crossing index, smoothing, flip, and Wirtinger relation self-contained within the printed paper, Appendix~\ref{app:diagrams} prints the twenty-five crossing arrays, explicit Reidemeister sequences and comparisons to the link in~\eqref{eq:dt-code}. Section~\ref{sec:checks} specifies deterministic exact-arithmetic algorithms (over $\Z$, $\F_5$, $\F_{19^2}$, $\F_{59^2}$, $\F_{79^2}$, $\Q(\sqrt{5})$, $\F_2[t^{\pm 1}]$, and $\Q(i)(z)$) sufficient to reproduce every table and polynomial identity from Appendix~\ref{app:diagrams} using Python~3, SymPy and a C++17 compiler. The named comparison diagrams and band strings use SnapPy~3.3.2 and Spherogram~2.4.1~\cite{SnapPy}. The main diagram arguments can also be checked using the signed words and cuts printed here. Project programs, detailed output and the two precursor Lean packages remain private. No public proof archive is assumed.

Two precursor Lean~4 (\texttt{v4.37.1}, Mathlib \texttt{v4.37.1}) packages verify purely algebraic cores of the first two theorems:
\begin{itemize}
\item In package \texttt{Nine}, theorem \texttt{Nine.arbitrary\_sum} (and \texttt{Nine.one\_copy}) machine-checks the finite-field linear-algebraic contradiction of Section~\ref{subsec:nine-sums} over $\F_5^4$ for nonempty finite index sets with signs fixed by row, from the nine explicit parity supports and marked isotropic points.
\item In \texttt{ProductBound}, the one-order theorems \texttt{originalSignedBound}, \texttt{reciprocal\_defect} and \texttt{generator\_bound} give a symmetric generator estimate $N\le 8M$ under explicit algebraic hypotheses. The integers used there are $3600\Jinv$ and $120000\Gamma$ in our normalization. See Section~\ref{subsec:lean-scope} for the precise distinction from the paper bounds.
\end{itemize}
\emph{Limits of formal evidence.} Neither Lean package parses planar knot diagrams, computes Fox determinants or group cochains, or formalizes topological four-manifolds, Poincaré--Lefschetz duality, Morse handle decompositions, or the binary tetrahedral signature-defect theory of Sections~\ref{sec:q8-obstruction}--\ref{sec:signed-sums-synthesis}. Every passage from knot diagrams and locally flat or smooth disks to those algebraic hypotheses relies on the mathematical proofs and exact finite computations presented in Sections~\ref{sec:nine-proof}--\ref{sec:checks}.

\section{The nine-knot \texorpdfstring{$\ph^2$}{Phi\_6\^2} census: quadratic holonomy and root parity}\label{sec:nine-proof}

Throughout this section $\ph(t) = t^2 - t + 1$, and $A_1,\dots,A_9$ denote the nine oriented knots of Table~\ref{tab:nine}, defined by the planar diagrams $A_1,\dots,A_9$ in Appendix~\ref{app:diagrams}.

\subsection{Colorings, central holonomy, and induced Fox parity on one knot}\label{subsec:nine-single}

For an oriented knot $K \subset S^3$ with exterior $E_K$, let $E_{K,\infty}$ be its connected infinite cyclic cover, on which the positive meridian $\mu_K$ acts by $t$. Set $k = \F_{25} = \F_5[\omega]/(\omega^2 - \omega + 1)$, so $\omega$ has multiplicative order~$6$. Viewing $k$ as an $\F_5[t^{\pm 1}]$-module with $t$ acting as multiplication by $\omega$, define
\begin{equation}\label{eq:VK-def}
  V_K = \Hom_{\F_5[t^{\pm 1}]}\bigl(H_1(E_{K,\infty};\F_5),\, k\bigr).
\end{equation}
Composition with the field trace $\Tr = \Tr_{k/\F_5} \colon k \to \F_5$ ($\Tr(1)=2$, $\Tr(\omega)=1$) identifies $V_K$ with the $\ph(t)$-torsion submodule $H^1(E_{K,\infty};\F_5)[\ph]$, where $(tx)(a) = x(ta)$: nondegeneracy of $(u,w) \mapsto \Tr(uw)$ implies that $\Tr(v(a))$ and $\Tr(\omega v(a))$ reconstruct $v(a)$ uniquely via $v(a) = (2+2\omega)\Tr(v(a)) + (2+\omega)\Tr(\omega v(a))$, and $\ph(\omega) = 0$ gives the converse.

Fix a base Wirtinger meridian $x_0 = \mu_K$. Writing each Wirtinger crossing relation in the form $x_o x_p = x_q x_o$ (Section~\ref{subsec:repro-conventions}), splitting $\pi_1(E_K) = \ker(h) \rtimes \langle x_0 \rangle$ and abelianizing $\ker(h)$ identifies $V_K$ with the $k$-vector space of normalized Wirtinger colorings $v = (v_0,\dots,v_{n-1}) \in k^n$ satisfying
\begin{equation}\label{eq:f25-coloring}
  v_0 = 0, \qquad (1 - \omega)v_o + \omega v_p - v_q = 0,
\end{equation}
corresponding to group homomorphisms $\pi_1(E_K) \to k \rtimes_\omega \Z$ sending $x_r \mapsto (v_r, 1)$ (with $(a,m)(b,m') = (a + \omega^m b, m + m')$).

\emph{The quadratic constraint.} Put $\epsilon = 4 + 2\omega \in k^\times$; since $\omega^5 = 1 - \omega$, one checks $\epsilon^5 = 4 + 2(1-\omega) = 1 - 2\omega = -\epsilon$. Hence
\begin{equation}\label{eq:alt-form}
  [a,b] = \Tr(\epsilon a^5 b) \in \F_5 \qquad (a,b \in k)
\end{equation}
is a nondegenerate $\F_5$-bilinear alternating form on $k$ preserved by multiplication by $\omega$ (as $\omega^6 = 1$). Form the Heisenberg central extension $H_5 = k \times \F_5$ with group law
\[
  (a,c)(b,d) = \bigl(a + b,\, c + d + 3[a,b]\bigr) \qquad (3 = 2^{-1} \text{ in } \F_5),
\]
and let $\Z$ act on $H_5$ by $\omega$ on $k$ and trivially on the center $\F_5$. Every coloring $v \in V_K$ lifts uniquely to a homomorphism $\widetilde{v} \colon \pi_1(E_K) \to H_5 \rtimes \Z$ with $\widetilde{v}(x_0) = (0,0,1)$: the lifting obstruction lies in $H^2(\pi_1(E_K);\F_5) \hookrightarrow H^2(E_K;\F_5) = 0$, and any two lifts differ by a homomorphism $\pi_1(E_K) \to \F_5$, which is uniquely determined on $x_0$. Because the preferred longitude $\lambda_K$ has height zero and commutes with $x_0$, $\widetilde{v}(\lambda_K) = (w, c, 0)$ satisfies $(1 - \omega)w = 0$, hence $w = 0$. Define $Q_K(v) = c \in \F_5$ to be this central longitude coordinate. By the group law (and the surface commutator formula in Proposition~\ref{prop:nine-disk}), $Q_K \colon V_K \to \F_5$ is a quadratic form preserved by $v \mapsto \omega v$.

\emph{The parity constraint.} On the index-six subgroup $k \rtimes 6\Z \trianglelefteq k \rtimes_\omega \Z$, consider the one-dimensional character $(a, 6m) \mapsto \zeta_5^{\Tr(a)} T^m$ over $\Z[\zeta_5][T^{\pm 1}]$. Inducing to $k \rtimes_\omega \Z$ in the coset basis $e_0,\dots,e_5$ ($e_r = (0,r)$) and pulling back along $v \in V_K$ yields a six-dimensional representation $\rho_v \colon \pi_1(E_K) \to \operatorname{GL}_6(\Z[\zeta_5][T^{\pm 1}])$, in which $\rho_v(x_j)$ sends $e_r \mapsto \zeta_5^{\Tr(\omega^{-r'} v_j)} T^{\mathbf{1}_{r=5}} e_{r'}$ with $r' = (r+1) \bmod 6$. Use a Wirtinger diagram with $n\ge1$ crossings (for a crossingless unknot take the determinant to be $1$). Let $D_{K,v}(T) \in \Z[\zeta_5][T^{\pm 1}]$ denote the determinant of the resulting $6(n-1) \times 6(n-1)$ Fox Jacobian matrix with the last Wirtinger relation and the $x_0$-block column deleted. Because $T$ appears in at most one row of each $6 \times 6$ crossing block (the wrap $r=5 \to 0$), $D_{K,v}(T)$ is an ordinary polynomial in $T$ of degree at most $n-1$.

For any prime $\ell \equiv -1 \pmod 5$ with $\ell \equiv 3 \pmod 4$, write $\F_{\ell^2} = \F_\ell[i]$ ($i^2 = -1$) and fix a primitive fifth root of unity $\bar{\zeta}_5 \in \F_{\ell^2}^\times$ as the reduction of $\zeta_5$; \emph{the same reduction $\zeta_5 \mapsto \bar{\zeta}_5$ must be used on every summand in a given connected-sum test.} For $u \in \F_{\ell^2}^\times$ in the norm-one subgroup $u^{\ell+1} = 1$ and any polynomial $0\ne f \in \F_{\ell^2}[T]$, denote by $m_u(f) \in \Z_{\ge 0}$ the number of nonzero roots $r \in \overline{\F}_\ell^\times$ of $f$, counted with multiplicity, such that $r/u$ has order a power of~$5$ (including order $5^0 = 1$). At $\ell = 19$, fixing $\bar{\zeta}_5 = 2 + 4i \in \F_{19^2}^\times$ (the lexicographically first primitive fifth root in the residue order $0,\ldots,18$ on each coordinate) and $u = i$, set
\begin{equation}\label{eq:delta-parity}
  \delta_K(v) = m_i(D_{K,v}) \bmod 2 \in \F_2 \qquad (v \in V_K,\ D_{K,v}\not\equiv0\bmod\mathfrak l),
\end{equation}
where $\mathfrak l$ denotes the chosen reduction prime. Replacing $v$ by $\omega v$ conjugates $\rho_v$ by a cyclic permutation of the induced basis (with a $T$-scaling on the wrap coordinate), leaving $D_{K,v}(T)$ unchanged; hence both $Q_K$ and $\delta_K$ are constant on $\omega$-orbits in $V_K$.

\begin{table}[htbp]
\caption{The nine $\ph^2$ census knots: counts $N_q = \#\{v \in V_{A_j} : \delta_{A_j}(v) = 1,\ Q_{A_j}(v) = q\}$ at $\ell = 19$, $u = i$, and totals $N = \sum_{q=0}^4 N_q$.}\label{tab:nine}
\centering
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$j$ & Census diagram & $N_0$ & $N_1$ & $N_2$ & $N_3$ & $N_4$ & Total $N$ \\
\midrule
$1$ & \texttt{18nh\_00706780}  & $24$ & $18$ &  $6$ & $12$ & $12$ &  $72$ \\
$2$ & \texttt{18nh\_00942727}  &  $6$ &  $6$ & $12$ & $30$ &  $6$ &  $60$ \\
$3$ & \texttt{19nh\_016363118} &  $6$ & $18$ & $18$ & $18$ & $12$ &  $72$ \\
$4$ & \texttt{19nh\_025907390} & $24$ & $24$ & $18$ &  $6$ &  $6$ &  $78$ \\
$5$ & \texttt{19nh\_025898759} &  $0$ & $12$ & $12$ & $18$ & $18$ &  $60$ \\
$6$ & \texttt{19nh\_098035834} & $18$ & $30$ & $36$ & $24$ & $18$ & $126$ \\
$7$ & \texttt{K15n33471}       & $18$ & $36$ & $36$ & $36$ & $18$ & $144$ \\
$8$ & \texttt{K15n137921}      & $24$ & $12$ & $12$ & $24$ & $36$ & $108$ \\
$9$ & \texttt{16n843878}       & $30$ & $36$ & $36$ & $12$ & $18$ & $132$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{computation}\label{comp:nine-data}
For each knot $A_j$ ($1 \le j \le 9$) in Table~\ref{tab:nine}:
\begin{enumerate}
\item[(1)] $\Delta_{A_j}(t) \doteqrel (t^2 - t + 1)^2 = \ph(t)^2$, $\dim_k V_{A_j} = 2$, and the polar $\F_5$-bilinear form $B_{A_j}(v,w) = Q_{A_j}(v+w) - Q_{A_j}(v) - Q_{A_j}(w)$ is nonsingular (determinant $4 \in \F_5^\times$ in the computed basis).
\item[(2)] Exactly six of the $26$ projective $k$-lines in $V_{A_j}$ are isotropic ($Q_{A_j} \equiv 0$). On each of these six isotropic lines there exist a nonzero $v$, a prime $\ell \in \{19, 59, 79\}$, a reduction $\zeta_5 \mapsto \bar{\zeta}_5 \in \F_{\ell^2}^\times$, and a norm-one element $u \in \F_{\ell^2}^\times$ ($u^{\ell+1}=1$) such that $D_{A_j,v}$ has nonzero reduction in $\F_{\ell^2}[T]$ and $m_u(D_{A_j,v}) = 1$.
\item[(3)] At $\ell = 19$ with $\bar{\zeta}_5 = 2 + 4i$ and $u = i$, all $625$ determinants $D_{A_j,v}$ ($v \in V_{A_j}$) have nonzero reduction in $\F_{19^2}[T]$, $m_i(D_{A_j,0}) = 0$, and the counts $(N_0,\dots,N_4, N)$ equal those in Table~\ref{tab:nine}. In particular:
  \begin{enumerate}
  \item[(A)] the nine ordered pairs $(N, N_0)$ are pairwise distinct;
  \item[(B)] no row is symmetric under $q \mapsto -q \pmod 5$ (that is, $(N_1, N_2) \neq (N_4, N_3)$ in every row);
  \item[(C)] every row total $N$ satisfies $48 < N < 150$.
  \end{enumerate}
\end{enumerate}
\end{computation}

Details of the finite-field interpolation and repeated gcd algorithm verifying Computation~\ref{comp:nine-data} are given in Section~\ref{subsec:repro-nine}.

\subsection{Simultaneous disk constraints on the character space}\label{subsec:nine-disk}

Let $J = (\cs_{i \in S} \varepsilon_i A_{k(i)}) \cs \Ex$, where $S$ is a finite index set, $\varepsilon_i \in \{+1,-1\}$, and $\ph \nmid \Delta_{\Ex}$ over $\Q$. Suppose $J$ bounds a locally flat disk $D$ in an integral homology ball $B$ with exterior $X = B \setminus \operatorname{int}(\nu(D))$ and $\partial X = M_J = S^3_0(J)$. Write $V_i = V_{A_{k(i)}}$, $Q_i = \varepsilon_i Q_{A_{k(i)}}$, $\delta_i = \delta_{A_{k(i)}}$, and $V = \bigoplus_{i \in S} V_i$. Passing to $-A_j$ preserves the knot group and positive meridian while inverting the preferred longitude, so $V_{-A_j} = V_{A_j}$, $D_{-A_j,v} \doteqrel D_{A_j,v}$ (use the transported presentation), and $Q_{-A_j} = -Q_{A_j}$.

\begin{proposition}\label{prop:nine-disk}
Under the hypotheses above, there exists an $\F_{25}$-linear subspace $E \subseteq V$ such that:
\begin{enumerate}
\item[(1)] $\sum_{i \in S} Q_i(x_i) = 0$ for all $x = (x_i)_{i \in S} \in E$, and $E = E^\perp$ with respect to the $\F_5$-bilinear polar form of $\sum_{i \in S} Q_i$;
\item[(2)] for every $x \in E$, every prime $\ell \equiv -1 \pmod 5$ with $\ell \equiv 3 \pmod 4$, every fixed reduction $\zeta_5 \mapsto \bar{\zeta}_5 \in \F_{\ell^2}^\times$, and every $u \in \F_{\ell^2}^\times$ with $u^{\ell+1} = 1$, the multiplicity $m_u\bigl(\prod_{i \in S} D_{A_{k(i)}, x_i} \cdot D_{\Ex, 0}\bigr)$ is even whenever each factor in the product has nonzero reduction modulo~$\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Construction of $E$.} By topological normal-bundle existence and finite CW type~\cite[Theorems~3.16 and~5.16]{FNOP2025}, $X$ has finite CW homotopy type and the meridian inclusion $S^1 \to X$ is an integral homology equivalence. For every field $F$, $H_*(X_\infty;F)$ is finitely generated over the PID $F[t^{\pm 1}]$, and the Wang/Milnor exact sequence makes $t - 1$ surjective in degrees $\ge 1$ (in degree~$1$ because $H_1(X;F) \xrightarrow{\sim} H_0(X_\infty;F)$), ruling out free summands; hence $\dim_F H_*(X_\infty;F) < \infty$.

The following argument uses Milnor duality only for the cyclic cover of the smooth closed three-manifold $M_J$~\cite[\S4, pp.~123--126]{Milnor1968}. For the topological disk exterior we use twisted duality on the compact pair~\cite[Theorem~A.15]{FNOP2025}. Put
\[
  P = \im\bigl(H^1(X_\infty;\Q) \longrightarrow H^1(M_{J,\infty};\Q)\bigr)
\]
and write $A=H_1(M_{J,\infty};\Q)$, $L=H_1(X_\infty;\Q)$. Milnor duality makes $\Omega(u,w)=\langle u\smile w,[\widehat\Sigma]\rangle$ nonsingular, with $\widehat\Sigma$ a lift of a capped Seifert surface. A proper lift of a circle-valued height on $X$ pulls the compactly supported orientation class of the real line back to a class whose dual is a relative $3$-class bounding $[\widehat\Sigma]$ up to sign. Indeed the boundary height can be chosen dual to the capped surface, with that surface as a regular fiber, and extended up to homotopy since the integral degree-one class extends. Thus $P$ is isotropic.
For its dimension, over $\Lambda_{\Q}$ the boundary map to $A$ is, by naturality of duality and universal coefficients, conjugate up to sign to $\Ext^1(L,\Lambda_{\Q})\to\Ext^1(A,\Lambda_{\Q})$. The Hom terms vanish by torsion. The image has the same rational dimension as $\im(A\to L)$ by cyclic decomposition and exactness of $\Ext^1$ on torsion modules. It is also the kernel of $A\to L$. Dualizing over $\Q$ proves $\dim P=\frac12\dim A$, so $P$ is a $t$-invariant Lagrangian.
Because $\ph(t) = t^2 - t + 1$ is self-reciprocal, the $\ph$-primary component $H^1(M_{J,\infty};\Q)_{\ph}$ splits orthogonally from all other primary components, and $E_{\Q} = P \cap H^1(M_{J,\infty};\Q)_{\ph}$ is a $t$-invariant Lagrangian inside it.

Since $\ph \nmid \Delta_{\Ex}$ in $\Q[t^{\pm 1}]$ and $\Delta_{A_j} \doteqrel \ph^2$, we have $H^1(M_{J,\infty};\Q)_{\ph} = \bigoplus_{i \in S} (\Lambda_i \otimes_{\Z} \Q)$, where $\Lambda_i = \Hom_{\Z}(H_1(E_{A_{k(i)},\infty};\Z), \Z)$ (longitudinal filling does not alter $H_1$ of the infinite cyclic cover because a lifted longitude bounds a lifted Seifert surface). Each $H_1(E_{A_{k(i)},\infty};\Z)$ is free abelian of rank~$4$: its square Seifert presentation matrix $tV - V^T$ has determinant $\pm1$ at $t=1$, hence remains injective modulo every prime, ruling out $\Z$-torsion, while its monic annihilator $\ph^2$ has constant term $+1$. Set $E_{\Z} = E_{\Q} \cap \bigoplus_{i \in S} \Lambda_i$, a saturated $\Z$-direct summand of half rank~$2|S|$, and set $E = E_{\Z} / 5E_{\Z}$. For each summand, $\Lambda_i / 5\Lambda_i \hookrightarrow H^1(E_{A_{k(i)},\infty};\F_5)$ is injective into a $4$-dimensional space that equals $V_i$ by Computation~\ref{comp:nine-data}(1). Thus $\Lambda_i / 5\Lambda_i = V_i$, and $E \subseteq V$ has $\F_5$-dimension $2|S|$ (hence $\F_{25}$-dimension $|S|$) and is $t$-invariant, hence $\F_{25}$-linear. Moreover, $\Omega$ takes integral values on $\bigoplus_{i \in S} \Lambda_i$ and vanishes on $E_{\Z}$, so $\Omega|_E \equiv 0 \pmod 5$.

\emph{Step 2: Identification of the quadratic form.} On a single knot $K = A_j$, let $v \in V_K$ and $x = \Tr \circ v \in H^1(E_{K,\infty};\F_5)$, so $v(a) = \alpha x(a) + \beta x(ta)$ with $\alpha = 2 + 2\omega$ and $\beta = 2 + \omega$. Because $\lambda_K$ bounds a lifted Seifert surface in $E_{K,\infty}$, it equals a product of commutators $\prod_r [a_r, b_r]$ of a symplectic basis of the surface, so its central coordinate in $H_5$ is, up to a single universal orientation sign independent of $K$ and $v$,
\[
  Q_K(v) = \sum_r [v(a_r), v(b_r)] = [\alpha,\beta] \sum_r \bigl(x(a_r)x(tb_r) - x(ta_r)x(b_r)\bigr) = [\alpha,\beta]\,\Omega_K(x, tx).
\]
Indeed the commutator in $H_5$ contributes $3[a,b]-3[b,a]=6[a,b]=[a,b]$. Here $[\alpha,\beta] \neq 0$ in $\F_5$ (in fact $[\alpha,\beta] = 1$, and $Q_K \neq 0$ by Computation~\ref{comp:nine-data}). Since $tE = E$ and $\Omega = \sum_{i \in S} \varepsilon_i \Omega_{A_{k(i)}}$ vanishes on $E$, we obtain $\sum_{i \in S} Q_i(x_i) = 0$ for all $x \in E$. Polarizing shows that the polar form of $\sum_{i \in S} Q_i$ is a nonzero scalar multiple of $\Omega(x, (t - t^{-1})y)$; since $(t - t^{-1})^2 = (2\omega - 1)^2 = -3 = 2 \in \F_5^\times$, multiplication by $t - t^{-1}$ is invertible on $V$. Hence $E \subseteq E^\perp$ with respect to the nonsingular polar form, and $\dim_{\F_{25}} E = |S| = \frac{1}{2}\dim_{\F_{25}} V$ gives $E = E^\perp$.

\emph{Step 3: Five-adic character extension.} Let $x \in E \setminus \{0\}$ be the reduction of $\hat{x} \in E_{\Z}$. Choose $\hat{y} \in H^1(X_\infty;\Q)_{\ph}$ restricting to $\hat{x}$ (applying the $t$-equivariant primary projector to any lift in $P$). Choose $k\ge1$ with $\ph(t)^k\hat y=0$. The monic polynomial $\ph^k$ has constant term $1$, so every positive or negative translate of $\hat y$ is an integral combination of its first $2k$ translates. Evaluate these on a finite $\Z[t^{\pm1}]$-generating set for $H_1(X_\infty;\Z)$ and clear denominators. Thus $\hat y$ and all $(t^6-1)^r\hat y$ take values in $\frac1M\Z$ for a single $M\ge1$. Write $M = 5^{s-1} M'$ with $s \ge 1$ and $5 \nmid M'$, pick $c \in \Z$ with $c M' \equiv 1 \pmod 5$, and define
\[
  \psi = \tfrac{1}{5} c M' \hat{y} \bmod \Z \colon H_1(X_\infty;\Z) \longrightarrow 5^{-s}\Z / \Z.
\]
On $H_1(M_{J,\infty};\Z)$, $\hat{x}$ is integral, so $\psi$ restricts to $\frac{1}{5} c M' \hat{x} \equiv \frac{1}{5}(\Tr \circ x) \pmod{\Z}$. Because $\ph^k(\hat{y}) = 0$ and hence $(t^6 - 1)^k \hat{y} = 0$ for some $k \ge 1$, expanding
\[
  (t^{6 \cdot 5^e} - 1)\hat{y} = \sum_{r=1}^{k-1} \binom{5^e}{r} (t^6 - 1)^r \hat{y}
\]
and noting that $v_5\binom{5^e}{r} = e - v_5(r) \to \infty$ as $e \to \infty$ shows that $\psi$ is invariant under $t^n$, $n = 6 \cdot 5^e$, for all sufficiently large $e$.

\emph{Step 4: Norm factorization on the $n$-fold cover.} Put $K_s = \Q(\zeta_{5^s})$ and $R_S = K_s[S^{\pm 1}]$. Denote by $X_n$ and $M_n$ the $n$-fold cyclic covers ($n = 6 \cdot 5^e$) and by $\mu$ the common positive meridian. Extending $\psi$ by $\psi(\mu^n) = 0$ yields a character of $\pi_1(X_n)$ and local coefficient systems $(R_S)_\psi$ on $X_n$ and $M_n$, where $\mu^n$ acts by $S$.
\begin{enumerate}
\item[(i)] $H_*(X_n; (R_S)_\psi)$ is $R_S$-torsion: localizing $\Z[\zeta_{5^s}][S^{\pm 1}]$ at the prime ideal $(1 - \zeta_{5^s})$ and reducing modulo $(1 - \zeta_{5^s})$ trivializes $\zeta_{5^s} \mapsto 1$ and sends the chain complex to that of $X_\infty$ over $\F_5(S)$ ($S = t^n$), which is acyclic because $\dim_{\F_5} H_*(X_\infty;\F_5) < \infty$. Semicontinuity of matrix ranks forces acyclicity over $K_s(S)$.
\item[(ii)] Because $x \neq 0$, $\psi|_{\pi_1(M_{J,\infty})} \neq 0$, so $H_0(M_n; (R_S)_\psi) = H_0(X_n; (R_S)_\psi) = 0$.
\item[(iii)] Over the PID $R_S$ with unitary involution $\bar{f}(S) = \overline{f(S^{-1})}$, all homology modules of $X_n$, $M_n$, and $(X_n, M_n)$ are torsion, $H_3(X_n, M_n) = H_2(M_n) = 0$ by duality and~(ii), and $\ord H_r(X_n, M_n) \doteqrel \overline{\ord H_{3-r}(X_n)}$. In the exact sequence
\[
  0 \to H_2(X_n) \to H_2(X_n, M_n) \to H_1(M_n) \to H_1(X_n) \to H_1(X_n, M_n) \to 0,
\]
writing $h_r = \ord H_r(X_n)$ and $k_0, i_0$ for the orders of the kernel and image of $H_1(M_n) \to H_1(X_n)$ gives $h_2 k_0 \doteqrel \bar{h}_1$ and $i_0 \bar{h}_2 \doteqrel h_1$, whence $h_2 k_0 \doteqrel \bar{i}_0 h_2$, $k_0 \doteqrel \bar{i}_0$, and $\ord H_1(M_n; (R_S)_\psi) \doteqrel i_0 \bar{i}_0$.
\item[(iv)] Both $\ord H_1(M_n; (R_S)_\psi)(S)$ and $\ord H_1(M_6; (K_s[T^{\pm 1}])_x)(T)$ are characteristic polynomials of $\mu^n = (\mu^6)^{5^e}$ and $\mu^6$, respectively, on the same finite-dimensional space $H_1(M_{J,\infty}; (K_s)_x)$; hence the former is obtained from the latter by raising every root to the $5^e$-th power.
\item[(v)] Over $R_T = K_s[T^{\pm 1}]$, $H_1(M_6; (R_T)_x)$ is torsion by~(iv) and $H_0(M_6; (R_T)_x) = 0$, so duality gives $H_2(M_6; (R_T)_x) = 0$. Excision on the zero-surgery filling torus $D^2 \times S^1$ (whose core $\mu^6$ acts by $T$) yields $H_2(M_6, E_{J,6}; (R_T)_x) \cong R_T/(T-1)$ and $H_1 = 0$, hence an exact sequence
\[
  0 \longrightarrow R_T/(T-1) \longrightarrow H_1(E_{J,6}; (R_T)_x) \longrightarrow H_1(M_6; (R_T)_x) \longrightarrow 0.
\]
To see the second factor, use right row coefficients acting by $\rho_x$ in the Fox complex. Its first row vector over the index-six subgroup affords the specified character, and its six coset translates are a basis up to units. Thus the complex computes the sixfold exterior homology by induction. A redundant Wirtinger relation can be dropped without changing $H_1$. The $x_0$-circle has zero twisted $H_1$ and $H_0$ of order $\det(\rho_x(x_0)-I_6)$ up to units. Since the exterior has zero $H_0$, the exact sequence relative to this circle identifies the deleted determinant with the exterior order times a second factor $\det(\rho_x(x_0) - I_6) = T - 1$ up to a unit, so $D_{J,x}(T) \doteqrel (T - 1)^2 \ord H_1(M_6; (R_T)_x)$.
\item[(vi)] Decomposing $E_J$ along meridional annuli presents $\pi_1(E_J)$ as an amalgam over $\langle x_0 \rangle$, making the $x_0$-deleted induced Fox matrix block diagonal; thus $D_{J,x} \doteqrel \prod_{i \in S} D_{A_{k(i)}, x_i} \cdot D_{\Ex, 0}$. For $x = 0$, $D_{J,0}(T) \doteqrel \prod_{\theta^6 = T} \Delta_J(\theta)$ is already a reciprocal norm (with $s = 1$, $e = 0$) by the following version of Fox--Milnor factorization (compare~\cite[Theorem~2]{FoxMilnor1966}). Indeed $P = P^\perp$ pairs $H^1(M_{J,\infty};\Q)/P$ with $P^*$ under $t \mapsto t^{-1}$.
\end{enumerate}

\emph{Step 5: Reduction and root-multiplicity parity.} For any polynomial $g(T)$, set $N_e(g)(S) = \prod_{\theta^{5^e} = S} g(\theta)$; this pushes forward the multiset of nonzero roots by $r \mapsto r^{5^e}$ (adding multiplicities at collisions) and commutes with reduction modulo primes. Let $\mathfrak{l}$ be the prime of $\Z[\zeta_{5^s}]$ above $\ell$ extending the chosen reduction $\zeta_5 \mapsto \bar{\zeta}_5 \in \F_{\ell^2}^\times$. Because $\ell \equiv -1 \pmod 5$, the multiplicative order of $\ell$ modulo $5^s$ has the form $2 \cdot 5^r$, so $\ell^h \equiv -1 \pmod{5^s}$ with $h = 5^r$ odd. Complex conjugation on $K_s$ therefore fixes $\mathfrak{l}$ and acts on the residue field by the $\ell^h$-power Frobenius automorphism.

Take the literal integral product $g(T) = \prod_{i \in S} D_{A_{k(i)}, x_i}(T) \cdot D_{\Ex, 0}(T)$, which is nonzero modulo $\mathfrak{l}$ by hypothesis. By Step~4, for large $e$ (and any $e \ge 0$ when $x = 0$) we have $N_e(g)(S) = c S^m f(S)\bar{f}(S)$ in $K_s[S^{\pm 1}]$ with $c \in K_s^\times$. Clearing content at $\mathfrak{l}$ so that $f$ (and hence $\bar{f}$) is $\mathfrak{l}$-integral with unit $\mathfrak{l}$-adic content forces $c$ to be an $\mathfrak{l}$-adic unit as well. Reducing modulo $\mathfrak{l}$, for any $w \in \overline{\F}_\ell^\times$ satisfying $w^{\ell^h + 1} = 1$, inversion composed with the $\ell^h$-power map fixes $w$, so $w$ occurs with equal multiplicity (possibly zero) in the reductions of $f$ and $\bar{f}$, and hence with even multiplicity in $N_e(g) \bmod \mathfrak{l}$. Applying this to $w = u^{5^e}$---which satisfies $w^{\ell^h + 1} = (u^{\ell+1})^{5^e(\ell^{h-1} - \ell^{h-2} + \dots + 1)} = 1$ because $u^{\ell+1} = 1$ and $h$ is odd---shows that the number of nonzero roots $r$ of $g \bmod \mathfrak{l}$ satisfying $(r/u)^{5^e} = 1$ is even. For $e$ exceeding the $5$-adic root-order bound of $g \bmod \mathfrak{l}$, this count is precisely $m_u(g)$.
\end{proof}

\begin{lemma}\label{lem:nine-single}
For the subspace $E \subseteq V$ of Proposition~\ref{prop:nine-disk}:
\begin{enumerate}
\item[(a)] $\sum_{i \in S} \delta_i(x_i) = 0$ in $\F_2$ for every $x \in E$;
\item[(b)] $E \cap V_i = \{0\}$ for every $i \in S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\Delta_{\Ex}(1) = \pm 1$, $D_{\Ex,0}(T) \doteqrel \prod_{\theta^6 = T} \Delta_{\Ex}(\theta)$ is nonzero modulo every odd prime~$\ell$, and for each $j \in \{1,\dots,9\}$, $D_{A_j,0}(T) \doteqrel \prod_{\theta^6 = T} \ph(\theta)^2$ is a square up to units and monomials, so $m_u(D_{A_j,0})$ is even. Applying Proposition~\ref{prop:nine-disk}(2) at $x = 0 \in E$ proves that $m_u(D_{\Ex,0})$ is even for every admissible $(\ell, u)$. Assertion~(a) now follows from Proposition~\ref{prop:nine-disk}(2) at $\ell = 19$, $u = i$, using Computation~\ref{comp:nine-data}(3) (all factors are nonzero modulo~$19$) and additivity of $m_i$ on products. For~(b), any nonzero $E \cap V_i$ is an $\F_{25}$-subspace on which $Q_i \equiv 0$, hence contains one of the six isotropic $k$-lines of $V_i$. Picking $(v, \ell, \bar{\zeta}_5, u)$ on that line from Computation~\ref{comp:nine-data}(2) and placing $v$ in coordinate~$i$ and $0$ in all other coordinates gives a vector in $E$ for which $m_u(D_{A_{k(i)},v}) = 1$ while all remaining factors are at $0$ with even $m_u$, contradicting Proposition~\ref{prop:nine-disk}(2).
\end{proof}

For a single copy ($|S| = 1$), $\dim_{\F_{25}} E = 1$ forces $E \cap V_1 = E \neq \{0\}$, contradicting Lemma~\ref{lem:nine-single}(b); this recovers the individual exclusions of $A_1,\dots,A_9$ in our setting (compare~\cite[Theorem~409]{Tark2026} and~\cite[\S2 and Proposition~2]{Brejevs2026}).

\subsection{Fiber averaging across arbitrary signed sums}\label{subsec:nine-sums}

\begin{proof}[Proof of Theorem~\ref{thm:nine-main}]
Suppose for contradiction that $\alpha \neq 0$ in $\Z^9$, and expand $\cs_{j=1}^9 \alpha_j A_j$ into $m = \sum_{j=1}^9 |\alpha_j| \ge 1$ individual summands indexed by $S$, so that all occurrences of the same knot $A_j$ carry the same sign $\varepsilon_i = \sgn(\alpha_j) \in \{+1,-1\}$. Although the polar form of $\sum_{i \in S} Q_i$ takes values in $\F_5$, multiplication by $\omega$ is an isometry, so the orthogonal complement of any $k$-subspace is again a $k$-subspace. All dimensions below are over $k = \F_{25}$, all orthogonal complements are for the signed polar forms, and $\pi_i \colon E \to V_i$ denotes coordinate projection.

\emph{Step 1.} For every $i \in S$, $(\pi_i(E))^\perp = \{v \in V_i : \text{the } i\text{-supported vector } v \text{ lies in } E^\perp = E\} = E \cap V_i = \{0\}$ by Lemma~\ref{lem:nine-single}(b), so $\pi_i \colon E \twoheadrightarrow V_i$ is surjective.

\emph{Step 2.} Note that $\delta_j(0) = 0$ for every $j$ by Computation~\ref{comp:nine-data}(3). For $i \neq r$ in $S$, put $E_{ir} = E \cap (V_i \oplus V_r)$. By Lemma~\ref{lem:nine-single}(b), $E_{ir}$ projects injectively to both $V_i$ and $V_r$, so $\dim E_{ir} \le 2$. If $\dim E_{ir} = 2$, then $E_{ir}$ is the graph of a $k$-linear isomorphism $\varphi \colon V_i \xrightarrow{\sim} V_r$ satisfying $Q_r(\varphi(v)) = -Q_i(v)$ by Proposition~\ref{prop:nine-disk}(1) and $\delta_r(\varphi(v)) = \delta_i(v)$ by Lemma~\ref{lem:nine-single}(a) (since $\delta_s(0) = 0$ on all coordinates $s \notin \{i,r\}$). If $k(i) \neq k(r)$, bijectivity of $\varphi$ forces $A_{k(i)}$ and $A_{k(r)}$ to share $(N, N_0)$, contradicting property~(A) of Computation~\ref{comp:nine-data}(3). If $k(i) = k(r)$, then $\varepsilon_i = \varepsilon_r$, so $Q_{A_{k(i)}}(\varphi(v)) = -Q_{A_{k(i)}}(v)$, forcing $N_q = N_{-q}$ for all $q \in \F_5$ and contradicting property~(B). Hence $\dim E_{ir} \le 1$ for all $i \neq r$.

\emph{Step 3.} Let $H_{ir}$ be the projection of $E$ to $V_i \oplus V_r$, so $H_{ir} = E_{ir}^\perp$. If $E_{ir} = \{0\}$, then $H_{ir} = V_i \oplus V_r$. If $\dim E_{ir} = 1$, then $\dim H_{ir} = 3$ and $H_{ir} \twoheadrightarrow V_r$ is surjective (by Step~1), so $C_{ir} = \{v \in V_i : (v,0) \in H_{ir}\}$ is a $1$-dimensional $k$-line in $V_i$ equal to $\pi_i(E_{ir})^\perp$. Whenever $r \neq r'$ both satisfy $\dim E_{ir} = \dim E_{ir'} = 1$, any two vectors in $E_{ir}$ and $E_{ir'}$ lie in $E = E^\perp$ and overlap only in coordinate~$i$, whence $\pi_i(E_{ir}) \perp \pi_i(E_{ir'})$ in $V_i$. Because $\dim V_i = 2$, the orthogonal complement of a line in $V_i$ is a single line (possibly the line itself if isotropic); consequently, at most two distinct lines occur among $\{\pi_i(E_{ir})\}$, and therefore \emph{at most two distinct lines} occur among $\{C_{ir} : r \neq i,\ \dim E_{ir} = 1\}$.

\emph{Step 4.} Fix $i \in S$. By Step~1, for every $v \in V_i$ the fiber $F_v = \{x \in E : \pi_i(x) = v\}$ is an affine $\F_{25}$-subspace of cardinality $25^{|S|-2}$, which is \emph{odd}. Summing $\sum_{r \in S} \delta_r(x_r) = 0$ (Lemma~\ref{lem:nine-single}(a)) over $x \in F_v$ in $\F_2$ leaves $|F_v|\,\delta_i(v) = \delta_i(v)$ from coordinate~$i$. For each $r \neq i$:
\begin{itemize}
\item if $H_{ir} = V_i \oplus V_r$, then $x_r$ is equidistributed over $V_r$ along $F_v$ ($25^{|S|-4}$ times each value in $V_r$), so $\sum_{x \in F_v} \delta_r(x_r)$ is independent of $v$;
\item if $\dim E_{ir} = 1$, then for any $c \in C_{ir}$ there exists $e \in E$ with $\pi_i(e) = c$ and $\pi_r(e) = 0$; translating $F_v$ by $e$ maps $F_v$ bijectively onto $F_{v+c}$ while preserving $x_r$, so $\sum_{x \in F_v} \delta_r(x_r)$ depends only on the coset $v + C_{ir}$.
\end{itemize}
Grouping all $r \neq i$ by the at most two lines $C, C' \subset V_i$ from Step~3 (completing the list to two distinct $k$-lines if necessary, and absorbing constants into the first term), we obtain functions $\alpha \colon V_i / C \to \F_2$ and $\beta \colon V_i / C' \to \F_2$ such that
\begin{equation}\label{eq:line-decomp}
  \delta_i(v) = \alpha(v + C) + \beta(v + C') \qquad (v \in V_i).
\end{equation}
Because multiplication by $\omega$ maps $F_v$ to $F_{\omega v}$ and leaves every summand's fiber sum $\sum_{x \in F_v} \delta_r(x_r)$ invariant, $\alpha$ and $\beta$ are defined from $\omega$-invariant summands and are therefore $\omega$-invariant on the $25$-element lines $V_i/C$ and $V_i/C'$. Under $V_i \xrightarrow{\sim} (V_i/C) \times (V_i/C')$, the $24$ nonzero elements of each factor partition into four $\omega$-orbits of size~$6$, so $k_1 = \#\alpha^{-1}(1)$ and $k_2 = \#\beta^{-1}(1)$ satisfy $k_1, k_2 \equiv 0 \text{ or } 1 \pmod 6$, and the support size $N = \#\delta_i^{-1}(1)$ equals
\[
  N = k_1(25 - k_2) + k_2(25 - k_1) = 25(k_1 + k_2) - 2k_1 k_2.
\]
Replacing $(\alpha, \beta)$ by $(1+\alpha, 1+\beta)$ leaves $\alpha + \beta$ unchanged and replaces $(k_1, k_2)$ by $(25 - k_1, 25 - k_2)$, so we may assume $h = k_1 + k_2 \le 25$. If $k_1, k_2 \le 1$, then $N \in \{0, 25, 48\}$. Otherwise $h \ge 6$: for $h = 6$ the congruence forces $\{k_1, k_2\} = \{6, 0\}$ and $N = 150$, while for $7 \le h \le 25$ we have $2k_1 k_2 \le h^2/2$ and thus $N \ge 25h - h^2/2 \ge 25 \cdot 7 - 49/2 > 150$. Hence no integer in $(48, 150)$ can occur, contradicting property~(C) of Computation~\ref{comp:nine-data}(3).
\end{proof}

\begin{remark}
Two controls\label{rem:nine-necessity} illustrate Steps~2 and~4. In particular, if $A_j$ and $-A_j$ are both present, the diagonal subspace $\{(v,v) : v \in V_{A_j}\}$ satisfies Proposition~\ref{prop:nine-disk} (as required since $A_j \cs (-A_j)$ is ribbon), and without the congruence $k_1, k_2 \in \{0,1\} \pmod 6$, taking $k_1 = k_2 = 3$ would produce $25(6) - 18 = 132$, the total for $A_9 = \texttt{16n843878}$.
\end{remark}

\section{The sixteen-knot \texorpdfstring{$p_+ p_-$}{p+ p-} census: cochains and disk identities}\label{sec:sixteen-cochains}

We now turn to the sixteen knots $B_1,\dots,B_{16}$ of Table~\ref{tab:sixteen}. Work over the real quadratic field $F = \Q(\sqrt{5}) \subset \R$ ($\sqrt{5} > 0$) with Galois involution $\sigma(\sqrt{5}) = -\sqrt{5}$ and norm $\Nm(u) = u\,\sigma(u)$. Set
\begin{equation}\label{eq:weights-abcd}
  a = \frac{1 + \sqrt{5}}{2}, \qquad b = \sigma(a) = \frac{1 - \sqrt{5}}{2}, \qquad c = -a, \qquad d = -b,
\end{equation}
so $a,b$ are the roots of $p_+(t) = t^2 - t - 1$, $c,d$ are the roots of $p_-(t) = t^2 + t - 1$, $ab = cd = -1$, and $bc = ad = 1$.

\subsection{Normalized group cochains and sign acyclicity}\label{subsec:cochains}

Let $\pi$ be a group equipped with a height homomorphism $h \colon \pi \to \Z$ and an element $\mu \in \pi$ with $h(\mu) = 1$. For any $u \in F^\times$, denote by $F_u$ the $\pi$-module $F$ on which $g \in \pi$ acts by $u^{h(g)}$. When $u \neq 1$, every cohomology class in $H^1(\pi; F_u)$ has a unique $1$-cocycle representative $x \colon \pi \to F$ normalized by $x(\mu) = 0$ (since $\delta(1)(g) = (u^{h(g)} - 1) \cdot 1$ evaluates to $u - 1 \neq 0$ at $\mu$), satisfying $x(g g') = x(g) + u^{h(g)} x(g')$. For any $\lambda \in \pi$ with $h(\lambda) = 0$ commuting with $\mu$, $x(\mu \lambda) = x(\lambda \mu)$ gives $(1 - u)x(\lambda) = 0$, so $x(\lambda) = 0$.

For normalized $1$-cocycles $x,y$ of weights $r,s \in F^\times$ with $rs = \pm 1$, we seek a normalized $1$-cochain $v = v_{x,y} \colon \pi \to F$ solving $\delta v = -x \smile y$ with $v(\mu) = 0$, that is,
\begin{equation}\label{eq:primitive}
  v(g g') = v(g) + (rs)^{h(g)} v(g') + x(g)\, s^{h(g)} y(g'), \qquad v(\mu) = 0.
\end{equation}
For a repeated cocycle $x$ of any weight $r$, we also set $v_{x,x}(g) = \frac{1}{2} x(g)^2$, which satisfies $\delta v_{x,x} = -x \smile x$ and $v_{x,x}(\mu) = 0$ directly. Whenever $v_{x,y}$ and $v_{y,z}$ are defined for normalized $1$-cocycles $x,y,z$ of weights $r,s,w$, the Leibniz rule for cup products makes
\begin{equation}\label{eq:triple-cocycle}
  \Tprod(x,y,z) = x \smile v_{y,z} + v_{x,y} \smile z, \qquad
  \Tprod(x,y,z)(g,g') = x(g) (sw)^{h(g)} v_{y,z}(g') + v_{x,y}(g) w^{h(g)} z(g'),
\end{equation}
a normalized $2$-cocycle of weight $rsw$.

\begin{lemma}\label{lem:sign-acyclic}
Let $\pi$ be the fundamental group of a knot exterior $E_K$, or of the exterior $X$ of a locally flat disk $D$ in an integral (or mod-two) homology ball, with $h \colon \pi \to \Z$ the primitive height. Choose $\mu$ of height one, using the positive meridian in the integral-ball or knot-exterior case. Then for every pair of normalized $1$-cocycles $x,y$ of weights $r,s$ with $rs = \pm 1$ (where $h(\mu) = 1$), equation~\eqref{eq:primitive} admits a unique solution $v_{x,y}$. It depends bilinearly on $(x,y)$ and is natural under homomorphisms preserving $(h,\mu)$.
\end{lemma}

\begin{proof}
Both $E_K$ and $X$ have finite CW homotopy type, and by excision with a topological tubular neighborhood of $D$~\cite[Theorems~3.16 and~5.16]{FNOP2025}, the meridian circle induces an isomorphism on $H_*(-;\F_2)$ (and on $H_*(-;\Z)$ when the ambient ball is an integral homology ball, where $h(\mu) = 1$). Specializing the $\Z[t^{\pm 1}]$-cellular boundary matrices of the connected infinite cyclic cover at $t = -1$ and comparing modulo~$2$ with $t = +1$ shows that matrix ranks over $F$ at $t = -1$ are at least the $\F_2$-ranks at $t = +1$. Consequently $H_j(-; F_{-1}) = 0$ for all $j \ge 2$; $H_0(-; F_{-1}) = 0$ since $-1 \neq 1$; and $\chi = 0$ forces $H_1(-; F_{-1}) = 0$, whence $H^*(-; F_{-1}) = 0$. (This mod-two rank comparison does not hold for arbitrary rational homology balls with even-torsion exteriors.) For trivial coefficients $F_{+1} = F$, $H^2(-; F_{+1}) = 0$ as well because the space is a rational homology circle.

Since the classifying map to $B\pi$ induces an isomorphism on $H^1$ and an injection $H^2(\pi; F_{\pm 1}) \hookrightarrow H^2(-; F_{\pm 1}) = 0$, the class $-[x \smile y] \in H^2(\pi; F_{rs})$ vanishes, so a solution $v$ to $\delta v = -x \smile y$ exists. Two solutions differ by a $1$-cocycle in $Z^1(\pi; F_{rs})$: when $rs = 1$, $H^1(\pi; F) = F \cdot h$, and when $rs = -1$, $H^1(\pi; F_{-1}) = 0$ so every $1$-cocycle is a coboundary $g \mapsto ((-1)^{h(g)} - 1)c_0$. In both cases imposing $v(\mu) = 0$ when $h(\mu) = 1$ eliminates the one-dimensional ambiguity uniquely. Bilinearity and naturality follow immediately from uniqueness.
\end{proof}

\subsection{Triple-product invariants on the sixteen diagrams}\label{subsec:sixteen-invariants}

Let $K$ be a knot whose Alexander polynomial $\Delta_K(t)$ contains each of $p_+$ and $p_-$ with multiplicity~$1$. For each root $u \in \{a,b,c,d\}$, universal coefficients identifies $H^1(E_K; F_u) \cong \Hom_{\Lambda_{\Q}}(H_1(E_{K,\infty};\Q), F_u)$, which is $1$-dimensional by simplicity of $u$; $\chi(E_K) = 0$ and $H^0(E_K; F_u) = 0$ then give $\dim_F H^2(E_K; F_u) = 1$. In the short exact sequence of $\pi_1(E_K)$-modules
\[
  0 \longrightarrow F_u \longrightarrow F[\epsilon]/(\epsilon^2) \longrightarrow F_u \longrightarrow 0, \qquad t \longmapsto u(1 + \epsilon),
\]
lifting cocycles identifies the connecting map $H^1(E_K; F_u) \to H^2(E_K; F_u)$ with $h \smile -$. Because $u$ is a simple root of $\Delta_K$, after scalar extension to $F$ every $F[t^{\pm1}]$-map from the $(t-u)$-primary summand of $H_1(E_{K,\infty};F)$ to $F[\epsilon]/(\epsilon^2)$ lands inside $\epsilon F$, so the reduction map $H^1(E_K; F[\epsilon]/(\epsilon^2)) \to H^1(E_K; F_u)$ is zero and $h \smile - \colon H^1(E_K; F_u) \xrightarrow{\sim} H^2(E_K; F_u)$ is an isomorphism (which coincides with the group-cohomology cup product via $H^2(\pi_1(E_K); F_u) \hookrightarrow H^2(E_K; F_u)$).

Choose nonzero normalized $1$-cocycles $e_a \in Z^1(\pi_1(E_K); F_a)$ and $e_c \in Z^1(\pi_1(E_K); F_c)$, and set $e_b = \sigma \circ e_a$ and $e_d = \sigma \circ e_c$. Whenever $(r,s,w) \in \{a,b,c,d\}^3$ has $rs = \pm 1$ or $r=s$, and also $sw = \pm 1$, and $u = rsw \in \{a,b,c,d\}$, define $\kappa_{rsw} \in F$ by $[\Tprod(e_r, e_s, e_w)] = \kappa_{rsw} [h \smile e_u]$ in $H^2(\pi_1(E_K); F_u)$, and set
\begin{equation}\label{eq:sixteen-scalars}
  \begin{aligned}
    B &= v_{e_d, e_a}(\lambda_K), &\quad B' &= v_{e_b, e_c}(\lambda_K), &\quad P_+ &= \kappa_{aab} B', &\quad P_- &= \kappa_{ccd} B, \\
    \Jinv &= \frac{\kappa_{abc}}{B'}, &\quad \Gamma &= \frac{P_+ P_-}{(B B')^2}, &\quad s_\pm &= \sgn(P_\pm) \in \{+1, -1\},
  \end{aligned}
\end{equation}
with the ratios defined for $BB'\ne0$ and signs used when $P_+P_-\ne0$. For the sixteen knots $B, B', P_+, P_-$ are nonzero. Notice the weight products: $da = bc = +1$, $ab = cd = -1$, $abc = -c = a$, $aab = -a = c$, and $ccd = -c = a$. Because $\delta(v_{x,y} + v_{y,x} - xy) = 0$ and $(v_{x,y} + v_{y,x} - xy)(\mu_K) = 0$ at reciprocal weights $rs = +1$, uniqueness in Lemma~\ref{lem:sign-acyclic} forces $v_{x,y} + v_{y,x} = xy$; evaluating on $\lambda_K$ (where $e_u(\lambda_K) = 0$) gives $B' = v_{e_b, e_c}(\lambda_K) = \sigma(v_{e_a, e_d}(\lambda_K)) = -\sigma(B)$. Under rescaling $(e_a, e_c) \mapsto (\alpha e_a, \gamma e_c)$ ($\alpha, \gamma \in F^\times$), $(B, B')$ scales by $(\alpha\,\sigma(\gamma),\, \gamma\,\sigma(\alpha))$, $\kappa_{aab}$ scales by $\alpha^2 \sigma(\alpha)/\gamma$, $\kappa_{ccd}$ scales by $\gamma^2 \sigma(\gamma)/\alpha$, and $\kappa_{abc}$ scales by $\sigma(\alpha)\gamma$; therefore $P_+$ scales by $\Nm(\alpha)^2 > 0$, $P_-$ scales by $\Nm(\gamma)^2 > 0$, and $\Jinv, \Gamma \in F$ together with the signs $(s_+, s_-)$ are \emph{independent of the choice of $(e_a, e_c)$}. Passing to the reversed mirror $-K$ fixes $\mu_K$ and replaces $\lambda_K$ by $\lambda_K^{-1}$, which negates $B, B', P_+, P_-, \Jinv$, reverses both signs $(s_+, s_-) \mapsto (-s_+, -s_-)$, and leaves $\Gamma$ unchanged.

\begin{table}[htbp]
\caption{Exact triple-product invariants of the sixteen $p_+ p_-$ census knots, together with the cleared integer pairs $(3600\Jinv, 120000\Gamma)$ used in the companion Lean table.}\label{tab:sixteen}
\centering
\begin{tabular}{@{}rlrrcrr@{}}
\toprule
$k$ & Census diagram & $\Jinv$ & $\Gamma$ & $(s_+, s_-)$ & $3600\Jinv$ & $120000\Gamma$ \\
\midrule
 $1$ & \texttt{17nh\_0000497}   &     $1/2$ &         $1$ & $(-,-)$ &   $1800$ &   $120000$ \\
 $2$ & \texttt{18nh\_00000957}  &     $3/2$ &         $1$ & $(-,-)$ &   $5400$ &   $120000$ \\
 $3$ & \texttt{18nh\_00024996}  &   $-1/30$ &    $2/1875$ & $(-,-)$ &   $-120$ &      $128$ \\
 $4$ & \texttt{18nh\_00068958}  &  $69/400$ &   $9/40000$ & $(+,+)$ &    $621$ &       $27$ \\
 $5$ & \texttt{18nh\_00251375}  & $-21/100$ &     $1/625$ & $(-,-)$ &   $-756$ &      $192$ \\
 $6$ & \texttt{18nh\_00341340}  &     $7/2$ &     $-27/4$ & $(-,+)$ &  $12600$ &  $-810000$ \\
 $7$ & \texttt{18nh\_00584034}  &  $13/400$ &  $11/40000$ & $(+,+)$ &    $117$ &       $33$ \\
 $8$ & \texttt{19nh\_000006042} &     $3/2$ &         $4$ & $(-,-)$ &   $5400$ &   $480000$ \\
 $9$ & \texttt{19nh\_000021904} &    $-1/2$ &       $1/4$ & $(+,+)$ &  $-1800$ &    $30000$ \\
$10$ & \texttt{19nh\_000084344} &     $1/2$ &         $4$ & $(-,-)$ &   $1800$ &   $480000$ \\
$11$ & \texttt{19nh\_000132172} &    $-3/2$ &        $-2$ & $(-,+)$ &  $-5400$ &  $-240000$ \\
$12$ & \texttt{19nh\_000148734} &    $-9/2$ &       $1/4$ & $(-,-)$ & $-16200$ &    $30000$ \\
$13$ & \texttt{19nh\_000153392} &    $1/50$ &    $1/2500$ & $(-,-)$ &     $72$ &       $48$ \\
$14$ & \texttt{19nh\_000730991} &   $-3/50$ &     $7/625$ & $(-,-)$ &   $-216$ &     $1344$ \\
$15$ & \texttt{19nh\_002774413} & $-43/450$ &   $16/1875$ & $(+,+)$ &   $-344$ &     $1024$ \\
$16$ & \texttt{19nh\_003185119} &   $-11/2$ &       $-16$ & $(-,+)$ & $-19800$ & $-1920000$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{computation}\label{comp:sixteen-data}
For each knot $B_k$ ($1 \le k \le 16$) in Table~\ref{tab:sixteen} (using the planar diagram traversal convention of Section~\ref{subsec:repro-conventions}, which fixes the ordering of $(s_+, s_-)$):
\begin{enumerate}
\item[(1)] $p_+(t)$ and $p_-(t)$ each divide $\Delta_{B_k}(t)$ with multiplicity~$1$, and $\ph(t) = t^2 - t + 1$ does not divide $\Delta_{B_k}(t)$ in $\Q[t^{\pm 1}]$.
\item[(2)] $B, B', P_+, P_-, \Jinv$ are all nonzero, and $\Jinv, \Gamma \in \Q^\times$ take the exact rational values and signs $(s_+, s_-)$ displayed in Table~\ref{tab:sixteen}.
\item[(3)] The sixteen pairs $(|\Jinv|, \Gamma)$ are pairwise distinct.
\end{enumerate}
\end{computation}

\subsection{Bilinear and quartic relations on extending cocycles}\label{subsec:sixteen-relations}

Consider the connected sum $J = (\cs_{i \in I} \varepsilon_i B_{k(i)}) \cs \Ex$ of~\eqref{eq:sixteen-sum} with $|I| = n$ and $\gcd(\Delta_{\Ex}, p_+ p_-) = 1$ in $\Q[t^{\pm 1}]$, and suppose $J$ bounds a locally flat disk $D$ in an integral homology ball with exterior $X$ and $\partial X = M_J$. Splitting $E_J$ along meridional annuli presents $\pi_1(E_J)$ as the amalgam of the summand groups over $\langle \mu_J \rangle$, with $\lambda_J = \bigl(\prod_{i \in I} \lambda_i^{\varepsilon_i}\bigr) \lambda_{\Ex}$. For each $u \in \{a,b,c,d\}$, the splitting annuli, the zero-surgery solid torus, its boundary torus, and $E_{\Ex}$ are all $F_u$-acyclic (as $\mu_J$ acts by $u \neq 1$ and $\Delta_{\Ex}(u) \neq 0$). Hence $H^r(M_J; F_u) \cong \bigoplus_{i \in I} H^r(E_{B_{k(i)}}; F_u)$ for $r = 1,2$, which our chosen normalized generators $(e_a, e_b, e_c, e_d)$ identify with $F^I$. Put
\begin{equation}\label{eq:Xu-def}
  X_u = \im\bigl(H^1(X; F_u) \longrightarrow H^1(M_J; F_u)\bigr) \subseteq F^I, \qquad
  d_+ = \dim_F X_a, \qquad d_- = \dim_F X_d,
\end{equation}
so $X_b = \sigma(X_a)$ and $X_c = \sigma(X_d)$. Subscripts $i \in I$ on $B_i, B'_i, P_{\pm,i}, \Jinv_i, \Gamma_i$ denote the invariants of the unmirrored diagram $B_{k(i)}$ before applying $\varepsilon_i$.

\begin{proposition}\label{prop:sixteen-relations}
For all $x, x' \in X_a$, $y, y' \in X_b$, $z, z' \in X_c$, and $w, w' \in X_d$,
\begin{align}
  \sum_{i \in I} \varepsilon_i B_i w_i x_i &= 0, \label{eq:rel-bil} \\
  \sum_{i \in I} \varepsilon_i P_{+,i} x_i x'_i y_i y'_i &= 0, \label{eq:rel-plus} \\
  \sum_{i \in I} \varepsilon_i P_{-,i} z_i z'_i w_i w'_i &= 0, \label{eq:rel-minus} \\
  \sum_{i \in I} \varepsilon_i \Jinv_i B_i B'_i x_i y_i z_i w_i &= 0. \label{eq:rel-mixed}
\end{align}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:sign-acyclic}, extending cocycles on $\pi_1(X)$ admit unique normalized primitives $v$ restricting naturally to each summand. Since $\lambda_J = 1$ in $\pi_1(M_J)$ (and hence in $\pi_1(X)$), $v_{w,x}(\lambda_J) = 0$. Because $w$ and $x$ vanish on every individual height-zero longitude factor $\lambda_i^{\varepsilon_i}$ and $\lambda_{\Ex}$, \eqref{eq:primitive} is additive across the product $\lambda_J$, while $w|_{\pi_1(E_{\Ex})} = x|_{\pi_1(E_{\Ex})} = 0$ gives $v_{w,x}|_{\pi_1(E_{\Ex})} = 0$ by uniqueness. Since $v_{e_d, e_a}(\lambda_i^{-1}) = -v_{e_d, e_a}(\lambda_i) = -B_i$, bilinearity yields~\eqref{eq:rel-bil}.

Next, for any two classes $\eta, \xi$ on $M_J$ of reciprocal weights $u^{-1}, u \in \{a,b,c,d\}$, we claim that
\begin{equation}\label{eq:surface-eval}
  \langle \eta \smile h \smile \xi,\, [M_J] \rangle = \varepsilon_0\, v_{\eta, \xi}(\lambda_J) = \varepsilon_0 \sum_{i \in I} v_{\eta, \xi}(\lambda_i^{\varepsilon_i}),
\end{equation}
where $v_{\eta,\xi}$ is formed on $\pi_1(E_J)$ and $\varepsilon_0 \in \{+1, -1\}$ depends only on universal orientation conventions. Indeed, $h \in H^1(M_J;\Z)$ is Poincaré dual to the class of a capped Seifert surface $\widehat{\Sigma} \subset M_J$. On the uncapped Seifert surface $\Sigma \subset E_J$ (where $h|_\Sigma = 0$), the coefficient systems trivialize, $\eta \smile \xi = -\delta v_{\eta,\xi}$, and $\eta, \xi$ vanish on $\partial \Sigma = \lambda_J$. Evaluating $-\delta v_{\eta,\xi}$ on a relative fundamental $2$-chain of $(\Sigma, \partial \Sigma)$ (which closes in $M_J$ to represent $[\widehat{\Sigma}]$ once $\lambda_J$ is killed) evaluates $-v_{\eta,\xi}$ on $\lambda_J$, giving~\eqref{eq:surface-eval}.

Now let $\Tprod$ be formed from extending cocycles on $\pi_1(X)$ with output weight $u \in \{a,b,c,d\}$, and let $\eta$ be an extending class on $X$ of reciprocal weight $u^{-1}$. Because $\partial[X, M_J] = [M_J]$, we have $\langle \eta \smile [\Tprod], [M_J] \rangle = 0$. On $M_J$, writing $[\Tprod|_{M_J}] = h \smile \xi$ in $\bigoplus_{i \in I} H^2(E_{B_{k(i)}}; F_u)$ gives $\xi_i = \kappa_i \cdot (\text{product of the three input coordinates at } i)$ by naturality of $v$.
\begin{itemize}
\item For inputs $(x, y, z) \in X_a \times X_b \times X_c$, the output weight is $abc = a$; pairing with $w \in X_d$ ($da = 1$) via~\eqref{eq:surface-eval} gives $\sum_i \varepsilon_i B_i w_i (\kappa_{abc,i} x_i y_i z_i) = 0$, which is~\eqref{eq:rel-mixed} since $\kappa_{abc,i} = \Jinv_i B'_i$.
\item For inputs $(x, x, y)$ with $x \in X_a$ and $y \in X_b$, the output weight is $a^2 b = c$; pairing with $y \in X_b$ ($bc = 1$) gives $\sum_i \varepsilon_i B'_i y_i (\kappa_{aab,i} x_i^2 y_i) = \sum_i \varepsilon_i P_{+,i} x_i^2 y_i^2 = 0$. Because $x \in X_a$ and $y \in X_b$ vary independently over the characteristic-zero field $F$, polarizing in $x$ and in $y$ yields~\eqref{eq:rel-plus}.
\item Analogously, inputs $(z, z, w)$ ($z \in X_c, w \in X_d$, output weight $c^2 d = a$) paired with $w \in X_d$ and polarized in $z$ and $w$ yield~\eqref{eq:rel-minus}. \qedhere
\end{itemize}
\end{proof}

\section{Cokernel deficit, sign imbalance, and tensor-block counting}\label{sec:sixteen-bounds}

Continue with the notation of Section~\ref{subsec:sixteen-relations}, and define the \emph{extension deficit} $\delta = n - d_+ - d_-$.

\begin{proposition}\label{prop:sixteen-defect}
For every locally flat disk $D$ for $J$ in an integral homology ball,
\begin{equation}\label{eq:deficit-coker}
  0 \ \le\ \delta \ \le\ r_+(C_D) + r_-(C_D).
\end{equation}
If $D \subset B^4$ is a smooth slice disk on whose interior $r^2$ is Morse with $\mmax$ interior local maxima, then $r_+(C_D) \le \mmax$ and $r_-(C_D) \le \mmax$.
\end{proposition}

\begin{proof}
Because $\varepsilon_i B_i \neq 0$ for all $i \in I$, the diagonal bilinear pairing~\eqref{eq:rel-bil} on $F^I \times F^I$ is nonsingular and pairs $X_d$ trivially against $X_a$, so $d_+ + d_- \le n$, i.e., $\delta \ge 0$.

Put $A = H_1(M_{J,\infty};\Q)$, $L = H_1(X_\infty;\Q)$, $D_0 = \im(A \to L)$, and $P_0 = \ker(A \to L)$, and denote $p_\pm$-primary parts over the PID $\Lambda_{\Q} = \Q[t,t^{-1}]$ by subscripts $\pm$. By Computation~\ref{comp:sixteen-data}(1) and $\gcd(\Delta_{\Ex}, p_+ p_-) = 1$, $A_\pm \cong (\Lambda_{\Q}/(p_\pm))^n$ is semisimple of $\Lambda_{\Q}$-length~$n$. As in Step~1 of Proposition~\ref{prop:nine-disk}, $L$ and the relative homology of $(X_\infty, M_{J,\infty})$ are finitely generated torsion $\Lambda_{\Q}$-modules. Topological Poincaré--Lefschetz duality and universal coefficients over $\Lambda_{\Q}$~\cite{Milnor1968},~\cite[Appendix~A]{FNOP2025} identify the boundary map $H_2(X_\infty, M_{J,\infty};\Q) \to A$ up to sign with the $t \mapsto t^{-1}$ conjugate of $\Ext^1_{\Lambda_{\Q}}(L, \Lambda_{\Q}) \to \Ext^1_{\Lambda_{\Q}}(A, \Lambda_{\Q})$. On finitely generated torsion $\Lambda_{\Q}$-modules, $\Ext^1_{\Lambda_{\Q}}(-, \Lambda_{\Q})$ is contravariantly exact and preserves primary lengths, while $t \mapsto t^{-1}$ exchanges $(p_+)$ and $(p_-)$. Consequently $\operatorname{len}(P_{0,+}) = \operatorname{len}(D_{0,-})$, and since $\operatorname{len}(P_{0,+}) + \operatorname{len}(D_{0,+}) = \operatorname{len}(A_+) = n$, the lengths $a_\pm = \operatorname{len}(D_{0,\pm})$ satisfy $a_+ + a_- = n$.

Identifying $F \cong \Lambda_{\Q}/(p_+)$ via $t \mapsto a$ and $F \cong \Lambda_{\Q}/(p_-)$ via $t \mapsto d$, universal coefficients gives $H^1(X; \Lambda_{\Q}/(p_\pm)) = \Hom_{\Lambda_{\Q}}(L, \Lambda_{\Q}/(p_\pm))$ (with no $\Ext$ term because $H_0(X_\infty;\Q) = \Lambda_{\Q}/(t-1)$ is coprime to $p_\pm$). Hence $d_\pm = \dim_F \im(D_0 \to L / p_\pm L)$. From the exact sequence $D_0 \to L \to C_D \to 0$ reduced modulo $p_\pm$, we have $\dim_F (L / p_\pm L) = d_\pm + r_\pm(C_D)$. On the other hand, $D_{0,\pm}$ is annihilated by $p_\pm$ (being a quotient of $A_\pm$), so $D_{0,\pm} \subseteq L_\pm[p_\pm]$, and the cyclic PID decomposition of $L_\pm$ gives $\dim_F L_\pm[p_\pm] = \dim_F (L_\pm / p_\pm L_\pm) = r_\pm(L)$. Thus $a_\pm \le r_\pm(L) = d_\pm + r_\pm(C_D)$; summing the two signs yields $n = a_+ + a_- \le d_+ + d_- + r_+(C_D) + r_-(C_D)$, proving~\eqref{eq:deficit-coker}.

Finally, for a smooth disk $D \subset B^4$ in Morse position with $\mmax$ interior maxima (first shifted slightly off the origin without altering its critical points), the standard handle decomposition of a surface complement~\cite[\S6.2]{GompfStipsicz1999} has one $0$-handle and one $(j+1)$-handle for each index-$j$ critical point of $r^2|_D$. Locally an index-$j$ surface core thickens by a normal meridional interval in the complement, giving index $j+1$. Turning the handles upside down gives a handle decomposition of $X$ relative to $M_J$ with no $0$-handles and $\mmax$ relative $1$-handles. Hence $C_1(X_\infty, M_{J,\infty};\Q)$ is free of rank $\mmax$ over $\Lambda_{\Q}$, and since $H_0(M_{J,\infty};\Q) \xrightarrow{\sim} H_0(X_\infty;\Q)$ is an isomorphism, $C_D \cong H_1(X_\infty, M_{J,\infty};\Q)$ is generated over $\Lambda_{\Q}$ by at most $\mmax$ elements, giving $r_\pm(C_D) \le \mmax$.
\end{proof}

\begin{lemma}\label{lem:sixteen-sign-bound}
In the setting of Proposition~\ref{prop:sixteen-relations}, $2\delta \ge |S_+| + |S_-|$.
\end{lemma}

\begin{proof}
Setting $x' = x \in X_a$ and $y = y' = \sigma(x) \in X_b = \sigma(X_a)$ in~\eqref{eq:rel-plus} gives
\[
  \sum_{i \in I} \varepsilon_i P_{+,i}\, \Nm(x_i)^2 = 0 \qquad (x \in X_a).
\]
In our real embedding $F \subset \R$, $\Nm(x_i)^2 = (x_i\,\sigma(x_i))^2 > 0$ for every $x_i \in F^\times$. Consequently, coordinate projection from $X_a$ onto $\{i \in I : \varepsilon_i P_{+,i} > 0\}$ is $F$-linear and injective (any vector in its kernel has only nonpositive terms in a zero sum, hence vanishes everywhere), and the same holds on $\{i \in I : \varepsilon_i P_{+,i} < 0\}$. Because those two index sets have cardinalities $(n + S_+)/2$ and $(n - S_+)/2$, we obtain $d_+ \le (n - |S_+|)/2$. Taking $w' = w \in X_d$ and $z = z' = \sigma(w) \in X_c$ in~\eqref{eq:rel-minus} gives $d_- \le (n - |S_-|)/2$. Adding the two bounds yields $2\delta = 2(n - d_+ - d_-) \ge |S_+| + |S_-|$.
\end{proof}

\begin{proposition}\label{prop:sixteen-count}
Equations~\eqref{eq:rel-bil}--\eqref{eq:rel-mixed} together with Computation~\ref{comp:sixteen-data} imply $N \le 4\delta$.
\end{proposition}

\begin{proof}
Set $V = X_a^*$ (dimension $d_+$) and $W = X_d^*$ (dimension $d_-$), and define the spanning vectors $v_i \in V$ and $w_i \in W$ ($i \in I$) by $v_i(x) = x_i$ and $w_i(\eta) = \varepsilon_i B_i \eta_i$, together with their product tensors $Z_i = v_i \otimes w_i \in V \otimes_F W$. Because $B'_i = -\sigma(B_i)$ (so $B_i\,\sigma(B_i) = -B_i B'_i$), $X_b = \sigma(X_a)$, and $X_c = \sigma(X_d)$, equations~\eqref{eq:rel-bil} and~\eqref{eq:rel-mixed} rewrite as
\begin{equation}\label{eq:tensor-ids}
  \sum_{i \in I} Z_i = 0, \qquad
  \sum_{i \in I} \varepsilon_i \Jinv_i\, Z_i \otimes \sigma(Z_i) = 0,
\end{equation}
where $\sigma(Z_i)$ lies in the $\sigma$-conjugate tensor space, while~\eqref{eq:rel-plus} and~\eqref{eq:rel-minus} become
\begin{equation}\label{eq:quartic-dual}
  \sum_{i \in I} E_i\, f(u_i) f'(u_i)\, \sigma\bigl(g(u_i) g'(u_i)\bigr) = 0
\end{equation}
for all linear functionals $f, f', g, g'$, respectively for $(u_i, E_i) = (v_i, C_i)$ on $V$ and $(u_i, E_i) = (w_i, D_i)$ on $W$, where
\[
  C_i = \varepsilon_i P_{+,i} \neq 0, \qquad D_i = \frac{\varepsilon_i P_{-,i}}{(B_i B'_i)^2} \neq 0, \qquad C_i D_i = \Gamma_i.
\]

\emph{Step 1: Irreducible tensor blocks.} Let $I_0 = \{i \in I : Z_i = 0\}$ and $u = |I_0|$. Partition $I \setminus I_0$ into nonempty blocks $\beta$ such that the subspaces $\spn_F\{Z_i : i \in \beta\} \subseteq V \otimes_F W$ form a direct sum, refining until no block admits a nontrivial direct-sum split. Projecting onto each block in the first copy of $V \otimes_F W$ shows that both identities in~\eqref{eq:tensor-ids} hold restricted to every block~$\beta$. In particular $|\beta| \ge 2$ since $\sum_{i \in \beta} Z_i = 0$ and $Z_i \neq 0$. Put $r_\beta = \dim \spn\{v_i : i \in \beta\}$, $s_\beta = \dim \spn\{w_i : i \in \beta\}$, and $t_\beta = \dim \spn\{Z_i : i \in \beta\}$. Because $\{f(Z_i)_{i \in \beta} : f \in (V \otimes_F W)^*\}$ has dimension $t_\beta$ and is totally isotropic under the nondegenerate $\sigma$-Hermitian diagonal form $\sum_{i \in \beta} \varepsilon_i \Jinv_i a_i \sigma(b_i)$ ($\varepsilon_i \Jinv_i \in \Q^\times$), we have $t_\beta \le \lfloor |\beta|/2 \rfloor$. By the two-factor tensor-splitting theorem of Lovitz and Petrov~\cite[Theorems~4 and~6]{LovitzPetrov2023}, non-splittability of $\{Z_i : i \in \beta\}$ implies $t_\beta \ge r_\beta + s_\beta - 1$, whence
\begin{equation}\label{eq:block-rank}
  r_\beta + s_\beta \ \le\ t_\beta + 1 \ \le\ \lfloor |\beta|/2 \rfloor + 1 \ \le\ \tfrac{3}{4}|\beta| \qquad (|\beta| \ge 3).
\end{equation}

\emph{Step 2: Blocks of size two.} On a two-element block $\beta = \{1,2\}$, $Z_2 = -Z_1 \neq 0$ forces $v_2 = \lambda v_1$ and $w_2 = -\lambda^{-1} w_1$ for some $\lambda \in F^\times$, and the second identity in~\eqref{eq:tensor-ids} gives $\varepsilon_1 \Jinv_1 + \varepsilon_2 \Jinv_2 = 0$. In~\eqref{eq:quartic-dual}, the pair $\{1,2\}$ cancels identically on $V$ if and only if $C_1 + C_2 \Nm(\lambda)^2 = 0$, and cancels identically on $W$ if and only if $D_1 + D_2 \Nm(\lambda)^{-2} = 0$. If both cancellations hold, multiplying gives $\Gamma_1 = C_1 D_1 = C_2 D_2 = \Gamma_2$; since $|\Jinv_1| = |\Jinv_2|$, distinctness of the sixteen pairs $(|\Jinv|, \Gamma)$ in Computation~\ref{comp:sixteen-data}(3) forces $k(1) = k(2)$, and then $\varepsilon_1 \Jinv_1 + \varepsilon_2 \Jinv_2 = 0$ with $\Jinv_1 \neq 0$ forces $\varepsilon_1 = -\varepsilon_2$. Thus every doubly cancelling pair cancels in $m_{k(1)}$ and contributes~$0$ to $N$.

\emph{Step 3: Quotient dimension estimate.} Let $q = \sum_{|\beta| \ge 3} |\beta|$, let $p$ be the number of size-two blocks, and let $b_V, b_W$ count the size-two blocks failing cancellation on $V$ and on $W$, respectively. Among $i \in I_0$, let $u_V = \#\{i \in I_0 : v_i \neq 0\}$ and $u_W = \#\{i \in I_0 : w_i \neq 0\}$; since $Z_i = 0$ on $I_0$, $u_V + u_W \le u$, and $n = q + 2p + u$.

Because $F$ is infinite, we may fix $g \in V^*$ with $g(v_i) \neq 0$ for every nonzero $v_i$. Setting $g' = g$ in~\eqref{eq:quartic-dual} yields $\sum_{i \in I} C_i\,\sigma(g(v_i))^2\, v_i \otimes v_i = 0$ in $V \otimes_F V$, where each size-two block combines to $\sigma(g(v_1))^2 (C_1 + C_2 \Nm(\lambda)^2)\, v_1 \otimes v_1$. Quotient $V$ by $\sum_{|\beta| \ge 3} \spn\{v_i : i \in \beta\}$ together with $\spn\{v_1\}$ for each of the $p - b_V$ pairs cancelling on $V$. The quotient $\bar{V}$ has dimension at least $d_+ - \sum_{|\beta| \ge 3} r_\beta - (p - b_V)$ and is spanned by the images $\bar{u}_1,\dots,\bar{u}_{b_V + u_V}$ of one vector from each $V$-uncancelled pair and the $u_V$ nonzero vectors in $I_0$, satisfying $\sum_{r=1}^{b_V + u_V} e_r\, \bar{u}_r \otimes \bar{u}_r = 0$ with all $e_r \in F^\times$. Evaluation therefore embeds $\bar{V}^*$ as an isotropic subspace of $F^{b_V + u_V}$ for the nondegenerate symmetric bilinear form $\operatorname{diag}(e_1,\dots,e_{b_V+u_V})$, forcing $\dim_F \bar{V} \le \frac{1}{2}(b_V + u_V)$ and hence
\[
  d_+ \ \le\ \sum_{|\beta| \ge 3} r_\beta + p - \tfrac{1}{2} b_V + \tfrac{1}{2} u_V.
\]
Adding the symmetric estimate $d_- \le \sum_{|\beta| \ge 3} s_\beta + p - \frac{1}{2} b_W + \frac{1}{2} u_W$ on $W$ and applying~\eqref{eq:block-rank} and $u_V + u_W \le u$ gives
\[
  d_+ + d_- \ \le\ \tfrac{3}{4} q + 2p - \tfrac{1}{2}(b_V + b_W) + \tfrac{1}{2} u, \qquad
  \delta = n - d_+ - d_- \ \ge\ \tfrac{1}{4} q + \tfrac{1}{2}(b_V + b_W) + \tfrac{1}{2} u.
\]
Since doubly cancelling pairs contribute~$0$ to $N$ by Step~2, at most the $q + u$ indices outside pairs and at most $b_V + b_W$ uncancelled pairs (two indices each) can contribute to $N$, so $N \le q + u + 2(b_V + b_W) \le 4\delta$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:sixteen-disk} and~\ref{thm:sixteen-maxima} and Corollary~\ref{cor:sixteen-ribbon}]
Combining Proposition~\ref{prop:sixteen-count} ($N/4 \le \delta$) and Lemma~\ref{lem:sixteen-sign-bound} (($|S_+|+|S_-|)/2 \le \delta$) with Proposition~\ref{prop:sixteen-defect} ($\delta \le r_+(C_D) + r_-(C_D)$) yields~\eqref{eq:coker-bound} and hence Theorem~\ref{thm:sixteen-disk}.

For Corollary~\ref{cor:sixteen-ribbon} ($\Ex$ trivial), $(1) \Rightarrow (2)$ holds because a ribbon disk exterior has no relative $0$- or $1$-handles over its boundary, so $\pi_1(E_J) \twoheadrightarrow \pi_1(X)$; $(2) \Rightarrow (3)$ holds because a meridian-preserving surjection $\pi_1(E_J) \twoheadrightarrow \pi_1(M_J) \twoheadrightarrow \pi_1(X)$ restricts to a surjection on $\ker(h)$, hence on $H_1(-;\Q)$ of the infinite cyclic covers ($C_D = 0$); $(3) \Rightarrow (4)$ is Theorem~\ref{thm:sixteen-disk}; and $(4) \Rightarrow (1)$ holds because $m_k = 0$ pairs all summands into ribbon knots $B_k \cs (-B_k)$.

For Theorem~\ref{thm:sixteen-maxima}, shift a smooth slice disk $D \subset B^4$ off the origin by a small ambient isotopy fixed near $\partial B^4$ and retain a collar free of critical points, which exists by transversality; away from $0$, $r^2$ is a smooth submersion, so a $C^\infty$-small Morse perturbation of $r^2|_D$ supported outside the collar is realized by a radial ambient isotopy of $D$. Proposition~\ref{prop:sixteen-defect} then gives $r_+(C_D) + r_-(C_D) \le 2\mmax$, and~\eqref{eq:coker-bound} yields $N \le 8\mmax$ and $|S_+| + |S_-| \le 4\mmax$. For copies of a single knot $B_k$, $|S_+| = |S_-| = |m_k| = N$, giving $N \le 2\mmax$.
\end{proof}

\begin{remark}\label{rem:sixteen-controls}
Nonvanishing of $P_+ P_-$ in Computation~\ref{comp:sixteen-data}(2) is essential: the ribbon knots $\texttt{K11n49}$, $\texttt{K11n116}$, and $\texttt{K13n469}$ also have simple factors $p_+$ and $p_-$ in $\Delta(t)$, and exact evaluation in the SnapPy~\cite{SnapPy} orientations gives $(P_+, P_-) = (0,0)$, $(0, \text{positive})$, and $(0,0)$, respectively, so $\Gamma = 0$ in all three ribbon controls.
\end{remark}

\section{Binary tetrahedral representations and forced phase-translate sums}\label{sec:q8-obstruction}

To obstruct slice disks with $C_D \neq 0$ (and in mod-two homology balls), let $K \subset S^3$ be an oriented knot, $M_K = S^3_0(K)$ its zero surgery, $\mu = \mu_K$ a positive meridian of height $h(\mu) = 1$, and $N = \ker(\pi_1(M_K) \to \Z)$. Set $q(t) = t^2 + t + 1 \in \F_2[t^{\pm 1}]$, and consider the hypothesis
\begin{equation}\label{eq:mod2-q2}
  H_1(N; \F_2) \cong \F_2[t^{\pm 1}] / (q(t)^2),
\end{equation}
where $t$ acts by conjugation by $\mu$ (filling along $\lambda_K$ preserves $H_1(-;\F_2)$ of the infinite cyclic cover).

Inside $\SU(2)$, write $Q_8 = \{\pm I_2, \pm \mathbf{i}, \pm \mathbf{j}, \pm \mathbf{k}\}$ with $\mathbf{i} = \operatorname{diag}(i,-i)$ and $\mathbf{j} = \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$, and consider the binary tetrahedral subgroup $2T = Q_8 \rtimes C_3 \cong \SL(2,3) \subset \SU(2)$ of order~$24$. Let $\alpha \colon \pi_1(M_K) \to 2T \subset \SU(2)$ be a homomorphism such that $\alpha(N) = Q_8$ and $\alpha(\mu)$ has order~$3$ and acts nontrivially by conjugation on $Q_8 / \{\pm I_2\}$. For each $z \in S^1 \subset \C^\times$, define the unitary representation $\alpha_z \colon \pi_1(M_K) \to \U(2)$ by $\alpha_z(g) = z^{h(g)} \alpha(g)$. Whenever $\alpha_z$ extends over a compact oriented topological four-manifold $X$ with $\partial X = M_K$, define the twisted signature defect
\begin{equation}\label{eq:defect-dK}
  d_K(z) = \sig(X; \alpha_z) - 2\sig(X) \in \Z,
\end{equation}
where signatures are taken on the nondegenerate intersection form on $H_2$ modulo its radical. Gluing along $M_K$, Novikov additivity, and the closed topological unitary signature theorem~\cite[Theorem~8.6(2)]{FNOP2025} make $d_K(z)$ independent of the choice of bounding manifold $(X, \alpha_z)$ and additive under direct sums of extending representations.

\begin{lemma}\label{lem:q8-unique}
Assume~\eqref{eq:mod2-q2}. When such a homomorphism $\alpha \colon \pi_1(M_K) \to \SU(2)$ exists, it is unique up to conjugation in $\SU(2)$ (and the same uniqueness holds on $\pi_1(E_K)$). Moreover, if $K$ is ribbon, then such an $\alpha$ exists on $\pi_1(M_K)$ and $d_K(z) = 0$ for every transcendental $z \in S^1$.
\end{lemma}

\begin{proof}
Because $Q_8 / \{\pm I_2\} \cong \F_2^2$ is abelian of order~$4$ with nontrivial order-$3$ action of $\mu$, any $\mu$-equivariant quotient map $N \twoheadrightarrow Q_8 / \{\pm I_2\}$ factors through the unique simple quotient $\F_2[t^{\pm 1}]/(q) \cong \F_4$ of~\eqref{eq:mod2-q2}. Every $\F_2$-linear automorphism of $Q_8 / \{\pm I_2\}$ permutes the three quaternion axes and lifts to conjugation by an element of the binary octahedral group $2O = N_{\SU(2)}(Q_8) \subset \SU(2)$ (rotations by $2\pi/3$ lift to $2T$, and transpositions such as $\mathbf{j} \leftrightarrow \mathbf{k}$, $\mathbf{i} \mapsto -\mathbf{i}$ lift to $(\mathbf{j}+\mathbf{k})/\sqrt{2} \in 2O$). Conjugating a second homomorphism $\alpha'$ in $2O$ aligns the quotient maps $N \twoheadrightarrow Q_8 / \{\pm I_2\}$. Surjectivity onto $Q_8 / \{\pm I_2\}$ then forces $\alpha(\mu)$ and $\alpha'(\mu)$ to induce the exact same $3$-cycle on $Q_8 / \{\pm I_2\}$. In $\Aut(Q_8) \cong S_4$, the four lifts of a given $3$-cycle in $\Aut(Q_8)/\Inn(Q_8)\cong S_3$ lie in a single coset of $\Inn(Q_8)$; conjugating $\alpha'$ by an element of $Q_8 \subset \SU(2)$ preserves $N \twoheadrightarrow Q_8 / \{\pm I_2\}$ and makes $\alpha'(\mu)$ and $\alpha(\mu)$ induce the same automorphism of $Q_8$. Then $\alpha'(\mu)^{-1}\alpha(\mu) \in C_{\SU(2)}(Q_8) = \{\pm I_2\}$, and since both have order~$3$ while $(-A)^3 = -I_2$ when $A^3 = I_2$, we obtain $\alpha'(\mu) = \alpha(\mu)$. On $N$, $\alpha'(g) = \chi(g)\alpha(g)$ defines a $\mu$-invariant character $\chi \colon H_1(N;\F_2) \to \{\pm 1\} \cong \F_2$; since $t - 1$ is invertible on $\F_2[t^{\pm 1}]/(q^2)$, $\chi$ is trivial and $\alpha' = \alpha$. The identical argument applies on $\pi_1(E_K)$ because $H_1(\ker(\pi_1(E_K) \to \Z);\F_2)$ is the same module~\eqref{eq:mod2-q2}.

If $K$ bounds a ribbon disk $D \subset B^4$, turning the handle decomposition of $W = B^4 \setminus \operatorname{int}(\nu(D))$ upside down yields no relative $0$- or $1$-handles over $\partial W = M_K$, so $\pi_1(M_K) \twoheadrightarrow \pi_1(W)$ and $N \twoheadrightarrow N_W = \ker(\pi_1(W) \to \Z)$ are surjective, while from the bottom up $W$ has only $0$-, $1$-, and $2$-handles with $H_2(W;\Z) = 0$ and $H_1(W;\Z) \cong \Z$. By the duality exact sequence~\eqref{eq:five-term-f} below with $c = 1$ and surjectivity of $\F_2[t^{\pm 1}]/(q^2) \twoheadrightarrow H_1(N_W;\F_2)$, we have $H_1(N_W;\F_2) \cong \F_2[t^{\pm 1}]/(q) \cong \F_4$. In the central extension $1 \to \F_2 \to Q_8 \rtimes_\tau \Z \to \F_4 \rtimes_{\bar{\tau}} \Z \to 1$ (where $1 \in \Z$ acts by an order-$3$ automorphism $\tau$ of $Q_8$, fixing the center $\F_2 = \{\pm I_2\}$), the projection $\pi_1(W) \to \F_4 \rtimes_{\bar{\tau}} \Z$ lifts to $\pi_1(W) \to Q_8 \rtimes_\tau \Z$ because $H^2(\pi_1(W);\F_2) \hookrightarrow H^2(W;\F_2) = 0$. Reducing $\Z \to C_3$ and multiplying by the central sign $(-1)^{h(\cdot)}$ if the meridian has order~$6$ produces $\widetilde{\alpha} \colon \pi_1(W) \to 2T$ with $\widetilde{\alpha}(\mu)$ of order~$3$; since $\widetilde{\alpha}(N)$ projects onto $Q_8 / \{\pm I_2\} = Q_8 / \Phi(Q_8)$, $\widetilde{\alpha}(N) = Q_8$. For transcendental $z \in S^1$, Friedl--Powell~\cite[Proposition~4.1]{FriedlPowell2012} gives $H_*(W; \C^2_{\widetilde{\alpha}_z}) = 0$, and $H_2(W;\Q) = 0$, so $d_K(z) = \sig(W; \widetilde{\alpha}_z) - 2\sig(W) = 0$.
\end{proof}

\begin{proposition}\label{prop:phase-sum}
Assume~\eqref{eq:mod2-q2}, and suppose that for some compact oriented four-manifold $X$ with $\partial X = M_K$, all systems $\alpha_z$ at transcendental $z \in S^1$ extend simultaneously over $X$. If $K$ bounds a locally flat disk in a mod-two homology ball, then there exist roots of unity $\zeta_1,\dots,\zeta_m \in S^1$ ($m \ge 1$) such that
\begin{equation}\label{eq:forced-sum}
  \sum_{\nu=1}^m d_K(\zeta_\nu z) = 0 \qquad \text{for every transcendental } z \in S^1.
\end{equation}
In particular, if $d_K(z)$ has one weak sign on all transcendental $z \in S^1$ and is strictly nonzero on the transcendental points of a nonempty open arc of $S^1$, then $K$ bounds no locally flat disk in any mod-two homology ball.
\end{proposition}

\begin{proof}
Let $D \subset B$ be a locally flat disk for $K$ in a mod-two homology ball $B$, and let $W = B \setminus \operatorname{int}(\nu(D))$. By~\cite[Theorems~3.16 and~5.16]{FNOP2025}, $W$ has finite CW homotopy type, and $H_*(B;\F_2) \cong H_*(\mathrm{pt};\F_2)$ implies $H_*(B;\Q) \cong H_*(\mathrm{pt};\Q)$, so a parallel normal push-off of $D$ has rational intersection (hence linking) number~$0$ with $K$, giving $\partial W = M_K$. Excision on $(B, W)$ shows that the meridian inclusion $S^1_\mu \to W$ is an $\F_2$-homology equivalence ($H_1(W;\F_2) \cong \F_2$ generated by $[\mu]$, $H_2(W;\F_2) = H_3(W;\F_2) = 0$, and hence $H_2(W;\Q) = 0$ and $\sig(W) = 0$). Let $H \colon \pi_1(W) \twoheadrightarrow \Z$ be the surjective primitive height normalized by $c = H(\mu) > 0$; because $H_1(W;\Z)$ has rank one with only odd torsion by universal coefficients and $[\mu]\ne0$ in $H_1(W;\F_2)$, \emph{$c$ is odd}.

\emph{Step 1: Localization at odd index.} Write $\Lambda_2 = \F_2[T^{\pm 1}]$ with $T$ corresponding to $H = 1$, so the boundary meridian acts by $t = T^c$. As in Step~1 of Proposition~\ref{prop:nine-disk}, the $\F_2$-homology-circle condition makes $T - 1$ surjective on $H_j(W;\Lambda_2)$ for $j \ge 1$, so $H_1(W;\Lambda_2)$ and $H_2(W;\Lambda_2)$ are finitely generated torsion $\Lambda_2$-modules (finite dimensional over $\F_2$). Put $r = 3^{v_3(c)}$ and
\[
  f(T) = T^{2r} + T^r + 1 \in \F_2[T].
\]
Because $v_3(4^j - 1) = 1 + v_3(j)$ for $j \ge 1$, the multiplicative order of~$2$ modulo~$3r$ is $2r = \deg f$. Thus $2^r$ is the unique involution $-1$ modulo this odd prime power, so $f$ is self-reciprocal and irreducible over $\F_2$ with roots of order~$3r$. Raising any root of $f$ to the power $c$ ($v_3(c) = v_3(r)$) produces an element of exact order~$3$, and $\frac{d}{dT}(q(T^c)) = c T^{c-1} = T^{c-1}$ is a Laurent unit in characteristic~$2$ since $c$ is odd; thus $f(T)$ divides $q(T^c)$ with multiplicity~$1$ and is coprime to $T^c - 1$.

Because $\Lambda_2$ is free of rank~$c$ (hence flat) over $\F_2[t^{\pm 1}]$ via $t \mapsto T^c$, the cellular boundary complex with height $H|_{\pi_1M_K}=ch$ is computed by this base change even when the restricted cover is disconnected. Localizing at $(f)$ kills $H_0(M_K;\Lambda_2)_{(f)}$, $H_2(M_K;\Lambda_2)_{(f)}$, and $H_0(W;\Lambda_2)_{(f)}$, while $H_1(M_K;\Lambda_2)_{(f)} \cong (\Lambda_2 / (q(T^c)^2))_{(f)} = \Lambda_{2,(f)} / (f^2)$. Topological Poincaré--Lefschetz duality over the PID $\Lambda_{2,(f)}$~\cite[Appendix~A]{FNOP2025} yields the exact sequence
\begin{equation}\label{eq:five-term-f}
  0 \longrightarrow J_2 \longrightarrow V^\vee \longrightarrow \Lambda_{2,(f)} / (f^2) \longrightarrow V \longrightarrow J_2^\vee \longrightarrow 0,
\end{equation}
where $V = H_1(W;\Lambda_2)_{(f)}$, $J_2 = H_2(W;\Lambda_2)_{(f)}$, and $M^\vee = \overline{\Ext^1_{\Lambda_{2,(f)}}(M, \Lambda_{2,(f)})}$ preserves composition length. Counting lengths in~\eqref{eq:five-term-f} shows that $L = \im(\Lambda_{2,(f)}/(f^2) \to V)$ has length~$1$, so $L \cong \Lambda_2/(f) \cong \F_{2^{2r}}$ with $T$ acting by a primitive $3r$-th root $\zeta$. Because a cyclic generator $e_0$ of $H_1(N;\F_2)$ generates $\Lambda_{2,(f)}/(f^2)$ over $\Lambda_{2,(f)}$, its image $u \in L$ is nonzero, and the image of $H_1(N;\F_2) = \F_2[t^{\pm 1}] e_0$ in $V$ is the $2$-dimensional $\F_2$-subspace $I = \F_2[\zeta^c] u = u \F_4 \subseteq L$.

\emph{Step 2: Tensor-square central extension.} Because $I \subseteq L$ may lie inside $fV$ when $V$ is nonsplit, we avoid quotienting $V$. Identifying $V$ with the finite $f$-primary summand $H_1(W;\Lambda_2)[f^\infty]$, let $C \subseteq V \otimes_{\F_2} V$ be the generalized $1$-eigenspace of $T \otimes T$, with $(T \otimes T)$-equivariant primary projection $\pi \colon V \otimes_{\F_2} V \twoheadrightarrow C$. Define a finite $2$-group $E = V \times C$ by
\begin{equation}\label{eq:E-group-law}
  (v_1, a_1)(v_2, a_2) = \bigl(v_1 + v_2,\, a_1 + a_2 + \pi(v_1 \otimes v_2)\bigr),
\end{equation}
on which $T$ acts as an automorphism via $T(v,a) = (Tv, (T \otimes T)a)$. Splitting $\pi_1(W) = (\ker H) \rtimes \Z$ by any lift of $1 \in \Z$ and projecting $(\ker H)^{\mathrm{ab}} \otimes \F_2 \twoheadrightarrow V$ defines $\bar{\psi} \colon \pi_1(W) \to V \rtimes_T \Z$. Because $(T \otimes T) - \mathrm{id}_C$ is nilpotent on the finite $2$-elementary group $C$, $C$ admits a finite filtration by $T$-invariant subgroups whose successive quotients are $\F_2$ with \emph{trivial} action of $V \rtimes_T \Z$. Since $H^2(\pi_1(W);\F_2) \hookrightarrow H^2(W;\F_2) = 0$, $\bar{\psi}$ lifts step by step across this central filtration to a homomorphism $\psi \colon \pi_1(W) \to E \rtimes_T \Z$.

Let $B_0 = \psi(N) \le E$. Its commutator subgroup $[B_0, B_0]$ is generated by
\[
  b = \pi(u \otimes v + v \otimes u) \in C, \qquad v = T^c u = \zeta^c u.
\]
To see $b \neq 0$, observe that $L \otimes_{\F_2} L$ is $(T \otimes T)$-invariant, so $\pi|_{L \otimes L}$ is its own generalized-$1$ primary projector. On $L \otimes_{\F_2} L = \F_{2^{2r}} \otimes_{\F_2} \F_{2^{2r}}$, the $\F_2$-linear map $\Phi(y \otimes y') = y (y')^{2^r}$ satisfies $\Phi(Ty \otimes Ty') = \zeta^{1+2^r} y(y')^{2^r} = \Phi(y \otimes y')$ because $2^r \equiv (-1)^r = -1 \pmod{3r}$ for $r = 3^{v_3(c)}$. Hence $\Phi$ vanishes on $\ker \pi|_{L \otimes L}$ and $\Phi(b) = u(\zeta^c u)^{2^r} + (\zeta^c u)u^{2^r} = (\zeta^{-c} + \zeta^c) u^{1+2^r} = u^{1+2^r} \neq 0$ (as $\zeta^c + \zeta^{-c} = 1$ in $\F_4$). Moreover, $(T \otimes T)^c(u \otimes v + v \otimes u) = v \otimes (u+v) + (u+v) \otimes v = u \otimes v + v \otimes u$, so $T^c(b) = b$; since $\ord(T|_C)$ is a power of~$2$ while $c$ is odd, $T(b) = b$.

Next, $B_0 / \langle b \rangle$ is a finite abelian quotient of $H_1(N;\Z)$, on which $t - 1$ is surjective and hence an automorphism. Because $C$ is central in $E$, conjugation by $\psi(\mu) = (e_\mu, c) \in E \rtimes_T \Z$ acts on $B_0 \cap C$ purely by $T^c$, so $t - 1 = T^c - 1$ is simultaneously injective and nilpotent on $(B_0 \cap C)/\langle b \rangle$, forcing $B_0 \cap C = \langle b \rangle \cong C_2$ and $|B_0| = |I| \cdot 2 = 8$. Since $[B_0, B_0] = \langle b \rangle \neq 1$ and $\psi(\mu)$ induces a $3$-cycle on $B_0/\langle b \rangle = I$ (whereas $|\Aut(D_8)| = 8$ is prime to~$3$), we have $B_0 \cong Q_8$.

\emph{Step 3: Unitary decomposition and Friedl--Powell acyclicity.} Let $M_T = \ord(T|_E) < \infty$ and pass to the finite quotient group $G_F = E \rtimes_T (\Z / M_T \Z)$ via $\psi_F \colon \pi_1(W) \to G_F$. Because $T(b) = b$ and $b \in Z(E)$, $b$ is a central involution in $G_F$. Choose an irreducible unitary representation $\beta_0 \colon G_F \to \U(2m)$ ($m \ge 1$, realizable over a number field $K_0 \subset \C$) with $\beta_0(b) = -I_{2m}$. Indeed, take a constituent of the negative eigenspace of $b$ in the regular representation. The restriction below forces even dimension. On $B_0 \cong Q_8$, $\beta_0$ decomposes as $\rho_{Q_8} \otimes I_m$, where $\rho_{Q_8} \colon Q_8 \hookrightarrow \SU(2)$ is the unique irreducible representation nontrivial on $b$. Conjugation by $\psi_F(\mu)$ on $B_0$ is a lift in $\Aut(Q_8) \cong S_4$ of a $3$-cycle in $S_3$, hence has order~$3$ and is implemented on $\C^2$ by a unique order-$3$ matrix $A \in 2T \subset \SU(2)$. By Schur's lemma, $\beta_0(\psi_F(\mu)) = A \otimes U$ with $U \in \U(m)$ of finite order; diagonalizing $U = \operatorname{diag}(\zeta_1,\dots,\zeta_m)$ and applying Lemma~\ref{lem:q8-unique} on $\pi_1(M_K)$ decomposes $(\beta_0 \circ \psi_F) \cdot w^H|_{M_K}$ as $\bigoplus_{\nu=1}^m \alpha_{\zeta_\nu w^c}$ up to unitary equivalence.

Given any transcendental $z \in S^1$, pick $w \in S^1$ with $w^c = z$ (also transcendental over $K_0$). Because $(\beta_0 \circ \psi_F)(\ker H) \le \beta_0(E)$ is a finite $2$-group and $S^1_\mu \to W$ is an $\F_2$-homology equivalence, Friedl--Powell~\cite[Proposition~4.1]{FriedlPowell2012} (with $p = 2$ and trivial finite abelian cover) gives a twisted homology isomorphism. The meridian circle is acyclic since $\det(T^c\beta_0(\psi_F(\mu))-I)\ne0$. This gives acyclicity of $W$ over $K_0(T)^{2m}$, and flat field embedding $T \mapsto w$ yields $H_*(W; \C^{2m}_{(\beta_0 \circ \psi_F) w^H}) = 0$. Hence $\sig(W; (\beta_0 \circ \psi_F) w^H) = 0 = \sig(W)$. Glue $W$ along $M_K$ to one copy of $-X$ carrying the direct sum of the $m$ extensions. The closed rank-$2m$ signature formula and additivity establish~\eqref{eq:forced-sum}.
\end{proof}

\section{Genus-one surfaces, handle forms, and the ordered DT twist family}\label{sec:diagrams-and-dt}

\subsection{Explicit smooth genus-one surfaces and ribbon bands}\label{subsec:upper-surfaces}

In a planar diagram array (Appendix~\ref{app:diagrams}), crossing indices start at~$0$ in the printed row order, and each row $(a,b,c,d)$ lists the four incident edge labels counterclockwise starting from the incoming under-edge $a$ (so $c = a+1$ cyclically is the outgoing under-edge). Table~\ref{tab:four-ops} records two independent diagram operations on $B_1, B_2, B_8, B_{10}$: a pair of oriented crossing smoothings yielding $g_4^{\mathrm{sm}} \le 1$, and a sequence of crossing flips yielding a ribbon endpoint used to compute $d_{B_k}(z)$.

\begin{table}[htbp]
\caption{Diagram operations on $B_1, B_2, B_8, B_{10}$ ($0$-based crossing indices in Appendix~\ref{app:diagrams}). The last column gives Spherogram band codes on the normalized flipped diagrams; explicit planar-face fission bands and monotonic Reidemeister sequences are verified in Proposition~\ref{prop:upper-genera} and Appendix~\ref{app:diagrams}.}\label{tab:four-ops}
\centering
\begin{tabular}{@{}rllll@{}}
\toprule
Census knot & V1 diagram & Genus-one smoothings & Flips to ribbon knot & Endpoint band \\
\midrule
$B_1$    & \texttt{17nh\_0000497}   & $1, 15$ & $6$        & \texttt{0d07\_0\_0} \\
$B_2$    & \texttt{18nh\_00000957}  & $0, 16$ & $7$        & \texttt{390a\_0\_1} \\
$B_8$    & \texttt{19nh\_000006042} & $0, 17$ & $6, 7$     & \texttt{3207\_0\_-1} \\
$B_{10}$ & \texttt{19nh\_000084344} & $0, 14$ & $3, 7, 12$ & \texttt{1a14\_0\_0} \\
\bottomrule
\end{tabular}
\end{table}

For the ordered two-component link $R \cup c$ of~\eqref{eq:dt-code}, decoding the Dowker--Thistlethwaite string in the SnapPy convention (naming each crossing $1,\dots,19$ by its odd visit index $2i-1$, with $+i$ for an overpass and $-i$ for an underpass) produces the cyclic signed Gauss words
\begin{equation}\label{eq:dt-gauss}
  {\setlength{\arraycolsep}{3.5pt}
  \begin{array}{r|rrrrrrrrrrrr}
    R &   1 & -16 &  -2 &  18 &  -3 & -14 &   4 &   7 &  -5 & -10 &   6 &  15 \\
      &  -7 &  -1 &   8 &   3 &  -9 &  -6 &  10 &  19 & -11 &   9 &  12 &     \\
      &  -4 & -13 &  17 &  14 & -12 & -15 &   5 &  16 &  -8 & -17 &  13 &     \\[2pt]
    c & -18 &  11 & -19 &   2 &     &     &     &     &     &     &     &
  \end{array}}
\end{equation}
with positive crossings $2$, $5$, $6$, $9$, $10$, $12$, $15$, $16$, $18$ and negative crossings $1$, $3$, $4$, $7$, $8$, $11$, $13$, $14$, $17$, $19$. Thus $c$ has no self-crossings, and its four mixed crossings $2$, $11$, $18$, $19$ have signs $(+1, -1, +1, -1)$, giving $\lk(R, c) = 0$.

\begin{proposition}\label{prop:upper-genera}
The base knot $R_0 = R$ is ribbon; every surgery knot $R_n$ ($n \in \Z$) satisfies $g_4^{\mathrm{sm}}(R_n) \le 1$; and each of $B_1, B_2, B_8, B_{10}$ satisfies $g_4^{\mathrm{sm}}(B_k) \le 1$. Moreover, flipping the crossings listed in the fourth column of Table~\ref{tab:four-ops} turns each of $B_1, B_2, B_8, B_{10}$ into a ribbon knot.
\end{proposition}

\begin{proof}
\emph{The DT family.} Deleting $c$ and removing visits $\{\pm 2, \pm 11, \pm 18, \pm 19\}$ from~\eqref{eq:dt-gauss} leaves a $15$-crossing planar diagram for $R_0$ containing the triangular face with edges written in knot direction $(-16,-3)$, $(8,3)$, and $(16,-8)$. The latter two edges traverse the face boundary in the same cyclic sense, so attaching an untwisted coherently oriented planar fission band across that face reconnects visit~$8$ to~$-8$ and visit~$16$ to~$3$. Performing the $18$ planar Reidemeister face moves
\[
  \begin{array}{llllll}
    (3,16), & (8), & (1,13,17), & (1), & (6,9,10), & (9), \\
    (4,7,17), & (10,12,15), & (10,17), & (4,7,13), & (4,7,14), & (7), \\
    (12,13,15), & (6,13), & (12,14,15), & (5,14), & (4,15), & (12)
  \end{array}
\]
(where a tuple of length $r \in \{1,2,3\}$ identifies a Reidemeister move of type~$r$ on the face with those crossing vertices; see Appendix~\ref{app:diagrams}) reduces the resulting two-component link to two empty words, the two-component unlink (and independently Spherogram band \texttt{0905\_0\_0} splits $R_0$ into the unlink). Capping the unlink with two disjoint disks yields a ribbon disk for $R_0$.

The two short legs on $R$ in~\eqref{eq:dt-gauss} are $(-2,18)$ and $(19,-11)$. On the second leg insert a positive curl with visits $(30,-30)$ in that order. The three edges $(19,30),(-30,-11),(11,-19)$ now bound a triangular face by the port rotation in Appendix~\ref{subsec:app-reidemeister}. The first edge goes over both others. A type-III move changes the local word on $R$ to $(30,19,-11,-30)$ and that on $c$ to $(-18,-19,11,2)$. The other leg is unchanged.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[thick,>=stealth,scale=.93]
\draw[rounded corners=7pt] (0,0)--(2.6,0)--(2.6,1.55)--(1.05,1.55);
\draw[rounded corners=7pt] (-1.05,1.55)--(-2.6,1.55)--(-2.6,0)--(0,0);
\draw (.75,1.55)--(-.75,1.55);
\draw[->] (-.35,0)--(.35,0);
\draw[->] (.35,1.55)--(-.35,1.55);
\draw (-.9,2.18)--(-.9,.14) (-.9,-.14)--(-.9,-.63);
\draw (.9,-.63)--(.9,-.14) (.9,.14)--(.9,2.18);
\draw[->] (-.9,1.26)--(-.9,.55);
\draw[->] (.9,.4)--(.9,1.11);
\node at (-1.43,1.85) {$-19$};
\node at (1.43,1.85) {$-18$};
\node at (-1.32,-.31) {$11$};
\node at (1.27,-.31) {$2$};
\node at (-1.31,.82) {$R$};
\node at (1.29,.82) {$R$};
\node at (2.95,.8) {$c$};
\end{tikzpicture}
\caption{The crossing disk after the curl and triangle move. Labels give the visits on $c$. The new curl crossing lies outside this view.}\label{fig:disk}
\end{figure}

Indeed, orient the overpassing side of $c$ to the right. The signs at $11,2$ direct the two legs down and up, respectively. Their next intersections across the disk have the opposite height and occur in reverse order along $c$. These are consecutive visits on each leg, and the rest of $R$ is connected to the exterior through those four crossings. Thus the bounded side contains exactly these two arcs. Take $c$ in the plane and choose the height along each arc strictly increasing from the underpass to the overpass, forgetting the traversal direction. The planar disk then meets $R$ transversely twice with opposite signs, as in Figure~\ref{fig:disk}. With slope $\mu_c+n\lambda_c$, undoing the surgery by a disk twist inserts $-n$ full twists in the braid convention with both strands upward. Indeed the inverse twist subtracts $n$ longitudes from the filled meridian. With the actual antiparallel orientations, the new crossings have sign $\sgn n$ for $n\ne0$. Attaching one oriented saddle across the two antiparallel strands just outside the twist box creates a turn that pulls through all $n$ twists and unwinds by Reidemeister~I moves to the $n = 0$ diagram; attaching a second oriented saddle undoes the first at $n = 0$, leaving $R_0$, which caps off by its ribbon disk. The two saddles plus the ribbon cap form a smooth connected oriented surface of genus~$1$ in $B^4$ bounded by $R_n$.

\emph{The four census diagrams.} Smoothing the two crossings in column~3 of Table~\ref{tab:four-ops} compatibly with orientation attaches two saddles (a smooth genus-one cobordism) and leaves a single-component planar knot diagram of $15, 16, 17, 17$ crossings, respectively. For $B_1, B_2, B_8$, monotonic sequences of $18, 19, 20$ planar Reidemeister~I/II/III face moves reduce the smoothed diagram directly to the empty unknot diagram; for $B_{10}$, attaching one untwisted coherently oriented planar-face fission band (\texttt{1918\_0\_0}) and applying $22$ monotonic planar Reidemeister moves reduces the smoothed knot to the two-component unlink, which caps with two disks (contributing one saddle + one cancelling disk pair = zero additional genus). Similarly, on the four terminal diagrams obtained after the crossing flips in column~4 of Table~\ref{tab:four-ops}, each listed band is a coherently oriented planar-face fission band (untwisted for $B_1$ and $B_{10}$, and with $+1$ and $-1$ half-twist inside the face for $B_2$ and $B_8$ where the two face edges run parallel) followed by $19, 20, 20, 19$ monotonic planar Reidemeister face moves to the two-component unlink. All sequences are listed in Appendix~\ref{app:diagrams}.
\end{proof}

\subsection{Twisted self-linking matrices and surgery signature defects}\label{subsec:surgery-formula}

\begin{lemma}\label{lem:surgery-defect}
Let $M$ be a closed connected oriented three-manifold equipped with a two-dimensional unitary local system $\alpha$ such that $H_*(M; \C^2_\alpha) = 0$. Let $c \subset M$ be an embedded oriented null-homologous circle with $\alpha(c) = I_2$, right-hand meridian $\mu_c$, and ordinary zero-framed longitude $\lambda_c \subset \partial \nu(c)$. Here a difference of defects denotes twisted signature minus twice ordinary signature of the indicated trace. When one end bounds with its system, gluing makes this the difference of absolute defects defined as in~\eqref{eq:defect-dK}.
\begin{enumerate}
\item[(1)] In $M^\circ = M \setminus \operatorname{int}(\nu(c))$, $H_1(M^\circ; \C^2_\alpha)$ has basis $\{[\mu_c \otimes e_1], [\mu_c \otimes e_2]\}$, and the matrix $\mathcal{L} \in M_2(\C)$ defined by $[\lambda_c \otimes v] = [\mu_c \otimes (\mathcal{L}v)]$ is Hermitian.
\item[(2)] Attaching a four-dimensional $2$-handle to $M \times [0,1]$ along $c \subset M \times \{1\}$ with framing $h \in \{\pm 1\}$ produces an outgoing boundary $M'$ over which $\alpha$ extends, changing the signature defect by
\begin{equation}\label{eq:handle-change}
  d(M', \alpha) - d(M, \alpha) = \sig(\mathcal{L} + h I_2) - 2h.
\end{equation}
\item[(3)] For every $n \in \Z \setminus \{0\}$, $1/n$-Dehn surgery on $c$ produces a manifold $M_{1/n}$ with
\begin{equation}\label{eq:1-over-n-change}
  d(M_{1/n}, \alpha) - d(M, \alpha) = \sig\bigl(\mathcal{L} + \tfrac{1}{n} I_2\bigr) - 2\sgn(n).
\end{equation}
\end{enumerate}
For a crossing change on a knot $K \subset S^3$ encircled by a linking-number-zero unknotted circle $c$ around two antiparallel strands of a crossing of sign $s \in \{\pm 1\}$, blowing down $c$ with framing $h = -s$ changes that crossing to sign $-s$ while preserving the zero framing of $K$.
\end{lemma}

\begin{proof}
Because $H_*(M; \C^2_\alpha) = 0$ and $\alpha|_{\nu(c)}$ is trivial, the Mayer--Vietoris sequence for $M = M^\circ \cup_{\partial \nu(c)} \nu(c)$ gives an isomorphism
\[
  H_1(\partial \nu(c); \C^2_\alpha) \xrightarrow{\ \sim\ } H_1(M^\circ; \C^2_\alpha) \oplus H_1(\nu(c); \C^2_\alpha),
\]
mapping $\mu_c \otimes v \mapsto ([\mu_c \otimes v], 0)$ onto the first summand; thus $\mathcal{L}$ is uniquely defined. Choosing $2$-chains $\Sigma_v \in C_2(M^\circ; \C^2_\alpha)$ with $\partial \Sigma_v = \lambda_c \otimes v - \mu_c \otimes (\mathcal{L}v)$, pushing a second chain $\Sigma_w$ to a deeper collar level in $M \times [0,1]$, and filling the meridian terms with normal disks in $\nu c$ and the longitude terms by collars to the attaching circle and the handle core produces closed $2$-cycles generating $H_2$ of the $2$-handle trace $W_h$ (by acyclicity of $M$) whose intersection pairing equals $\langle (\mathcal{L} + h I_2)v, w \rangle$. To see the sign, compute against a framed parallel of the attaching circle in the shallower slice. The term $\lambda_c$ contributes the linking operator $\mathcal L$ since in the exterior it is homologous to $\mu_c\mathcal L$. The added $h\mu_c$ contributes $hI_2$ by positive meridian linking. The disjoint parallel cores contribute zero. Hermitian symmetry of the $4$-manifold intersection pairing implies $\mathcal{L}^* = \mathcal{L}$. Because $c$ is null-homologous in $M$, the untwisted intersection form of $W_h$ modulo boundary classes is $\langle h \rangle$ of signature $h = \sgn(h)$, giving~\eqref{eq:handle-change}.

For~(3), attach a $0$-framed $2$-handle along $c$ and a $(-n)$-framed $2$-handle along $\mu_c$; Slam-Dunk elimination gives $1/n$-surgery on $c$, the untwisted intersection matrix $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & -n \end{smallmatrix}\bigr)$ is hyperbolic of signature~$0$, and Schur-complement congruence on the twisted $4 \times 4$ matrix $\bigl(\begin{smallmatrix} \mathcal{L} & I_2 \\ I_2 & -n I_2 \end{smallmatrix}\bigr)$ yields $\operatorname{diag}\bigl(\mathcal{L} + \frac{1}{n}I_2,\, -n I_2\bigr)$, whose signature is $\sig(\mathcal{L} + \frac{1}{n}I_2) - 2\sgn(n)$, proving~\eqref{eq:1-over-n-change}. Finally, a $+1$ blow-down inserts a negative full twist, switching a negative crossing on antiparallel strands to a positive crossing ($h = -s$), and $\lk(c, K) = 0$ preserves $\lambda_K$.
\end{proof}

\subsection{Exact linking calculations on the DT family and four census diagrams}\label{subsec:linking-calcs}

To compute $\mathcal{L}$ algebraically over $\Q(i)(z)$ for all transcendental $z \in S^1$, use the four order-$3$ unit quaternions $q_{(\epsilon_1,\epsilon_2)} = \frac{1}{2}(-1 + \epsilon_1 \mathbf{i} + \epsilon_2 \mathbf{j} + \epsilon_1\epsilon_2 \mathbf{k}) \in 2T \subset \SU(2)$, indexed $0,1,2,3$ in lexicographic order on $(\epsilon_1,\epsilon_2) \in \{-1,1\}^2$. Their conjugation table realizes the affine Alexander quandle $\F_4$ ($x \triangleright y = (1-\omega_3)y + \omega_3 x$), so nonconstant colorings $\pi_1(E_K) \to 2T$ sending knot meridians to $\{q_0,q_1,q_2,q_3\}$ lift nonconstant $\F_4$-colorings bijectively and map $\ker(h)$ onto $Q_8$. Evaluating the Fox derivation $D(uv) = D(u) + \alpha_z(u)D(v)$ on the Wirtinger relators and $\lambda_K$ (with circle meridians sent to $I_2$) expresses $D(\lambda_c)$ linearly in terms of $D(\mu_c)$; by evaluation duality between $1$-cocycles (derivations) and $1$-cycles, this matrix is dual to $\mathcal{L}$ and therefore shares the exact trace, determinant, and eigenvalues of $\mathcal{L}$. With unitary coefficients evaluation gives the adjoint, which has the same real spectrum. Coboundaries vanish on both peripheral curves since the holonomy there is trivial.

In all applications, including the intermediate flips below, the zero surgery is acyclic at transcendental $z$. Indeed on the knot exterior the untwisted finite representation has image on the height kernel contained in $Q_8$, and the meridian is a mod-two homology equivalence. Apply~\cite[Proposition~4.1]{FriedlPowell2012} as in Proposition~\ref{prop:phase-sum} and specialize. The meridian has no fixed vector after twisting. The longitude has trivial holonomy in our systems, so the filling solid torus and the gluing torus are both acyclic, giving the assertion by Mayer--Vietoris.

\begin{computation}\label{calc:dt-linking}
For the ordered two-component link $R \cup c$ in~\eqref{eq:dt-gauss}:
\begin{enumerate}
\item[(1)] Label Wirtinger meridian $x_i$ ($1 \le i \le 19$) as the arc leaving underpass $-i$ ($x_1,\dots,x_{17}$ on $R$; $x_{18}, x_{19}$ on $c$), so $\mu_c = x_{19}$ and $\lambda_c = x_6^{-1} x_2$. Appending the surgery relator $\mu_c \lambda_c^n = 1$, multiplying each row by $t$ so entries lie in $\Z[t, n]$, and deleting column $x_1$ produces a $20 \times 18$ Fox matrix $M(n)$ affine in $n \in \Z$. Since the deleted meridian has boundary $t-1$ and the other meridians have boundary $0$ or $t-1$, projection deleting its coordinate identifies the kernel of the first boundary with the free module on the remaining coordinates. Work over the Laurent ring, where clearing rows by $t$ is invertible. Over $\F_2[t^{\pm1}]$, $M(n) \bmod 2$ depends only on $n \bmod 2 \in \{0,1\}$, and at both parities its Smith normal form consists of seventeen~$1$'s and $t^4 + t^2 + 1 = q(t)^2$, establishing~\eqref{eq:mod2-q2} for $R_n$ for every $n \in \Z$. Before inverting $t$, the diagonals over $\F_2[t]$ are nine $1$'s, seven $t$'s, $t^2,t^3q^2$ at even parity and ten $1$'s, six $t$'s, $t^3,t^3q^2$ at odd parity. Over $\Z[t, n]$, all $\binom{20}{2} = 190$ maximal ($18 \times 18$) minors of $M(n)$ are independent of $n$: $155$ vanish, the $34$ minors omitting one of rows $1,\dots,17$ and one of rows $18, 19$ equal $\pm t^k(t^4 - 3t^2 + 1)$ ($12 \le k \le 18$), and omitting rows $18$ and $19$ gives $-t^{14}(t - 1)(t^4 - 3t^2 + 1)$; hence $\Delta_{R_n}(t) \doteqrel t^4 - 3t^2 + 1$ for all $n \in \Z$.
\item[(2)] Sending $(x_1,\dots,x_{17})$ to $z$ times the quaternions with respective indices $0$, $1$, $2$, $1$, $3$, $1$, $3$, $0$, $2$, $0$, $1$, $0$, $3$, $1$, $0$, $1$, $2$ and $x_{18}, x_{19} \mapsto I_2$ satisfies all $19$ Wirtinger relations and sends $\lambda_R$, $\mu_c$, and $\lambda_c$ to $I_2$, hence defines $\alpha_z$ on $M_{R_n}$ for all $n \in \Z$. Normalizing $D(x_1) = 0$ over $\Q(i)(z)$ leaves $34$ scalar unknowns in $(D(x_2),\dots,D(x_{18}))$ of full rank~$34$, yielding
\[
  D(\lambda_c) = \frac{2(z^2 - 1)}{z^2 + 1}\begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix} D(\mu_c),
\]
so $\mathcal{L}$ is conjugate to $\operatorname{diag}(d, -d)$ with $d = 2i(z^2 - 1)/(z^2 + 1)$ (eigenvalues $\pm 2\tan\theta$ at $z = e^{i\theta}$).
\end{enumerate}
\end{computation}

\begin{proof}[Proof of Theorem~\ref{thm:dt-family}]
Proposition~\ref{prop:upper-genera} and Computation~\ref{calc:dt-linking}(1) prove ribbonness of $R_0$, the bound $g_4^{\mathrm{top}}(R_n) \le g_4^{\mathrm{sm}}(R_n) \le 1$, $\Delta_{R_n}(t) \doteqrel t^4 - 3t^2 + 1$, and~\eqref{eq:mod2-q2}. By Lemma~\ref{lem:q8-unique}, $d_{R_0}(z) = 0$ at all transcendental $z = e^{i\theta} \in S^1$, and gluing the $1/n$-surgery trace of Lemma~\ref{lem:surgery-defect}(3) to the ribbon disk exterior of $R_0$ supplies a single bounding four-manifold over which $\alpha_z$ extends for all $z \in S^1$. Since $\mathcal{L} + \frac{1}{n}I_2$ has eigenvalues $\frac{1}{n} \pm 2\tan\theta$, equation~\eqref{eq:1-over-n-change} gives, for every $n \neq 0$ and transcendental $z = e^{i\theta}$,
\begin{equation}\label{eq:dt-defect-profile}
  d_{R_n}(e^{i\theta}) =
  \begin{cases}
    -2\sgn(n) & \text{if } 2|n \sin\theta| > |\cos\theta|, \\
    0         & \text{if } 2|n \sin\theta| < |\cos\theta|.
  \end{cases}
\end{equation}
Because $d_{R_n}$ has constant weak sign $-\sgn(n)$ on all transcendental points of $S^1$ and is strictly nonzero on the nonempty open arc $|\tan\theta| > 1/(2|n|)$, Proposition~\ref{prop:phase-sum} excludes any locally flat disk for $R_n$ in a mod-two homology ball, forcing $g_4^{\mathrm{top}}(R_n) = g_4^{\mathrm{sm}}(R_n) = 1$.
\end{proof}

For the four census diagrams $B_1, B_2, B_8, B_{10}$, put $x = z + z^{-1} = 2\cos\theta \in (-2,2)$ and define the real polynomials
\begin{equation}\label{eq:handle-polys}
  \begin{aligned}
    A(x) &= 5x^2 - 16, & B(x) &= 17x^2 - 64, & U(x) &= x^2 - 4, \\
    C(x) &= x^4 + 5x^3 + 10x^2 - 8x - 16, & E(x) &= 5x^3 + 22x^2 - 16x - 64, & P(x) &= 5x^2 + 13x + 10, \\
    F(x) &= 2x^4 + 6x^3 + 3x^2 - 16x - 24, & S(x) &= 2x^4 + 2x^3 - 5x^2 + 8, & Q(x) &= 6x^2 + 17x + 16.
  \end{aligned}
\end{equation}

\begin{table}[htbp]
\caption{Exact traces and determinants of the $2$-handle forms $H = \mathcal{L} + h I_2$ along the crossing-flip sequences of Table~\ref{tab:four-ops}, as rational functions of $x = z + z^{-1}$.}\label{tab:handle-forms}
\centering
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcrcc@{}}
\toprule
Census knot & Crossing & $h$ & $\tr(H)$ & $\det(H)$ \\
\midrule
$B_1, B_2$ & $6, 7$ resp. & $-1$ & $-2x^2 / A(x)$ & $x^2 / A(x)$ \\
$B_8$      & $6$          & $-1$ & $-E(x) / B(x)$ & $C(x) / B(x)$ \\
           & $7$          & $-1$ & $-x^2(x+6) / C(x)$ & $x^2 / C(x)$ \\
$B_{10}$   & $3$          & $+1$ & $U(x)Q(x) / F(x)$ & $U(x)P(x) / F(x)$ \\
           & $7$          & $-1$ & $-(2x+1)(3x+4) / P(x)$ & $S(x) / (U(x)P(x))$ \\
           & $12$         & $-1$ & $-2$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{computation}\label{calc:four-forms}
For the crossing-flip sequences of Table~\ref{tab:four-ops} we obtain the following data.
\begin{enumerate}
\item[(1)] At the four starts and four ribbon endpoints the Alexander polynomial is $t^4-3t^2+1\equiv q^2\bmod 2$ and the $\F_4$-coloring dimension, constants included, is two. Thus the based dimension is one, excluding the split module and proving~\eqref{eq:mod2-q2} there. The other three states have the following polynomial and unrestricted dimension, with rows indicating the flips already made.
\[
\begin{array}{cclc}
 B_8 & (6) & t^6-3t^5-2t^4+9t^3-2t^2-3t+1 & 3\\
 B_{10} & (3) & t^6-t^5-2t^4+3t^3-2t^2-t+1 & 2\\
 B_{10} & (3,7) & t^4-3t^2+1 & 3
\end{array}
\]
At all eleven states, requiring monochromatic equality at \emph{all} sites of that sequence gives dimension two including constants. Fix a nonconstant such coloring at the start. All four incident edges at each site have equal color, so the same edge colors solve the relations after every flip. The four conjugate order-three meridians in $2T$ project bijectively to the corresponding four affine elements in $\F_4\rtimes C_3$. Thus equal colors give identical lifted meridians, and the product of the oppositely signed meridians encircled at a site is trivial. The system extends across that surgery. Its preferred knot longitude stays trivial since the change is by a circle of linking number zero with trivial peripheral holonomy. Only the endpoints require uniqueness in Lemma~\ref{lem:q8-unique}.
\item[(2)] Over $\Q(i)(z)$, the Hermitian $2$-handle matrices $H = \mathcal{L} + h I_2$ have the exact rational traces and determinants in Table~\ref{tab:handle-forms}.
\item[(3)] On $[-2,2]$, $P, Q, S$ are strictly positive everywhere (negative discriminants for $P,Q$, zero Sturm root count on $[-2,2]$ for $S$), whereas each of $C, E, B, F, A$ is negative at $x = 0$, positive at $x = \pm 2$, and has exactly one positive and one negative root in $(-2,2)$, with root absolute values strictly separated in $(1, 3/2)$ for $C$, $(3/2, 9/5)$ for $E$, $(9/5, 2)$ for $B$, and $(8/5, 9/5)$ for $F$. The Sturm count on the entire real line for $F$ is also two.
\end{enumerate}
\end{computation}

\begin{proof}[Proof of Theorem~\ref{thm:four-mod2}]
Reversing the $2$-handle traces from each starting knot $B_k$ ($k \in \{1,2,8,10\}$) to its ribbon endpoint (where $d = 0$ by Lemma~\ref{lem:q8-unique}) gives a single bounding four-manifold for all $\alpha_z$, and~\eqref{eq:handle-change} yields $d_{B_k}(z) = \sum_{\text{steps}} (2h - \sig(H))$. At transcendental $z \in S^1$, $x = z + z^{-1} \in (-2,2)$ is transcendental (so $U(x) < 0$ and no polynomial in~\eqref{eq:handle-polys} vanishes); a $2 \times 2$ Hermitian matrix $H$ has $\sig(H) = 0$ when $\det(H) < 0$ and $\sig(H) = 2\sgn(\tr H)$ when $\det(H) > 0$.
\begin{itemize}
\item For $B_1$ and $B_2$ ($h = -1$): when $A(x) < 0$, $\det(H) < 0$ gives $\sig(H) = 0$ and $2h - \sig(H) = -2$; when $A(x) > 0$, $\det(H) > 0$ and $\tr(H) < 0$ give $\sig(H) = -2$ and $2h - \sig(H) = 0$. Thus $d_{B_1}(z) = d_{B_2}(z) = -2\,\mathbf{1}_{\{5x^2 - 16 < 0\}}$.
\item For $B_8$ ($h_1 = h_2 = -1$): by Computation~\ref{calc:four-forms}(3), $C(x) < 0 \Rightarrow E(x) < 0 \Rightarrow B(x) < 0$. When $B(x) > 0$, $C > 0$ and $E > 0$ make both forms negative definite ($\sig = -2, -2$), giving total $(-2+2)+(-2+2) = 0$. When $B(x) < 0$: if $C(x) > 0$, step~$1$ has $\det < 0$ ($\sig = 0$) and step~$2$ has $\det > 0, \tr < 0$ ($\sig = -2$); if $C(x) < 0$, step~$1$ has $\det > 0$, $-E/B < 0$ ($\sig = -2$) and step~$2$ has $\det < 0$ ($\sig = 0$). In both subcases $d_{B_8}(z) = -2$, so $d_{B_8}(z) = -2\,\mathbf{1}_{\{17x^2 - 64 < 0\}}$.
\item For $B_{10}$ ($h_1 = +1$, $h_2 = h_3 = -1$): since $U < 0$ and $P, Q, S > 0$ on $(-2,2)$, step~$2$ has $\det = S/(UP) < 0$ ($\sig = 0$, contributing $-2 - 0 = -2$) and step~$3$ has $\det = 1, \tr = -2$ ($\sig = -2$, contributing $-2 - (-2) = 0$). Step~$1$ has $\det = UP/F$: when $F(x) < 0$, $\det > 0$ and $\tr = UQ/F > 0$ give $\sig = +2$ (contributing $2 - 2 = 0$, total $-2$); when $F(x) > 0$, $\det < 0$ gives $\sig = 0$ (contributing $2 - 0 = +2$, total $+2 - 2 = 0$). Hence $d_{B_{10}}(z) = -2\,\mathbf{1}_{\{F(x) < 0\}}$.
\end{itemize}
All four defect functions are $\le 0$ everywhere on transcendental $S^1$ and equal $-2$ near $z = i$ ($x = 0$). Proposition~\ref{prop:phase-sum} and Proposition~\ref{prop:upper-genera} complete the proof.
\end{proof}

\section{Signed sums in integral homology balls and joint census synthesis}\label{sec:signed-sums-synthesis}

\begin{proof}[Proof of Theorem~\ref{thm:signed-sums-q8}]
Suppose a nonempty signed sum $J = \cs_{j=1}^l \varepsilon_j K_j$ ($\varepsilon_j \in \{\pm 1\}$, $K_j \in \{B_1, B_2, B_8, B_{10}\} \cup \{R_n : n \neq 0\}$) bounds a locally flat disk $D$ in an integral homology ball with exterior $W$. Here $H_1(W;\Z) \cong \Z$ is generated by the common positive meridian $\mu$, so the meridional index in Proposition~\ref{prop:phase-sum} is $c = 1$, $f(t) = q(t) = t^2 + t + 1$, and $D_q = \F_2[t^{\pm 1}]_{(q)}$ has residue field $D_q/(q) = \F_4$.

\emph{Step 1: Nonvanishing boundary coordinates via Blanchfield isotropy.} Write $V = H_1(W; D_q)$, so the boundary map is $A_J = \bigoplus_{j=1}^l D_q e_j / (q^2 e_j) \to V$, with image $Y$ and kernel $P_0$, each of $D_q$-length~$l$ by the $l$-summand analog of~\eqref{eq:five-term-f}. In particular $d = \dim_{\F_4}(Y / qY) \ge 1$. On $A_J$, Poincaré duality on $M_J$, the inverse Bockstein for $0 \to D_q \to \F_2(t) \to \F_2(t)/D_q \to 0$, and evaluation define the nonsingular $t \mapsto t^{-1}$ sesquilinear linking pairing (linear in the first variable) $\Bl \colon A_J \times A_J \to \F_2(t)/D_q$. Because the splitting annuli of $E_J$ and the filling solid tori are $D_q$-acyclic ($t - 1 \in D_q^\times$), $\Bl$ splits orthogonally across the $l$ summands, and nonsingularity on $D_q e_j / (q^2 e_j)$ implies $\Bl(e_j, e_j) \equiv u_j / q^2 \pmod{D_q}$ with $u_j \in D_q^\times$ (so $\Bl(e_j, q e_j) \equiv t^{-2} u_j / q \not\equiv 0 \pmod{D_q}$). Naturality of duality on $(W, M_J)$ and $\F_2(t)$-acyclicity of $W$ make $P_0$ isotropic for $\Bl$. Indeed a kernel element bounds in $H_2(W,M_J;D_q)$, so its dual on the boundary restricts from $H^2(W;D_q)$ up to involution. Its inverse Bockstein therefore restricts from $H^1(W;\F_2(t)/D_q)$ and evaluates to zero on every other kernel element. If $e_j$ mapped into $qY$, then $e_j - q a \in P_0$ for some $a \in A_J$, whence $q(e_j - q a) = q e_j \in P_0$ and $0 = \Bl(e_j - q a, q e_j) = \Bl(e_j, q e_j) \neq 0$, a contradiction. Therefore \emph{every generator $e_j$ ($1 \le j \le l$) has nonzero image $\bar{e}_j \neq 0$ in $Y / qY \cong \F_4^d$}.

\emph{Step 2: Pre-tensor quotient and summand additivity.} For each nonzero $\F_4$-linear functional $\ell \colon Y / qY \to \F_4$, let $U_\ell = \ker(Y \twoheadrightarrow Y / qY \xrightarrow{\ell} \F_4)$, a $D_q$-submodule of $V$, and replace $V$ by $V_\ell = V / U_\ell$ \emph{before} forming the tensor square in Step~2 of Proposition~\ref{prop:phase-sum}. In $V_\ell$, the full boundary module $A_J$ has simple length-one image $Y / U_\ell \cong \F_4$ (no extension of $\ell$ to $V$ is needed), so Steps~2--3 of Proposition~\ref{prop:phase-sum} apply verbatim to $V_\ell$ and yield a finite quotient $\psi_{F,\ell} \colon \pi_1(W) \to G_{F,\ell}$ and an irreducible unitary representation $\beta_{0,\ell} \colon G_{F,\ell} \to \U(2m_\ell)$ ($m_\ell \ge 1$) with $\beta_{0,\ell}(\psi_{F,\ell}(\mu)) = A \otimes \operatorname{diag}(\zeta_1,\dots,\zeta_{m_\ell})$ ($A \in 2T \subset \SU(2)$ of order~$3$).

Call index $j \in \{1,\dots,l\}$ \emph{active} for $\ell$ if $\ell(\bar{e}_j) \neq 0$, and \emph{inactive} if $\ell(\bar{e}_j) = 0$. Restrict $\psi_{F,\ell}$ along $\pi_1(E_{K_j}) \to \pi_1(E_J) \to \pi_1(M_J) \to \pi_1(W)$:
\begin{itemize}
\item If $j$ is active, $N_{E_{K_j}}$ surjects onto $Y / U_\ell = B_\ell / \langle b_\ell \rangle$, hence onto $B_\ell \cong Q_8$. By Lemma~\ref{lem:q8-unique} on $\pi_1(E_{K_j})$, each $2$-dimensional $\nu$-block of $(\beta_{0,\ell} \circ \psi_{F,\ell}) z^H$ restricts on $\pi_1(E_{K_j})$ to a representation unitarily conjugate to $\alpha^{(j)}_{\zeta_\nu z}$ (the trace $-\zeta_\nu z$ on the common meridian $\mu$ determines the scalar phase $\zeta_\nu z$ under unitary conjugation). Because $\alpha^{(j)}(\lambda_j) = I_2$ on the computed system of $K_j$, $\beta_{0,\ell}(\psi_{F,\ell}(\lambda_j)) = I_{2m_\ell}$.
\item If $j$ is inactive, $N_{E_{K_j}}$ maps into $B_\ell \cap C_\ell = \langle b_\ell \rangle$, on which $t - 1 = 0$, whereas $t - 1$ is surjective on $H_1(N_{E_{K_j}};\Z)$; hence $\psi_{F,\ell}(N_{E_{K_j}}) = \{1\}$, killing $\lambda_j$ and reducing the $\nu$-block on $K_j$ to the two abelian characters with meridian values $\zeta_\nu z\exp(\pm2\pi i/3)$, the eigenvalues of $\zeta_\nu z A$.
\end{itemize}
Because every individual longitude $\lambda_j$ dies, $(\beta_{0,\ell} \circ \psi_{F,\ell}) z^H$ descends across the standard four-dimensional cobordism $C_{\mathrm{sum}}$ built by gluing the tops of $M_{\varepsilon_j K_j} \times [0,1]$ sequentially along their filling solid tori (identify knot meridians and reverse the knot longitudes). The complementary exteriors then meet along a meridional annulus, with the remaining filling killing the product of the longitudes. At transcendental $z \in S^1$, each gluing solid torus has nontrivial core holonomy $\zeta_\nu z A$ (no eigenvalue~$1$), hence is twisted-acyclic, while its ordinary $H_1$ injects into the incoming boundary; thus $H_2(C_{\mathrm{sum}})$ comes purely from the incoming boundary both twisted and untwisted, so both signatures of $C_{\mathrm{sum}}$ vanish. On each inactive summand use the abelian bounding manifold in~\cite[Lemma~4.1]{Powell2017} with all the abelian characters together. Each defect is the Levine--Tristram signature at the corresponding eigenvalue, zero since $\Delta_{K_j}(t)=t^4-3t^2+1$ has no unit roots and the signature is zero near $1$. On each active summand use one bounding manifold from Section~\ref{sec:diagrams-and-dt} with the direct sum of all its phase extensions. Thus the boundary systems match on a single copy of each incoming component. Since $M_{-K} = -M_K$ reverses ambient orientation while fixing $\mu$, $d_{-K}(z) = -d_K(z)$. Gluing $C_{\mathrm{sum}}$ to $W$ (acyclic at transcendental $z$) and to the individual bounding manifolds therefore forces
\begin{equation}\label{eq:active-sum}
  \sum_{\nu=1}^{m_\ell} \sum_{j\text{ active for }\ell} \varepsilon_j d_{K_j}(\zeta_\nu z) = 0 \qquad \text{for every transcendental } z \in S^1.
\end{equation}

\emph{Step 3: Separating jump angles and summing over $\ell$.} For $m \ge 1$, put $\theta_m = \arctan(1/(2m)) \in (0, \pi/4)$. Since $5(2\cos\theta)^2 - 16 < 0 \Leftrightarrow |\tan\theta| > 1/2$ and $17(2\cos\theta)^2 - 64 < 0 \Leftrightarrow |\tan\theta| > 1/4$, the defect profiles of $B_1$ and $B_2$ equal $d_{R_1}$, that of $B_8$ equals $d_{R_2}$, and $d_{R_{-m}} = -d_{R_m}$. On $(-\pi/2, \pi/2)$ (extended $\pi$-periodically), $d_{R_m}(e^{i\theta})$ jumps by $-2$ across $+\theta_m$ and by $+2$ across $-\theta_m$.

We verify that no two angles in $\{\pm \theta_m : m \ge 1\}$ agree modulo $\pi\Q$: if $\psi \in \pi\Q$ has finite rational tangent $\tan\psi \in \Q$, then $e^{2i\psi} = (1 + i\tan\psi)/(1 - i\tan\psi) \in \Q(i)$ is a root of unity in $\Q(i)$, forcing $e^{2i\psi} \in \{\pm 1, \pm i\}$ and $\tan\psi \in \{0, \pm 1\}$. For $m \neq k$ ($m,k \ge 1$), $|\tan(\theta_m - \theta_k)| = |2(k-m)|/(4mk+1) \in (0,1)$, and for any $m,k \ge 1$ (including $m = k$), $\tan(\theta_m + \theta_k) = 2(m+k)/(4mk-1) > 0$ has even numerator and odd denominator, so cannot equal~$1$. Likewise, no jump endpoint $z_0 = e^{i\varphi_0}$ of $d_{B_{10}}$ (where $F(z_0 + z_0^{-1}) = 0$) lies in $\zeta e^{\pm i\theta_m}$ for any root of unity $\zeta$: $F(x) = 2x^4 + 6x^3 + 3x^2 - 16x - 24$ is irreducible modulo~$5$ (hence over $\Q$) and has only two real roots by Computation~\ref{calc:four-forms}(3), so $z_0 + z_0^{-1}$ has nonreal Galois conjugates, whereas every Galois conjugate of $\xi = \zeta(2m \pm i)/\sqrt{4m^2+1}$ in the abelian CM field $\Q(\zeta, i, \sqrt{4m^2+1})$ has complex modulus~$1$, making $\xi + \xi^{-1}$ totally real.

In~\eqref{eq:active-sum}, write $\zeta_\nu = e^{i\alpha_\nu}$ ($\alpha_\nu \in 2\pi\Q$). Taking the difference of right-hand and left-hand limits through transcendental points at $\theta = \theta_m - \alpha_1$ isolates only those translates $\nu$ with $\alpha_\nu \equiv \alpha_1 \pmod\pi$ (at least $\nu = 1$), each contributing $-2$ times the net active signed coefficient $C_m(\ell)$ of profile $d_{R_m}$; hence $C_m(\ell) = 0$ for every $m \ge 1$. Equation~\eqref{eq:active-sum} then reduces to $C_0(\ell) \sum_{\nu=1}^{m_\ell} d_{B_{10}}(\zeta_\nu z) = 0$, and since $d_{B_{10}} \le 0$ everywhere with $d_{B_{10}} = -2$ on an open arc around $i$, we also obtain $C_0(\ell) = 0$. Finally, because $\bar{e}_j \neq 0 \in \F_4^d$ for every $j \in \{1,\dots,l\}$ by Step~1, each summand $j$ is active on exactly $4^d - 4^{d-1} = 3 \cdot 4^{d-1} > 0$ nonzero functionals $\ell \colon \F_4^d \to \F_4$. Summing $C_0(\ell) = 0$ and $C_m(\ell) = 0$ over all nonzero $\ell$ and dividing by $3 \cdot 4^{d-1}$ yields~\eqref{eq:q8-sum-relations}.
\end{proof}

\begin{remark}\label{rem:unresolved-pairs}
Theorem~\ref{thm:signed-sums-q8} relies on the common phase multiset $\{\zeta_1,\dots,\zeta_{m_\ell}\}$ shared across all active summands at height~$1$. Because $d_{B_1} = d_{B_2} = d_{R_1}$ and $d_{R_{-m}} = -d_{R_m}$, equations~\eqref{eq:q8-sum-relations} vanish on $B_1 \cs (-B_2)$ and on $R_m \cs R_{-m}$, leaving their concordance orders undecided by this test.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:joint-synthesis}]
By Computations~\ref{comp:nine-data}(1), \ref{comp:sixteen-data}(1), and~\ref{calc:dt-linking}(1), $\Delta_{A_j} \doteqrel \ph^2$ ($1 \le j \le 9$) is coprime in $\Q[t^{\pm 1}]$ to $p_+ p_-$, while $\ph$ does not divide $\Delta_{B_k}$ ($1 \le k \le 16$) or $\Delta_{R_n} \doteqrel p_+ p_-$ in $\Q[t^{\pm 1}]$.
\begin{enumerate}
\item[(1)] If $J = (\cs_{j=1}^9 \alpha_j A_j) \cs (\cs_{k=1}^{16} \beta_k B_k)$ bounds a locally flat disk $D$ in an integral homology ball, applying Theorem~\ref{thm:nine-main} with $\Ex = \cs_{k=1}^{16} \beta_k B_k$ gives $\alpha_1 = \dots = \alpha_9 = 0$. If in addition $C_D = 0$, applying Theorem~\ref{thm:sixteen-disk} (now with $\Ex$ trivial, or directly with $\Ex = \cs_{j=1}^9 \alpha_j A_j$) gives $\beta_1 = \dots = \beta_{16} = 0$. The remaining equivalences follow as in Corollary~\ref{cor:sixteen-ribbon}.
\item[(2)--(3)] Suppose $J = (\cs_{j=1}^9 \alpha_j A_j) \cs \beta_{10} B_{10} \cs \beta_1 B_1 \cs \beta_8 B_8 \cs (\cs_{m \ge 1} \gamma_m R_m)$ bounds a locally flat disk in an integral homology ball (where in~(2) all $\gamma_m = 0$, or $B_2$ replaces $B_1$, and in~(3) $\beta_1 = \beta_8 = 0$). Applying Theorem~\ref{thm:nine-main} with $\Ex = \beta_{10} B_{10} \cs \beta_1 B_1 \cs \beta_8 B_8 \cs (\cs_{m \ge 1} \gamma_m R_m)$ forces $\alpha_1 = \dots = \alpha_9 = 0$. Thus $\Ex$ itself bounds that locally flat disk in the integral homology ball, and Theorem~\ref{thm:signed-sums-q8} (with $\gamma_{-m} = 0$ for all $m \ge 1$) forces $\beta_{10} = 0$, $\beta_1 + \gamma_1 = 0$, $\beta_8 + \gamma_2 = 0$, and $\gamma_m = 0$ ($m \ge 3$), so every coefficient vanishes. \qedhere
\end{enumerate}
\end{proof}

\begin{table}[htbp]
\caption{Summary crosswalk of the twenty-five Dunfield--Gong V1 census knots (numerical invariants appear in Tables~\ref{tab:nine} and~\ref{tab:sixteen}).}\label{tab:crosswalk}
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Knot & V1 diagram ID & $\Delta$ factors & Prior single-knot status and present theorem \\
\midrule
$A_1$ & \texttt{18nh\_00706780}  & $\ph^2$ & Nonslice, $g_4=1$~\cite[Thm.~409]{Tark2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_2$ & \texttt{18nh\_00942727}  & $\ph^2$ & Nonslice, $g_4=1$~\cite[Thm.~409]{Tark2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_3$ & \texttt{19nh\_016363118} & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_4$ & \texttt{19nh\_025907390} & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_5$ & \texttt{19nh\_025898759} & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_6$ & \texttt{19nh\_098035834} & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_7$ & \texttt{K15n33471}       & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_8$ & \texttt{K15n137921}      & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
$A_9$ & \texttt{16n843878}       & $\ph^2$ & Nonslice~\cite[Prop.~2]{Brejevs2026}; $\Z^9$-independent (Thm.~\ref{thm:nine-main}) \\
\midrule
$B_1$  & \texttt{17nh\_0000497}   & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~32]{Tark2026}; $g_4=1$, mod-$2$ nonslice (Thms.~\ref{thm:four-mod2}, \ref{thm:signed-sums-q8}) \\
$B_2$  & \texttt{18nh\_00000957}  & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~32]{Tark2026}; $g_4=1$, mod-$2$ nonslice (Thms.~\ref{thm:four-mod2}, \ref{thm:signed-sums-q8}) \\
$B_3$  & \texttt{18nh\_00024996}  & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_4$  & \texttt{18nh\_00068958}  & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_5$  & \texttt{18nh\_00251375}  & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_6$  & \texttt{18nh\_00341340}  & $p_+ p_-$ & $C_D\neq 0$~\cite[proof of Prop.~56]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_7$  & \texttt{18nh\_00584034}  & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_8$  & \texttt{19nh\_000006042} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~32]{Tark2026}; $g_4=1$, mod-$2$ nonslice (Thms.~\ref{thm:four-mod2}, \ref{thm:signed-sums-q8}) \\
$B_9$  & \texttt{19nh\_000021904} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~32]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{10}$&\texttt{19nh\_000084344} & $p_+ p_-$ & $C_D\neq 0$~\cite[proof of Prop.~56]{Tark2026}; $g_4=1$, mod-$2$ nonslice (Thms.~\ref{thm:four-mod2}, \ref{thm:signed-sums-q8}) \\
$B_{11}$&\texttt{19nh\_000132172} & $p_+ p_-$ & $C_D\neq 0$~\cite[proof of Prop.~56]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{12}$&\texttt{19nh\_000148734} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~32]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{13}$&\texttt{19nh\_000153392} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{14}$&\texttt{19nh\_000730991} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{15}$&\texttt{19nh\_002774413} & $p_+ p_-$ & $C_D\neq 0$~\cite[Prop.~361]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
$B_{16}$&\texttt{19nh\_003185119} & $p_+ p_-$ & $C_D\neq 0$~\cite[proof of Prop.~56]{Tark2026}; bounds of Thms.~\ref{thm:sixteen-disk}, \ref{thm:sixteen-maxima} (undecided here) \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification, controls, and formalization boundaries}\label{sec:checks}

\subsection{Diagram conventions and exact arithmetic reproduction}\label{subsec:repro-conventions}

Let an $n$-crossing knot planar diagram from Appendix~\ref{app:diagrams} have edge labels $\{1,\dots,2n\}$ (shifting by $1 - \min$ if $0$-based). Merge over-edges $b$ and $d$ across each row $(a,b,c,d)$ to form $n$ Wirtinger arcs $0,\dots,n-1$ in order of first appearance among $1,\dots,2n$. In each row $(a,b,c,d)$, $c \equiv a + 1 \pmod{2n}$; set the crossing sign $s = +1$ if $b \equiv d + 1 \pmod{2n}$ and $s = -1$ if $d \equiv b + 1 \pmod{2n}$. With incoming under-arc $i = \mathrm{arc}(a)$, outgoing under-arc $j = \mathrm{arc}(c)$, and over-arc $o = \mathrm{arc}(b)$, use the Wirtinger relation $x_j = x_o^s x_i x_o^{-s}$, i.e., $x_o x_p = x_q x_o$ where $(p,q) = (i,j)$ for $s = +1$ and $(j,i)$ for $s = -1$. Deleting the last relation and last arc column of $(1-t)e_o + t e_p - e_q$ and interpolating the integer Bareiss determinants at $t = 0,1,\dots,n-1$ in the falling-factorial Newton basis yields $\Delta_K(t)$ up to a monomial and sign, normalized by $|\Delta_K(1)| = 1$.

For the preferred longitude in Sections~\ref{sec:nine-proof} and~\ref{sec:sixteen-cochains}, start at the unique outgoing under-edge $c$ with $\mathrm{arc}(c) = 0$, step cyclically through $1,\dots,2n$, \emph{prepend} $x_o^s$ at each encountered incoming under-edge $a$ (so the running word conjugates $x_0$ to the current meridian and commutes with $x_0$ after one full circuit), and multiply on the right by $x_0^{-\sum s}$. Use this same order throughout. When comparing presentations, transport both the meridian relation and the longitude word.

\subsection{Finite-field and cochain verification details}\label{subsec:repro-nine}

\begin{itemize}
\item \emph{Computation~\ref{comp:nine-data}.} In the $6(n-1) \times 6(n-1)$ induced Fox matrix over $\F_{\ell^2}[T]$, crossing row $x_o x_p x_o^{-1} x_q^{-1}$ contributes $I_6 - \rho_v(x_q)$, $\rho_v(x_o)$, and $-I_6$ in columns $o, p, q$; evaluating $\det$ at $n+2$ distinct elements of $\F_{\ell^2}$ and applying Newton interpolation recovers $D_{A_j,v}(T)$ exactly. For a nonzero determinant, after stripping powers of $T$ so $\deg f = d_0 \ge 0$, any root in $\overline{\F}_\ell^\times$ of $5$-power order over $u$ lies in an extension of degree $r \le d_0$, where $v_5(\ell^{2r} - 1) = v_5(\ell^2 - 1) + v_5(r) \le b := v_5(\ell^2 - 1) + \lfloor \log_5 \max(1, d_0) \rfloor$; repeatedly replacing $f$ by $f / \gcd(f, T^{5^b} - u^{5^b})$ and summing the removed degrees computes $m_u(f)$ with multiplicity, including inseparable factors. For the $54$ isotropic-line exclusions in Computation~\ref{comp:nine-data}(2) ($20$ at $\ell = 19$, $31$ at $\ell = 59$, $3$ at $\ell = 79$, all with $m_u = 1$), $\bar{\zeta}_5$ is $(z_0)^{(\ell^2-1)/5}$ for the lexicographically first $z_0 = x + y i \in \F_{\ell^2}^\times$ whose $(\ell^2-1)/5$-th power is nontrivial. Count a line at its first successful prime in this order, testing every nonzero vector up to multiplication by $\omega$ and every norm-one $u$. With these three primes this test excludes $5,4,0$ lines out of six on the SnapPy~\cite{SnapPy} controls \texttt{K11n73}, \texttt{K11n74} and $3_1\cs(-3_1)$ respectively.
\item \emph{Computation~\ref{comp:sixteen-data}.} Over $F = \Q(\sqrt{5})$ represented as exact pairs $(p,q) \in \Q^2$ ($p + q\sqrt{5}$), \eqref{eq:primitive} solves $(1 - rs)v_o + rs\,v_p - v_q = x_q s y_o - x_o s y_p$ with $v_0 = 0$, and $\kappa_{rsw}$ solves $(1 - u)f_o + u f_p - f_q + \kappa u\bigl((e_u)_o - (e_u)_p\bigr) = \Tprod(x_q, x_o) - \Tprod(x_o, x_p)$ with $f_0 = 0$. Reversed mirrors $(2n+1-c,\, 2n+1-b,\, 2n+1-a,\, 2n+1-d)$ verify $\Jinv(-B_k) = -\Jinv(B_k)$, $\Gamma(-B_k) = \Gamma(B_k)$, and $(s_+, s_-)(-B_k) = (-s_+, -s_-)$, while reversals $(2n+1-c,\, 2n+1-d,\, 2n+1-a,\, 2n+1-b)$ preserve $\Jinv,\Gamma$ and interchange the two signs (a visible change precisely on rows $6,11,16$). Here the arguments of $\Tprod$ in the linear equation denote the ordered meridians, evaluated using all three cocycles.
\item \emph{Computations~\ref{calc:dt-linking} and~\ref{calc:four-forms}.} Use exact elimination over $\Q(i)(z)$ on the Wirtinger relations. For clarity one can drill the crossing circle combinatorially. At the current site $u>0$ replace the visits $-u,u$ by $(r,-l,-u),(u,-b,d)$, respectively, and add the circle $(l,b,-d,-r)$ with fresh labels $l,r,b,d$. Give $l,r$ the same sign and $b,d$ the opposite sign, choosing the planar rotation by the face count. The two short legs run oppositely. Filling with $h=-s_u$ adds two crossings of sign $-s_u$, one cancelling the old crossing by type~II. Assign identity to the circle meridians. To lift a based nonconstant coloring, assign $0,1$ to two distinct order-three meridians $C_0,C_1$ in one conjugacy class of $2T$, $\omega$ to $C_0C_1C_0^{-1}$ and $\omega^2$ to the remaining one, where $q(\omega)=0$. Conjugation then implements $v\mapsto \omega v+(1-\omega)u'$ for color $u'$ of the conjugating meridian. Twist knot meridians by $z$. Express the two peripheral chains by Fox differentiation of their words, with products read as above, and solve for the longitude modulo the relation rows in the meridian basis. As applicability controls, the $q$-valuations are $0$ for $6_1$ and $\texttt{18nh\_00000601}$, and $4$ for $\texttt{19nh\_000889975}$.
\end{itemize}

\subsection{Correspondence with companion Lean~4 algebraic developments}\label{subsec:lean-scope}

To prevent any ambiguity between machine-checked linear algebra and unformalized topology:
\begin{enumerate}
\item[(1)] \emph{Finite-field parity deduction (\texttt{Nine}, Lean~4.37.1).} On $V = \F_5^4$ with operator and quadratic form
\[
  \mathrm{turn}(a_1,b_1,a_2,b_2) = (-b_1, a_1+b_1, -b_2, a_2+b_2), \qquad
  \mathrm{quad}(a_1,b_1,a_2,b_2) = a_1 b_2 - b_1 a_2
\]
(satisfying $\mathrm{turn}^2 - \mathrm{turn} + 1 = 0$), theorem \texttt{Nine.arbitrary\_sum} proves that for any nonempty finite index type $I$, row map $k \colon I \to \mathrm{Fin}\,9$, per-row signs $s \colon \mathrm{Fin}\,9 \to \mathrm{Bool}$ (true means negative), and $\mathrm{turn}$-stable $\F_5$-subspace $E \subseteq V^I$ self-dual for the signed sum of polar forms, either $E$ contains one of the $6$ marked isotropic vectors supported on a single coordinate~$i$ or there exists $x \in E$ with $\sum_{i \in I} \mathrm{bit}(k(i), x_i) \neq 0$ in $\Z/2\Z$. The precursor axiom report for this theorem lists only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The nine $625$-entry tables are in the precursor coordinates, with the primitive fifth root $7+16i=(2+4i)^2$ at $19$. Squaring the primitive root acts by scaling the character by $2$. This permutes the nonzero quadratic levels by negation and preserves the pair of counts used in the proof. Identifying the nine tables and $54$ marked points with Computation~\ref{comp:nine-data} and proving Proposition~\ref{prop:nine-disk} remain outside Lean.
\item[(2)] \emph{Product-code deficit bound (\texttt{ProductBound}, Lean~4.37.1).} In \texttt{OneOrderChallenge.lean} / \texttt{OneOrder.lean}, the indices in Lean corresponding to $B_1$ through $B_{16}$ in that order are
\[
  (0, 1, 8, 5, 6, 12, 7, 2, 3, 13, 14, 4, 9, 10, 11, 15)
\]
with positive-orientation tables $3600\Jinv$ and $120000\Gamma$. Here true means positive. The common scaling in the mixed equation is $3600$, and one can multiply one of the two pure coefficients in each row by $120000$ to rescale their product. The precursor contains the separation check \texttt{ProductBound.gamma\_test}. Its \texttt{originalSignedBound} deduces $N\le8M$ given a total deficit at most $2M$ under the stated algebraic identities. The results \texttt{reciprocal\_defect} and \texttt{generator\_bound} treat maps and generating families in that algebraic model. The proof of \texttt{originalSignedBound} obtains the algebraic $N\le4\delta$ internally (\texttt{aux} after \texttt{hscore}). The general sign estimate is outside Lean. A single-partition result \texttt{single\_bound} and results assuming a second mixed identity have different hypotheses. The diagram-to-table computation, topology, cochain and Morse arguments, and Sections~\ref{sec:q8-obstruction}--\ref{sec:signed-sums-synthesis} are outside these developments.
\end{enumerate}

\appendix
\section{Planar diagrams and explicit Reidemeister certificates}\label{app:diagrams}

\subsection{Literal Version~1 planar diagrams of the twenty-five census knots}\label{subsec:app-pds}

Each list below reproduces the literal planar diagram from Dunfield and Gong~\cite{DunfieldGongData2025}, together with the first $16$ hexadecimal characters of the SHA-256 digest of its compact JSON string \texttt{[[a,b,c,d],...]}.

{\footnotesize
\smallskip
\noindent\textbf{$A_{1}$ = \texttt{18nh\_00706780}} (18 crossings; V1 PD SHA-256 \texttt{d6d0015d646a4264\ldots}):\\
\hspace*{1.2em}\texttt{[(12,2,13,1), (2,28,3,27), (3,22,4,23), (19,4,20,5), (32,5,33,6), (6,33,7,34),}\\
\hspace*{1.2em}\texttt{(7,20,8,21), (21,8,22,9), (34,9,35,10), (10,35,11,36), (28,12,29,11), (13,27,14,26),}\\
\hspace*{1.2em}\texttt{(23,15,24,14), (15,25,16,24), (25,17,26,16), (17,31,18,30), (31,19,32,18), (36,29,1,30)]}\par\smallskip

\noindent\textbf{$A_{2}$ = \texttt{18nh\_00942727}} (18 crossings; V1 PD SHA-256 \texttt{2d8c3c838fff7115\ldots}):\\
\hspace*{1.2em}\texttt{[(20,2,21,1), (2,11,3,12), (30,4,31,3), (4,32,5,31), (32,6,33,5), (6,30,7,29),}\\
\hspace*{1.2em}\texttt{(34,7,35,8), (17,8,18,9), (9,36,10,1), (10,19,11,20), (25,12,26,13), (13,23,14,22),}\\
\hspace*{1.2em}\texttt{(23,15,24,14), (15,26,16,27), (27,16,28,17), (35,19,36,18), (21,25,22,24), (28,33,29,34)]}\par\smallskip

\noindent\textbf{$A_{3}$ = \texttt{19nh\_016363118}} (19 crossings; V1 PD SHA-256 \texttt{c14df3b94d2f73c2\ldots}):\\
\hspace*{1.2em}\texttt{[(1,13,2,12), (33,2,34,3), (3,8,4,9), (31,5,32,4), (5,31,6,30), (17,6,18,7),}\\
\hspace*{1.2em}\texttt{(7,18,8,19), (9,32,10,33), (10,24,11,23), (22,12,23,11), (13,1,14,38), (14,22,15,21),}\\
\hspace*{1.2em}\texttt{(24,16,25,15), (16,30,17,29), (28,20,29,19), (20,26,21,25), (35,26,36,27), (27,36,28,37),}\\
\hspace*{1.2em}\texttt{(37,34,38,35)]}\par\smallskip

\noindent\textbf{$A_{4}$ = \texttt{19nh\_025907390}} (19 crossings; V1 PD SHA-256 \texttt{ae1387d9f5c036b6\ldots}):\\
\hspace*{1.2em}\texttt{[(1,13,2,12), (35,2,36,3), (3,34,4,35), (4,22,5,21), (28,5,29,6), (6,29,7,30),}\\
\hspace*{1.2em}\texttt{(32,7,33,8), (8,31,9,32), (30,9,31,10), (10,27,11,28), (20,12,21,11), (13,1,14,38),}\\
\hspace*{1.2em}\texttt{(14,20,15,19), (18,16,19,15), (16,26,17,25), (26,18,27,17), (22,34,23,33), (23,36,24,37),}\\
\hspace*{1.2em}\texttt{(37,24,38,25)]}\par\smallskip

\noindent\textbf{$A_{5}$ = \texttt{19nh\_025898759}} (19 crossings; V1 PD SHA-256 \texttt{f4f7af709ad59a27\ldots}):\\
\hspace*{1.2em}\texttt{[(32,1,33,2), (2,7,3,8), (34,4,35,3), (25,4,26,5), (5,26,6,27), (6,34,7,33),}\\
\hspace*{1.2em}\texttt{(8,22,9,21), (20,10,21,9), (10,30,11,29), (30,12,31,11), (19,12,20,13), (13,18,14,19),}\\
\hspace*{1.2em}\texttt{(37,15,38,14), (15,24,16,25), (35,16,36,17), (17,23,18,22), (23,36,24,37), (27,1,28,38),}\\
\hspace*{1.2em}\texttt{(28,32,29,31)]}\par\smallskip

\noindent\textbf{$A_{6}$ = \texttt{19nh\_098035834}} (19 crossings; V1 PD SHA-256 \texttt{55bc7764c46eb711\ldots}):\\
\hspace*{1.2em}\texttt{[(24,1,25,2), (2,25,3,26), (3,13,4,12), (37,4,38,5), (5,10,6,11), (33,7,34,6),}\\
\hspace*{1.2em}\texttt{(7,29,8,28), (29,9,30,8), (9,33,10,32), (11,36,12,37), (13,1,14,38), (14,24,15,23),}\\
\hspace*{1.2em}\texttt{(20,16,21,15), (16,27,17,28), (17,35,18,34), (35,19,36,18), (26,19,27,20), (21,30,22,31),}\\
\hspace*{1.2em}\texttt{(31,22,32,23)]}\par\smallskip

\noindent\textbf{$A_{7}$ = \texttt{K15n33471}} (15 crossings; V1 PD SHA-256 \texttt{626453a481a13b1c\ldots}):\\
\hspace*{1.2em}\texttt{[(4,2,5,1), (2,8,3,7), (8,4,9,3), (5,20,6,21), (19,6,20,7), (9,15,10,14),}\\
\hspace*{1.2em}\texttt{(17,11,18,10), (28,11,29,12), (12,27,13,28), (13,19,14,18), (15,25,16,24), (23,17,24,16),}\\
\hspace*{1.2em}\texttt{(26,21,27,22), (22,29,23,30), (30,25,1,26)]}\par\smallskip

\noindent\textbf{$A_{8}$ = \texttt{K15n137921}} (15 crossings; V1 PD SHA-256 \texttt{4dcef5fb58b49298\ldots}):\\
\hspace*{1.2em}\texttt{[(6,2,7,1), (2,21,3,22), (10,4,11,3), (4,10,5,9), (20,5,21,6), (30,8,1,7),}\\
\hspace*{1.2em}\texttt{(8,19,9,20), (11,17,12,16), (27,13,28,12), (13,29,14,28), (23,14,24,15), (15,22,16,23),}\\
\hspace*{1.2em}\texttt{(17,26,18,27), (25,18,26,19), (29,25,30,24)]}\par\smallskip

\noindent\textbf{$A_{9}$ = \texttt{16n843878}} (16 crossings; V1 PD SHA-256 \texttt{39009d0c8bc6b2f5\ldots}):\\
\hspace*{1.2em}\texttt{[(6,2,7,1), (2,11,3,12), (10,3,11,4), (27,4,28,5), (5,28,6,29), (12,8,13,7),}\\
\hspace*{1.2em}\texttt{(8,16,9,15), (16,10,17,9), (22,14,23,13), (14,22,15,21), (17,27,18,26), (25,19,26,18),}\\
\hspace*{1.2em}\texttt{(19,30,20,31), (31,20,32,21), (23,32,24,1), (29,24,30,25)]}\par\smallskip

\noindent\textbf{$B_{1}$ = \texttt{17nh\_0000497}} (17 crossings; V1 PD SHA-256 \texttt{9da1d4fd4744796a\ldots}):\\
\hspace*{1.2em}\texttt{[(6,2,7,1), (2,23,3,24), (3,30,4,31), (29,4,30,5), (22,5,23,6), (7,13,8,12),}\\
\hspace*{1.2em}\texttt{(25,9,26,8), (9,27,10,26), (10,20,11,19), (18,12,19,11), (13,24,14,25), (14,31,15,32),}\\
\hspace*{1.2em}\texttt{(28,15,29,16), (21,16,22,17), (17,1,18,34), (33,21,34,20), (32,28,33,27)]}\par\smallskip

\noindent\textbf{$B_{2}$ = \texttt{18nh\_00000957}} (18 crossings; V1 PD SHA-256 \texttt{ebd804384cafa65b\ldots}):\\
\hspace*{1.2em}\texttt{[(24,2,25,1), (31,3,32,2), (3,31,4,30), (4,24,5,23), (36,5,1,6), (13,6,14,7),}\\
\hspace*{1.2em}\texttt{(7,10,8,11), (27,9,28,8), (9,27,10,26), (20,11,21,12), (12,19,13,20), (25,15,26,14),}\\
\hspace*{1.2em}\texttt{(32,16,33,15), (16,30,17,29), (17,23,18,22), (35,18,36,19), (21,34,22,35), (28,33,29,34)]}\par\smallskip

\noindent\textbf{$B_{3}$ = \texttt{18nh\_00024996}} (18 crossings; V1 PD SHA-256 \texttt{ffa83fe3735c766a\ldots}):\\
\hspace*{1.2em}\texttt{[(26,2,27,1), (2,13,3,14), (32,3,33,4), (4,33,5,34), (5,25,6,24), (11,6,12,7),}\\
\hspace*{1.2em}\texttt{(7,1,8,36), (8,20,9,19), (18,10,19,9), (35,11,36,10), (12,25,13,26), (21,14,22,15),}\\
\hspace*{1.2em}\texttt{(15,31,16,30), (29,17,30,16), (17,29,18,28), (27,21,28,20), (31,22,32,23), (23,34,24,35)]}\par\smallskip

\noindent\textbf{$B_{4}$ = \texttt{18nh\_00068958}} (18 crossings; V1 PD SHA-256 \texttt{0e5e81ea3c048296\ldots}):\\
\hspace*{1.2em}\texttt{[(22,2,23,1), (2,20,3,19), (30,4,31,3), (4,30,5,29), (16,6,17,5), (33,6,34,7),}\\
\hspace*{1.2em}\texttt{(7,34,8,35), (35,8,36,9), (9,13,10,12), (25,10,26,11), (11,24,12,25), (36,14,1,13),}\\
\hspace*{1.2em}\texttt{(14,21,15,22), (20,15,21,16), (28,18,29,17), (18,32,19,31), (23,27,24,26), (27,32,28,33)]}\par\smallskip

\noindent\textbf{$B_{5}$ = \texttt{18nh\_00251375}} (18 crossings; V1 PD SHA-256 \texttt{818f58cfa714ab79\ldots}):\\
\hspace*{1.2em}\texttt{[(20,2,21,1), (2,20,3,19), (16,4,17,3), (4,10,5,9), (34,5,35,6), (25,6,26,7),}\\
\hspace*{1.2em}\texttt{(7,24,8,25), (8,33,9,34), (10,16,11,15), (36,11,1,12), (27,12,28,13), (13,26,14,27),}\\
\hspace*{1.2em}\texttt{(14,35,15,36), (30,17,31,18), (18,29,19,30), (21,29,22,28), (31,23,32,22), (23,33,24,32)]}\par\smallskip

\noindent\textbf{$B_{6}$ = \texttt{18nh\_00341340}} (18 crossings; V1 PD SHA-256 \texttt{89e163d7a487b389\ldots}):\\
\hspace*{1.2em}\texttt{[(24,2,25,1), (31,3,32,2), (3,31,4,30), (4,24,5,23), (36,5,1,6), (13,6,14,7),}\\
\hspace*{1.2em}\texttt{(7,12,8,13), (19,8,20,9), (9,20,10,21), (27,11,28,10), (11,27,12,26), (25,15,26,14),}\\
\hspace*{1.2em}\texttt{(32,16,33,15), (16,30,17,29), (17,23,18,22), (35,18,36,19), (21,34,22,35), (28,33,29,34)]}\par\smallskip

\noindent\textbf{$B_{7}$ = \texttt{18nh\_00584034}} (18 crossings; V1 PD SHA-256 \texttt{1a58b013cc4cf7c6\ldots}):\\
\hspace*{1.2em}\texttt{[(24,2,25,1), (2,14,3,13), (34,3,35,4), (19,4,20,5), (5,16,6,17), (31,7,32,6),}\\
\hspace*{1.2em}\texttt{(7,13,8,12), (33,8,34,9), (18,9,19,10), (10,17,11,18), (11,32,12,33), (14,36,15,35),}\\
\hspace*{1.2em}\texttt{(15,21,16,20), (21,28,22,29), (27,22,28,23), (36,24,1,23), (25,31,26,30), (29,27,30,26)]}\par\smallskip

\noindent\textbf{$B_{8}$ = \texttt{19nh\_000006042}} (19 crossings; V1 PD SHA-256 \texttt{403da60a36ae6efd\ldots}):\\
\hspace*{1.2em}\texttt{[(1,24,2,25), (2,33,3,34), (32,3,33,4), (23,4,24,5), (5,1,6,38), (6,14,7,13),}\\
\hspace*{1.2em}\texttt{(26,8,27,7), (8,30,9,29), (28,10,29,9), (10,28,11,27), (11,21,12,20), (19,13,20,12),}\\
\hspace*{1.2em}\texttt{(14,25,15,26), (15,34,16,35), (31,16,32,17), (22,17,23,18), (18,38,19,37), (36,22,37,21),}\\
\hspace*{1.2em}\texttt{(35,31,36,30)]}\par\smallskip

\noindent\textbf{$B_{9}$ = \texttt{19nh\_000021904}} (19 crossings; V1 PD SHA-256 \texttt{9737c80bec352d8b\ldots}):\\
\hspace*{1.2em}\texttt{[(1,35,2,34), (2,19,3,20), (22,3,23,4), (15,4,16,5), (5,12,6,13), (6,37,7,38),}\\
\hspace*{1.2em}\texttt{(36,7,37,8), (25,9,26,8), (18,10,19,9), (10,24,11,23), (11,17,12,16), (32,13,33,14),}\\
\hspace*{1.2em}\texttt{(14,31,15,32), (24,18,25,17), (29,20,30,21), (21,30,22,31), (35,27,36,26), (27,1,28,38),}\\
\hspace*{1.2em}\texttt{(28,34,29,33)]}\par\smallskip

\noindent\textbf{$B_{10}$ = \texttt{19nh\_000084344}} (19 crossings; V1 PD SHA-256 \texttt{763705b325264dc4\ldots}):\\
\hspace*{1.2em}\texttt{[(1,25,2,24), (35,2,36,3), (14,3,15,4), (4,11,5,12), (5,32,6,33), (31,6,32,7),}\\
\hspace*{1.2em}\texttt{(16,8,17,7), (27,9,28,8), (9,27,10,26), (10,16,11,15), (21,12,22,13), (13,20,14,21),}\\
\hspace*{1.2em}\texttt{(30,18,31,17), (18,24,19,23), (34,19,35,20), (22,33,23,34), (25,37,26,36), (37,29,38,28),}\\
\hspace*{1.2em}\texttt{(29,1,30,38)]}\par\smallskip

\noindent\textbf{$B_{11}$ = \texttt{19nh\_000132172}} (19 crossings; V1 PD SHA-256 \texttt{ec58e537ea732343\ldots}):\\
\hspace*{1.2em}\texttt{[(1,25,2,24), (35,2,36,3), (14,3,15,4), (4,11,5,12), (5,32,6,33), (31,6,32,7),}\\
\hspace*{1.2em}\texttt{(16,8,17,7), (8,27,9,28), (26,9,27,10), (10,16,11,15), (21,12,22,13), (13,20,14,21),}\\
\hspace*{1.2em}\texttt{(30,18,31,17), (18,24,19,23), (34,19,35,20), (22,33,23,34), (25,37,26,36), (37,29,38,28),}\\
\hspace*{1.2em}\texttt{(29,1,30,38)]}\par\smallskip

\noindent\textbf{$B_{12}$ = \texttt{19nh\_000148734}} (19 crossings; V1 PD SHA-256 \texttt{c84fed5bd93a9ec9\ldots}):\\
\hspace*{1.2em}\texttt{[(1,20,2,21), (2,32,3,31), (3,12,4,13), (11,4,12,5), (18,5,19,6), (6,38,7,37),}\\
\hspace*{1.2em}\texttt{(36,8,37,7), (8,17,9,18), (9,25,10,24), (23,11,24,10), (13,30,14,31), (14,22,15,21),}\\
\hspace*{1.2em}\texttt{(28,15,29,16), (16,25,17,26), (19,32,20,33), (29,22,30,23), (26,36,27,35), (34,28,35,27),}\\
\hspace*{1.2em}\texttt{(33,1,34,38)]}\par\smallskip

\noindent\textbf{$B_{13}$ = \texttt{19nh\_000153392}} (19 crossings; V1 PD SHA-256 \texttt{0fcdc73351b7c292\ldots}):\\
\hspace*{1.2em}\texttt{[(1,23,2,22), (35,2,36,3), (28,3,29,4), (4,27,5,28), (5,18,6,19), (19,6,20,7),}\\
\hspace*{1.2em}\texttt{(7,34,8,35), (33,8,34,9), (20,10,21,9), (25,10,26,11), (11,17,12,16), (29,13,30,12),}\\
\hspace*{1.2em}\texttt{(36,14,37,13), (14,38,15,37), (15,31,16,30), (17,26,18,27), (32,22,33,21), (23,1,24,38),}\\
\hspace*{1.2em}\texttt{(24,32,25,31)]}\par\smallskip

\noindent\textbf{$B_{14}$ = \texttt{19nh\_000730991}} (19 crossings; V1 PD SHA-256 \texttt{ef93c76ddeaf1e03\ldots}):\\
\hspace*{1.2em}\texttt{[(6,2,7,1), (2,19,3,20), (12,3,13,4), (4,13,5,14), (18,5,19,6), (7,25,8,24),}\\
\hspace*{1.2em}\texttt{(33,9,34,8), (9,33,10,32), (21,11,22,10), (11,26,12,27), (27,14,28,15), (15,37,16,36),}\\
\hspace*{1.2em}\texttt{(37,17,38,16), (17,28,18,29), (25,20,26,21), (22,36,23,35), (30,24,31,23), (29,1,30,38),}\\
\hspace*{1.2em}\texttt{(31,34,32,35)]}\par\smallskip

\noindent\textbf{$B_{15}$ = \texttt{19nh\_002774413}} (19 crossings; V1 PD SHA-256 \texttt{45ad9498165fd8a7\ldots}):\\
\hspace*{1.2em}\texttt{[(1,26,2,27), (2,33,3,34), (32,3,33,4), (25,4,26,5), (5,1,6,38), (6,12,7,11),}\\
\hspace*{1.2em}\texttt{(14,8,15,7), (8,16,9,15), (9,23,10,22), (21,11,22,10), (12,27,13,28), (28,13,29,14),}\\
\hspace*{1.2em}\texttt{(16,29,17,30), (17,34,18,35), (31,18,32,19), (24,19,25,20), (20,38,21,37), (36,24,37,23),}\\
\hspace*{1.2em}\texttt{(35,31,36,30)]}\par\smallskip

\noindent\textbf{$B_{16}$ = \texttt{19nh\_003185119}} (19 crossings; V1 PD SHA-256 \texttt{7eed4e593b5e87d7\ldots}):\\
\hspace*{1.2em}\texttt{[(1,12,2,13), (2,33,3,34), (32,3,33,4), (11,4,12,5), (5,1,6,38), (6,18,7,17),}\\
\hspace*{1.2em}\texttt{(16,8,17,7), (8,24,9,23), (36,10,37,9), (10,21,11,22), (18,13,19,14), (14,28,15,27),}\\
\hspace*{1.2em}\texttt{(26,16,27,15), (19,34,20,35), (31,20,32,21), (22,38,23,37), (24,29,25,30), (28,25,29,26),}\\
\hspace*{1.2em}\texttt{(35,31,36,30)]}\par\smallskip
}

\subsection{Combinatorial planar Reidemeister certificates for Proposition~\ref{prop:upper-genera}}\label{subsec:app-reidemeister}

In a signed Gauss code $(W_1,\dots,W_r)$ with crossing signs $s_x \in \{\pm 1\}$ ($1 \le x \le m$), denote half-edge ports at visit $\pm x$ by $(\pm x, -1)$ (incoming) and $(\pm x, +1)$ (outgoing). At each crossing $x > 0$, the cyclic port rotation is $((-x,-1),\, (x, s_x),\, (-x,+1),\, (x, -s_x))$; tracing edges and advancing one port around each crossing enumerates all planar faces ($F = m + 2$ for a connected projection). A face of length $1$ on vertex $(x)$ admits a type-I deletion; a face of length~$2$ on distinct vertices $(x,y)$ where an edge is over at both ends admits a type-II deletion; and a face of length~$3$ on distinct vertices $(x,y,z)$ where at least one edge has equal height at both ends ($u v > 0$) admits a type-III triangle move exchanging consecutive visits along each of its three edges. Use the unordered labels of each indicated face. If multiple faces qualify, check the resulting words. These certificates have unique next words up to cyclic starting points.

Keep the original planar diagram row order and number surviving rows from one. Smoothing switches the two successors at a crossing before erasing both visits, and a flip negates both visits and the writhe. In order, for the smoothed $B_{10}$ and the flipped $B_1,B_2,B_8,B_{10}$, cut the edges immediately after the following signed visits
\[
 (-7,6),\quad(-5,4),\quad(-4,4),\quad(-14,14),\quad(-7,13).
\]
On the common face close the interval from just after the first cut through the second, and close its complement. For the flipped $B_2$ and $B_8$ insert a new overpass at the first closure and an underpass at the other, respectively label $19$ of negative writhe and label $20$ of positive writhe. The remaining closures are untwisted. This fixes the bands independently of software numbering. The band strings below refer to Spherogram~\cite{SnapPy}.

{\footnotesize
\begin{itemize}
\item \emph{Genus-one smoothings to the unknot ($B_1, B_2, B_8$) and banded unlink ($B_{10}$):}
  \begin{itemize}
  \item $B_1$ smoothed at $(1,15)$ ($15$ crossings, $18$ moves): $(12,13,15)$, $(3,4,15)$, $(2,15)$, $(4)$, $(3,12,13)$, $(3,11,12)$, $(3)$, $(8,9,14)$, $(14)$, $(1,5,8)$, $(8,10)$, $(1,5,9)$, $(1,13)$, $(9,11,12)$, $(5,12)$, $(6,11)$, $(7)$, $(9)$.
  \item $B_2$ smoothed at $(0,16)$ ($16$ crossings, $19$ moves): $(9,10,15)$, $(15)$, $(13,14,16)$, $(2,3,16)$, $(1,16)$, $(3)$, $(2,13,14)$, $(2,12,13)$, $(2)$, $(4,5,11)$, $(9,11)$, $(5,10,14)$, $(4,14)$, $(5,10,12)$, $(5,13)$, $(10)$, $(6,12)$, $(7)$, $(8)$.
  \item $B_8$ smoothed at $(0,17)$ ($17$ crossings, $20$ moves): $(14,15,17)$, $(2,3,17)$, $(1,17)$, $(3)$, $(2,14,15)$, $(2,13,14)$, $(2)$, $(10,11,16)$, $(16)$, $(4,5,10)$, $(10,12)$, $(4,5,11)$, $(4,15)$, $(11,13,14)$, $(5,14)$, $(6,13)$, $(7)$, $(8)$, $(9)$, $(11)$.
  \item $B_{10}$ smoothed at $(0,14)$ + untwisted band \texttt{1918\_0\_0} ($17$ crossings, $22$ moves): $(1,13)$, $(7)$, $(8)$, $(10,11,14)$, $(14)$, $(5,6,12)$, $(5,16,17)$, $(5)$, $(15,16,17)$, $(15)$, $(9,12,16)$, $(9,12,17)$, $(6,9,12)$, $(9)$, $(3,4,16)$, $(11,16)$, $(3,4,17)$, $(10,17)$, $(2,4,12)$, $(3,12)$, $(2,6)$, $(4)$.
  \end{itemize}
\item \emph{Flipped ribbon-endpoint diagrams + planar-face fission bands to the two-component unlink:}
  \begin{itemize}
  \item $B_1$ flip $6$ + band \texttt{0d07\_0\_0} ($17$ crossings, $19$ moves): $(7,8)$, $(5)$, $(11,12,17)$, $(2,3,17)$, $(4,17)$, $(2)$, $(3,11,12)$, $(3,12,13)$, $(3)$, $(6,9,10)$, $(6)$, $(1,9,15)$, $(9,14)$, $(10,11,15)$, $(1,11)$, $(10,15,16)$, $(13,16)$, $(12,15)$, $(10)$.
  \item $B_2$ flip $7$ + band \texttt{390a\_0\_1} ($19$ crossings, $20$ moves): $(8,9)$, $(7)$, $(4,19)$, $(5,15,16)$, $(6,11,15)$, $(10,15)$, $(6)$, $(5,11,16)$, $(11,16,17)$, $(11)$, $(12,13,18)$, $(1,2,3)$, $(3,18)$, $(1)$, $(2,5,13)$, $(5,12)$, $(2,16,17)$, $(14,17)$, $(13,16)$, $(2)$.
  \item $B_8$ flips $6,7$ + band \texttt{3207\_0\_-1} ($20$ crossings, $20$ moves): $(14,20)$, $(8,9)$, $(7,10)$, $(13,19)$, $(2,3,15)$, $(15)$, $(2,4,16)$, $(2,5,17)$, $(6,11,12)$, $(2,11)$, $(6)$, $(5,12,17)$, $(5,17,18)$, $(5)$, $(4,12,16)$, $(3,12)$, $(4,16,18)$, $(1,18)$, $(4,17)$, $(16)$.
  \item $B_{10}$ flips $3,7,12$ + band \texttt{1a14\_0\_0} ($19$ crossings, $19$ moves): $(8,9)$, $(6,7)$, $(13)$, $(5,10)$, $(4)$, $(1,14,19)$, $(2,15,19)$, $(3,12,19)$, $(11,19)$, $(3)$, $(1,14,18)$, $(2,15,18)$, $(12,18)$, $(1,14,17)$, $(14)$, $(2,15,17)$, $(16,17)$, $(1,15)$, $(2)$.
  \end{itemize}
\end{itemize}
}

Here are short checks of the four eleven-crossing ribbon controls. Use the packed labels of the next subsection on the SnapPy~\cite{SnapPy} planar diagrams, starting at the first row's incoming underpass and numbering the crossings in row order. The triple $(i,j,x)$ cuts after zero-based visit positions $i,j$ in this traversal. At the closure of the intervening interval add packed visit $x$ and at the other add $-x$, omitting both when $x=0$. For each arrow apply the indicated face moves using absolute packed labels.
{\scriptsize
\begin{verbatim}
K11n49   (1,10,26) -> (2,9,19) (2,9,21) (9,26) (2,23) (7,12) (10,21) (16,19) (5,14)
K11n116  (0,9,-26) -> (9,26) (10,21) (2,23) (7,16) (5,14) (12,19)
K11n73   (8,20,0)  -> (4,11) (2,9) (21,22) (14,17) (6) (12,19)
K11n74   (0,14,0)  -> (9,20) (2,23) (11,18) (16) (4,15) (6,13)
\end{verbatim}
}
Each pair of cuts supports a coherent band on one face and the result reduces to two empty words.

\subsection{Oriented comparisons for the ordered twists}\label{subsec:passes}

For this subsection pack a visit $\pm h$ as $\pm(2h+e)$ with $e=0$ for positive writhe and $1$ for negative. At $n=0$ start from~\eqref{eq:dt-gauss} with the four mixed crossings deleted. Otherwise use the flattened word in the proof of Proposition~\ref{prop:upper-genera}. In ordinary labels replace $(-2,18)$ by $(31,-32,33,-34,\ldots)$ of length $2|n|$. Replace $(19,-11)$ between the two curl visits by the reverse of this list with all signs changed. If $n<0$ negate both inserted lists. The new writhe signs are all $\sgn n$. This reads the two legs of the braid in Figure~\ref{fig:disk} from their respective starts.

Each record gives $n,i,l,j$ and then the entire next packed word, with indented continuations. Apply the records separately for each $n$, with no records at $-1$. Rotate the current word left by $i$ positions. In this rotated word and the next word erase the first $l$ and $j$ visits respectively, together with the opposite visit of each erased crossing. Check that each removed prefix is all over or all under, with matching height if both are nonempty. After renumbering crossings by first occurrence (retaining the writhe bit), the residual linear words agree. Check planarity of every full word by the face count. This proves a pass isotopy. Indeed the complementary open interval with the two cut endpoints has connected projection. Its signed rotation data determine its embedding on the oriented sphere by thickening the graph and filling disk faces. The missing arc has simple projection and can be lifted above or below that interval, as appropriate, and replaced there by the other arc relative to its endpoints.

{\scriptsize
\begin{verbatim}
0 1 3 2  -27 -29 3 5 -6 -8 10 12 -5 27 -15 17 -18 -10 8 18 20 -3 29 -23 25 -20 -12 6
    -17 -25 23 15
0 12 2 1  -26 2 4 -7 9 -11 13 -4 -14 16 -19 -13 11 21 -23 -9 7 25 -16 26 -2 14 -25 23
    -21 19
0 7 2 2  -24 -26 2 -5 -7 9 11 -13 -15 17 19 -2 26 20 -22 -19 13 -11 5 24 -20 22 -17 15
    -9 7
0 3 2 2  -25 -27 3 5 -7 -9 11 13 -14 16 18 -20 -13 7 -5 22 27 -18 20 -11 9 -3 -22 25
    -16 14
0 6 2 2  25 27 -2 4 6 -25 -8 11 -13 14 17 -6 -27 8 19 -21 -14 23 -4 2 -23 -17 21 13 -11
    -19
0 11 2 2  -24 -27 2 5 -7 -8 11 24 -12 14 27 -11 -17 7 19 -21 -5 23 -14 12 -23 -2 21 -19
    8 17
0 2 2 2  25 26 -3 -4 7 8 -26 -10 12 -25 15 -7 -17 3 19 -21 23 -12 10 -23 21 -19 4 17 -8
    -15
0 4 2 2  25 26 -2 -4 6 -25 -9 11 -13 15 17 -19 21 -6 4 -21 19 -17 22 13 -11 9 -26 2 -15
    -22
0 24 2 2  -24 -27 3 4 -6 -8 10 -3 27 -13 15 -17 19 -21 23 -10 8 -23 21 -19 17 -15 13 24
    -4 6
1 18 3 2  32 34 -2 4 6 -9 -11 13 15 -6 -16 18 20 -23 -13 11 25 -20 -34 2 -27 -15 9 29
    -18 -32 30 16 -29 -25 23 27 -4 -30
2 20 3 2  36 38 -2 4 -6 8 10 -13 -15 17 19 -10 -20 22 24 -27 -17 15 29 -24 -38 6 -4 2
    -31 -19 13 33 -22 -36 34 20 -33 -29 27 31 -8 -34
2 0 2 3  36 38 40 -2 4 -6 -38 8 10 -13 -15 17 19 -10 -20 22 24 -27 -17 15 29 -24 6 -4 2
    -40 -31 -19 13 33 -22 -36 34 20 -33 -29 27 31 -8 -34
2 5 2 1  -38 2 4 -7 -9 11 13 -4 -14 16 18 -21 -11 9 23 -18 -24 26 -28 38 -31 -13 7 33
    -16 -34 36 14 -33 -23 21 31 -2 -36 34 28 -26 24
\end{verbatim}
}
For \texttt{K13n469} use this packed traversal from the SnapPy~\cite{SnapPy} planar diagram, starting on the incoming underpass of its first row
{\scriptsize
\begin{verbatim}
-2 -9 11 4 -6 -12 14 -11 9 -17 19 -21 23 -25 27 -14 12 -27 25 -23 21 -19 17 2 -4 6
\end{verbatim}
}
Compare up to cyclic shift and relabeling. The endpoint at zero agrees directly. At $1,-1,2$ start with $B_1,B_2,B_8$ respectively, mirror only the middle diagram (switch visits and toggle writhe bits), reverse each traversal and negate all visits without changing writhe. The last operation is a spatial half-turn reflecting the plane and reversing height. The resulting words agree with the three endpoints. This proves the oriented comparisons of Section~\ref{subsec:results}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}